\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,hyperref,tikz,booktabs,enumitem}
\usetikzlibrary{patterns,arrows.meta,decorations.pathreplacing}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}

\newcommand{\linv}{\ell_{\mathrm{inv}}}
\newcommand{\hG}{\widehat{G}}
\newcommand{\hS}{\widehat{\mathfrak S}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Desc}{\operatorname{Desc}}
\newcommand{\I}{I}
\newcommand{\Dop}{\mathcal D}
\newcommand{\xs}[2]{x_{#1\oplus#2}}
\newcommand{\st}{\;:\;}

\title[K-theoretic transition and bumpless pipe dreams for involutions]{A two-sided K-theoretic transition formula\\ for involution Grothendieck polynomials,\\ and their bumpless pipe dream formula}
\author{Vamshi Jandhyala}
\date{Version 3, 18 December 2026 (version 2: 8 December 2026; version 1: 7 December 2026)}
\subjclass[2020]{05E05 (primary); 14N15, 20F55}
\keywords{involution Grothendieck polynomials, transition formula, bumpless pipe dreams, alternating sign matrices, Bruhat order}

\begin{document}
\begin{abstract}
Involution Grothendieck polynomials $\hG_z$, indexed by involutions $z$ in a symmetric group, are K-theoretic
analogues of the involution Schubert polynomials of Wyser and Yong. Involution Schubert polynomials satisfy transition
equations, due to Hamaker, Marberg and Pawlowski, and these equations drive the proofs of their pipe dream formulas.
For $\hG_z$ no transition equations had been written down, and Marberg, Morales and Yu name this as the obstacle to
their conjectured bumpless pipe dream formula for $\hG_z$. We prove a transition formula for every involution $y$ and
every orbit $\{j,k\}$ of $y$:
\[
  (1+\beta\,\xs jk)\sum_{v\in K^-(y;j,k)}\beta^{\linv(v)-\linv(y)}\hG_v
  \;=\;\sum_{v\in K^+(y;j,k)}\beta^{\linv(v)-\linv(y)}\hG_v .
\]
The index sets are defined by rank conditions. $K^\pm(y;j,k)$ consists of the involutions above $y$ in Bruhat order
whose rank matrix agrees with that of $y$ outside the union of the supports of the covers that appear in the
involution Monk rule. At lowest order in $\beta$ the formula has the shape of that rule, and a one-sided transition
formula follows. The proof is a downward induction on involution length driven by isobaric divided differences. Its
main ingredients are an explicit description of the covers by empty rectangles, a transport lemma for the
rank-defined sets under conjugation by a simple transposition, and a threshold-face theorem. We then use the
one-sided case to prove the conjecture of Marberg, Morales and Yu. The one-sided formula is a recursion on the
maximal Rothe element, and adding the matrix $P_{\eta(z)}-P_z$ is a bijection from the symmetric
alternating sign matrices with key $z$ to those whose keys lie in the minus index set. The weight of each matrix is the weight of its image times an
explicit factor. Identifying that index set
reduces to a factorisation theorem for ordinary permutations with two anchored chains of free rises.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Schubert and Grothendieck polynomials are determined by a recursion that removes one inversion at a time, the
\emph{transition} formula of Lascoux and Sch\"utzenberger \cite{LS1982} and its K-theoretic form due to Lascoux
\cite{Lascoux2001} (see also Lenart's K-theoretic Monk formula \cite{Lenart2003}). Transition is the usual way to
prove a combinatorial formula for these polynomials. One checks that the proposed generating function obeys the same
recursion and has the right base case.

The involutions of the symmetric group carry a parallel theory. Wyser and Yong introduced \emph{involution Schubert
polynomials} $\hS_z$, which represent the orbit closures of the orthogonal group $O_n$ on the flag variety (up to a
power of $2$) \cite{WyserYong2017}. Hamaker, Marberg and Pawlowski proved an involution Monk rule and transition
formulas for them \cite{HMP2018}. Marberg, Morales and Yu used one of these formulas to prove a bumpless pipe dream
formula for $\hS_z$ \cite[Thm.~3.3]{MMY2026}, and Hamaker and Weigandt proved a bumpless pipe dream formula for
symplectic Grothendieck polynomials by realising symplectic transition equations on their pipe dreams \cite{HW2026}.
Marberg and Pawlowski had earlier proved K-theoretic transition formulas for symplectic Grothendieck polynomials
\cite[Thm.~3.8]{MPsymp}.
The K-theoretic objects in the orthogonal case are the \emph{involution Grothendieck polynomials}
$\hG_z=\hG^{(\beta)}_z$ \cite[Def.~4.2]{MP2021}, \cite[Def.~2.7]{MMY2026}, and for these Marberg, Morales and Yu conjecture a bumpless
pipe dream formula \cite[Conj.~3.8]{MMY2026}. Right after the conjecture they write that ``one difficulty in finding a
proof is that transition equations in the style of [Lenart, Marberg--Pawlowski] have not yet been formulated for
$\hG^{(\beta)}_z$''. Hamaker and Weigandt make the same point: the transition equations for involution Grothendieck
polynomials, ``though expected to be tractable, are not written down explicitly'' \cite[Rem.~1.2]{HW2026}.

This paper writes them down, proves them, and uses them to prove the conjecture.

\subsection*{A first example}
Take $y=2143=(1\,2)(3\,4)$ and its orbit $\{3,4\}$. The involution Monk rule of \cite{HMP2018} says how multiplying
$\hS_y$ by $x_3+x_4$ moves $y$ up the Bruhat order. On the left side two covers of $y$ appear, $3412$ and $4231$,
obtained by joining $3$ to an earlier point. On the right side one cover appears, $21543$, obtained by joining $4$
to a later point (we work inside $\I_5$). The Monk rule reads
\[
  (x_3+x_4)\,\hS_{2143}+\hS_{3412}+\hS_{4231}=\hS_{21543}.
\]
The K-theoretic version needs more terms, and the question is which ones. Our answer for this example is
\begin{equation}\label{eq:example}
  (1+\beta\,\xs34)\bigl(\hG_{2143}+\beta\,\hG_{3412}+\beta\,\hG_{4231}+\beta^2\,\hG_{4321}\bigr)
  =\hG_{2143}+\beta\,\hG_{21543},
\end{equation}
where $\xs34=x_3+x_4+\beta x_3x_4$. The extra involution $4321$ lies above both covers on the left. Subtracting
$\hG_{2143}$ from both sides, dividing by $\beta$ and setting $\beta=0$ returns the Monk rule above, since
$\hG_z$ becomes $\hS_z$ at $\beta=0$; the term in $4321$ still carries a factor $\beta$ and disappears.

In this small case $4321$ is the least common upper bound of the two covers, so one might guess that the index sets
are the closures of the Monk covers under least upper bounds. That guess fails. For $y=37186524$ and the orbit
$\{1,3\}$, the four covers on the right side have two minimal upper bounds, and the closure overcounts by
$\beta^4\hG_{78563412}+\beta^5\hG_{78654312}$. The intersection of the upper sets of the covers is also too large.
The right index sets are cut out by \emph{rank conditions}. Write $C_u(p,q)=\#\{s\le p: u(s)>q\}$ for the rank matrix
of a permutation $u$. Each Monk cover $g$ of $y$ has $C_g\ge C_y$, and the difference is supported on a small set of
cells. The index set $K^-(y;j,k)$ consists of all involutions $x\ge y$ whose rank matrix $C_x$ agrees with $C_y$
outside the union of these supports for the left covers; $K^+$ is defined the same way from the right covers. In the
example the two left supports together are the seven cells $(p,q)$ with $1\le p,q\le3$ and $3\le p+q\le5$. The involutions above
$2143$ that change no other rank are $2143$, $3412$, $4231$ and $4321$.

\subsection*{The result}
Theorem~\ref{thm:main} states that for every involution $y$ and every orbit $\{j,k\}$ of $y$ with $j\le k$,
\begin{equation}\label{eq:intro-main}
  (1+\beta\,\xs jk)\sum_{v\in K^-(y;j,k)}\beta^{\linv(v)-\linv(y)}\hG_v
  =\sum_{v\in K^+(y;j,k)}\beta^{\linv(v)-\linv(y)}\hG_v ,
\end{equation}
where $\linv$ is the involution length and $\xs jk$ is $x_j$ if $j=k$ and $x_j\oplus x_k=x_j+x_k+\beta x_jx_k$ if
$j<k$. Read left to right, \eqref{eq:intro-main} multiplies a weighted sum over the region below the orbit by the
K-theoretic weight of the orbit and returns the weighted sum over the region above it. Specialising to the pair
$(\eta(z),\text{maximal orbit})$ of \cite{HMP2019,MMY2026}, where the right side has a single cover, gives a one-sided
formula expressing $\hG_z$ through $\hG_{\eta(z)}$ and the other members of the minus index set of $\eta(z)$
(Corollary~\ref{cor:onesided}), a K-theoretic analogue of \cite[(2.18)]{MMY2026}. Unlike \cite[(2.18)]{MMY2026},
this sum can contain involutions longer than $z$, but each of them has a smaller maximal Rothe element
(Theorem~\ref{thm:decrease}), so the corollary is still a recursion.

\subsection*{The bumpless pipe dream formula}
Theorem~\ref{thm:conj} proves \cite[Conj.~3.8]{MMY2026}: for every involution $z$,
\[
  \hG_z=\sum_{D\in\mathrm{InvBPD}_K(z)}\beta^{|\mathrm{blank}(D)|-\linv(z)}\prod_{(i,j)\in\mathrm{blank}(D)}\xs ji
  \prod_{(i,j)\in\mathrm{upturn}(D)}(1+\beta\,\xs ji),
\]
a sum over the triangular halves of the symmetric K-theoretic bumpless pipe dreams of $z$. Through Weigandt's
correspondence \cite{Weigandt2021} these are the symmetric alternating sign matrices whose key is $z$, and the proof
works with the matrices. Let $(q,p)$ be the maximal Rothe element of $z$ and $y=\eta(z)$. Adding $P_y-P_z$ to a
symmetric alternating sign matrix of key $z$ changes it only at the corners $(q,p)$ and $(p,q)$ and outside the
region where such a matrix can differ from $P_z$; the result is again an alternating sign matrix, and its key lies in
$K^-(y;p,q)$. The entry at $(q,p)$ is $0$ or $-1$, which is a blank or an upturn of the pipe dream, and it decides
whether the key is $y$ or one of the other members of $K^-$; this matches the factors $\xs pq$ and
$1+\beta\,\xs pq$ of Corollary~\ref{cor:onesided} (Theorem~\ref{thm:bij}, Figure~\ref{fig:bij}). The hard step
is to show that every member of $K^-$ is reached. Undoing the inflations at the two corners $(q,p)$ and $(p,q)$
turns this into a statement about ordinary permutations: the permutations whose rank matrices rise only on two
staircases of free rises are exactly the products of two cycles along those staircases
(Theorem~\ref{thm:twostar}).

\subsection*{How the proof goes}
The polynomials $\hG_z$ are generated from the top by isobaric divided differences $\Dop_d$: if $z(d)<z(d+1)$ then $\Dop_d$ multiplies $\hG_z$ by $-\beta$. If $z(d)>z(d+1)$ then $\Dop_d$ sends $\hG_z$ to
$\hG_{\theta(z)}$, where $\theta(z)=s_dz$ when $z$ maps $\{d,d+1\}$ to itself and $\theta(z)=s_dzs_d$ otherwise
\cite[Thm.~3.3]{MW2027}. So
$\Dop_d$, and also $\Dop_d+\beta$, applied to a weighted sum over a set of involutions gives a weighted sum over
another set, which we can compute combinatorially (Lemma~\ref{lem:sums}). If both index sets $K^\pm$ transform in
the right way under conjugation by $s_d$, the identity \eqref{eq:intro-main} passes from an involution $v$ to
$s_dvs_d$ one step lower (Proposition~\ref{prop:step}). We call this requirement the transport lemma. Every
involution with $c$ two-cycles is reached from the top element
$W_{n,c}=(1\,n)(2\;n{-}1)\cdots(c\;n{+}1{-}c)$ by such steps, and at $W_{n,c}$ the identity can be checked directly
(Theorem~\ref{thm:base}). The proof is therefore a downward induction, and the work is in the transport lemma.

The transport lemma is not true for every step, but it is true for enough of them. A path lemma
(Theorem~\ref{thm:path}) chooses at each stage a step of one of three kinds: an adjacent step, where $s_d$ moves a
point of the marked orbit, or one of two kinds of far steps. For each kind we prove the transport lemma. Three
ideas carry the argument.
\begin{enumerate}[leftmargin=2em]
\item \emph{Free rises.} The left Monk covers of $y$ at the orbit $(j,k)$ correspond to the indices $i<j$ with
  $y(i)<k$ such that the open rectangle between the points $(i,y(i))$ and $(j,k)$ of the permutation matrix is empty;
  this criterion follows from \cite[Cor.~3.17]{HMP2018}.
  Each cover raises the rank matrix by $1$ on one rectangle and its transpose, so the union of the supports is a
  staircase (Figure~\ref{fig:freerise}). The staircase forces every element of $K^-$ to agree with $y$ outside a
  small set of points, and this lets all later arguments be checked on small standardised cores.
\item \emph{A selector.} Right multiplication by $s_d$ changes only row $d$ of a rank matrix. If one cell of the
  three rows $d-1,d,d+1$ is pinned (a \emph{witness}), the new row $d$ copies row $d+1$ to the left of the witness
  column and row $d-1$ to its right (Figure~\ref{fig:selector}). This map sends nonnegative rank differences to
  nonnegative rank differences and carries supports to supports, which transports the sets $K$ across far steps
  (Theorem~\ref{thm:selector}).
\item \emph{Faces.} At an adjacent step the operator is $\Dop_d+\beta$, and the transport lemma needs the descending
  elements of $K^-$ to be cut out by the descending covers alone. This is a statement about a face
  $\{x(p)>t\}$ of the rank-defined set, proved as a threshold-face theorem (Theorem~\ref{thm:TF}) using a normal
  form for the free-rise staircase.
\end{enumerate}
Table~\ref{tab:roadmap} lists which result settles which kind of step.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
Step & Operator & Transport proved by \\
\midrule
far, all covers on the side descend & $\Dop_d$ & Corollary~\ref{cor:alldesc} \\
far, one descending cover on the side & $\Dop_d$ & Corollary~\ref{cor:mixed} (Theorems~\ref{thm:ascpair}, \ref{thm:face}) \\
adjacent, $d+1$ marked (minus side) & $\Dop_d$ & Theorem~\ref{thm:adjD} \\
adjacent, $d$ marked (minus side) & $\Dop_d+\beta$ & Theorem~\ref{thm:adjDb} (Theorems~\ref{thm:region}--\ref{thm:b2}) \\
plus sides & & the same, by reversal (Section~\ref{subsec:reversal}) \\
\bottomrule
\end{tabular}
\caption{Which result proves the transport lemma for which kind of step. The path lemma (Theorem~\ref{thm:path})
shows that these kinds suffice.}\label{tab:roadmap}
\end{table}

\subsection*{Organisation}
Section~\ref{sec:defs} gives the definitions and the main theorem. Section~\ref{sec:operators} reduces it to the
transport lemma. Section~\ref{sec:ranks} collects facts about rank matrices. Section~\ref{sec:freerise} proves the
free-rise description and locality. Section~\ref{sec:base} treats the base family and Section~\ref{sec:path} the
path lemma. Sections~\ref{sec:far}, \ref{sec:adjD} and \ref{sec:adjDb} prove the transport lemma for far steps and
for the two kinds of adjacent steps. Section~\ref{sec:assembly} assembles the proof and derives the one-sided
formula. Section~\ref{sec:decrease} shows that the one-sided formula is a recursion on the maximal Rothe element,
and Section~\ref{sec:bpd} proves the bumpless pipe dream formula. Section~\ref{sec:computations} records the computations that found and corroborated the result. None
of the computations is used in the proof.

\section{Definitions and the main theorem}\label{sec:defs}

\subsection{Involutions and their polynomials}
Let $\I_N$ be the set of involutions of $[N]=\{1,\dots,N\}$, ordered by the Bruhat order of $S_N$ restricted to it.
For $z\in\I_N$ let $\kappa(z)$ be its number of $2$-cycles and $\linv(z)=(\ell(z)+\kappa(z))/2$. The poset $\I_N$ is
graded by $\linv$ \cite{RichardsonSpringer1990,Incitti2004}. An \emph{arc} of $z$ is a $2$-cycle $(a,z(a))$ with
$a<z(a)$. We write involutions in one-line notation and draw them as matchings, with fixed points as single points.

Let $\beta$ be a formal parameter and $a\oplus b=a+b+\beta ab$. For $j\le k$ put $\xs jk=x_j$ if $j=k$ and
$\xs jk=x_j\oplus x_k$ if $j<k$. The isobaric divided difference is
\[
  \Dop_i f=-\beta f+(1+\beta x_i)\,\partial_i f,\qquad \partial_i f=\frac{f-s_if}{x_i-x_{i+1}},
\]
where $s_i$ swaps $x_i$ and $x_{i+1}$. It satisfies $\Dop_i^2=-\beta\Dop_i$. The \emph{involution Grothendieck
polynomials} $\hG_z=\hG^{(\beta)}_z\in\mathbb Z[\beta][x_1,x_2,\dots]$ were defined by Marberg and Pawlowski
through involution Hecke words \cite[Def.~4.2]{MP2021}; see also \cite[Def.~2.7]{MMY2026}. They are characterised by
two properties, both proved by Marberg and Wen \cite[Thms.~3.3 and~3.6]{MW2027}. If $z$ is dominant then $\hG_z=\prod_{(i,h)}\xs ih$ over the cells $(i,h)$
of the Rothe diagram of $z$ with $i\ge h$ (the \emph{involution diagram}) \cite[Thm.~3.6]{MW2027}. If $s_i\circ z\circ s_i\ne z$, where $\circ$
is the Demazure product, then
\[
  \Dop_i\,\hG_{s_i\circ z\circ s_i}=\hG_z .
\]
They are stable: $\hG_{z\times1}=\hG_z$ under $\I_n\hookrightarrow\I_{n+1}$. At $\beta=0$, $\hG_z$ is the involution
Schubert polynomial $\hS_z$.

\subsection{The covering operators}
Hamaker, Marberg and Pawlowski introduced operators $\tau_{ij}$ on $\I_N$, for $i<j$, that describe covers in the
Bruhat order \cite[Table~1]{HMP2018}; we use the form in \cite[Def.~2.10]{MMY2026}. The operator $\tau_{ij}$ changes
$z$ only on $A=\{i,j,z(i),z(j)\}$, and its effect depends only on the order type of $A$ and the arcs of $z$ inside
$A$. With $a<b<c<d$ the elements of $A$, the nontrivial cases are as follows.
\begin{center}\small
\begin{tabular}{@{}clll@{}}
\toprule
& arcs of $z$ on $A$ & $(i,j)$ & arcs of $\tau_{ij}(z)$ on $A$\\
\midrule
(1) & $a,b$ fixed & $(a,b)$ & $(a,b)$\\
(2) & $(a,b)$, $c$ fixed & $(b,c)$ or $(a,c)$ & $(a,c)$, $b$ fixed\\
(3) & $(b,c)$, $a$ fixed & $(a,b)$ or $(a,c)$ & $(a,c)$, $b$ fixed\\
(4) & $(a,b),(c,d)$ & $(b,c)$ & $(a,c),(b,d)$\\
(5) & $(a,b),(c,d)$ & $(a,c)$, $(b,d)$ or $(a,d)$ & $(a,d)$, $b$ and $c$ fixed\\
(6) & $(a,c),(b,d)$ & $(a,b)$, $(c,d)$ or $(a,d)$ & $(a,d),(b,c)$\\
\bottomrule
\end{tabular}
\end{center}
In every other case $\tau_{ij}(z)=z$. For example, $y=(1\,3)(2\,4)(5\,7)$ has
$\tau_{15}(y)=\tau_{37}(y)=\tau_{17}(y)=(1\,7)(2\,4)$ \cite[after Def.~2.10]{MMY2026}. The table is invariant under the
reversal $i\mapsto N+1-i$, which swaps cases (2) and (3) and fixes the others.

\begin{definition}[Monk covers]\label{def:gens}
Let $y\in\I_N$ and fix an orbit of $y$, written $y(j)=k$ with $j\le k$; we call it the \emph{marked orbit}. The
\emph{minus} and \emph{plus generators} are
\begin{align*}
  \Phi^-(y;j,k)&=\{\tau_{ij}(y)\st i<j,\ \linv(\tau_{ij}(y))=\linv(y)+1\},\\
  \Phi^+(y;j,k)&=\{\tau_{kl}(y)\st l>k,\ \linv(\tau_{kl}(y))=\linv(y)+1\}.
\end{align*}
\end{definition}
These are the sets $\widehat\Phi^-(y,j)$ and $\widehat\Phi^+(y,k)$ of \cite{HMP2018,MMY2026}. The involution Monk rule
\cite[Thm.~1.5]{HMP2018} states that $x_{(j,k)}\hS_y=\sum_{v\in\Phi^+}\hS_v-\sum_{v\in\Phi^-}\hS_v$ in $\I_N$ for
large $N$, where $x_{(j,k)}$ is $x_j$ if $j=k$ and $x_j+x_k$ otherwise.

\subsection{Rank matrices and the index sets}
For a permutation $u$ of $[N]$ and $0\le p,q\le N$ put
\[
  C_u(p,q)=\#\{s\le p\st u(s)>q\},
\]
the number of points of the permutation matrix of $u$ in the first $p$ rows and to the right of column $q$. We call
the pairs $(p,q)$ \emph{cells}. By a classical criterion (Lemma~\ref{lem:ranks}(R1)) $u\le x$ in Bruhat order if
and only if $C_u\le C_x$ entrywise. Covers of $y$ are therefore detected by where they raise the rank matrix.

\begin{definition}[index sets]\label{def:K}
For $y\in\I_N$ and a set $R$ of cells let
\[
  K(y,R)=\{x\in\I_N\st x\ge y\text{ and }C_x(p,q)=C_y(p,q)\text{ for every cell }(p,q)\notin R\}.
\]
For a family $\mathcal G$ of involutions above $y$ put $R_{\mathcal G}=\bigcup_{g\in\mathcal G}\supp(C_g-C_y)$, and
\[
  K^-(y;j,k)=K\bigl(y,R_{\Phi^-(y;j,k)}\bigr),\qquad K^+(y;j,k)=K\bigl(y,R_{\Phi^+(y;j,k)}\bigr).
\]
\end{definition}

So $K^-$ contains $y$ and every minus generator, and every other involution above $y$ that raises no rank outside
the cells already raised by some minus generator. The set $K(y,R)$ is convex in the Bruhat order
(Lemma~\ref{lem:ranks}(R7)). For a finite set $T$ of involutions and a reference involution $y$ write
\[
  S_y[T]=\sum_{v\in T}\beta^{\linv(v)-\linv(y)}\hG_v .
\]

\begin{theorem}[two-sided K-theoretic transition]\label{thm:main}
Let $y\in\I_n$ with marked orbit $y(j)=k$, $j\le k$, and let $N\ge n+1$. With $K^\pm$ computed in $\I_N$,
\begin{equation}\label{eq:main}
  (1+\beta\,\xs jk)\;S_y\bigl[K^-(y;j,k)\bigr]=S_y\bigl[K^+(y;j,k)\bigr].
\end{equation}
The sets $K^\pm(y;j,k)$ do not depend on $N\ge n+1$ (Corollary~\ref{cor:stable}).
\end{theorem}

In words: the weighted sum over the involutions that the minus covers can reach without raising any other rank,
multiplied by the K-theoretic weight of the marked orbit, equals the weighted sum over the involutions that the plus
covers can reach in the same sense.

\begin{remark}\label{rem:closure}
The rank conditions are needed: an order-theoretic closure of the generators gives a larger set. For $y=37186524$ and the
marked orbit $(1,3)$, computed in $\I_9$, the four plus generators have two minimal upper bounds, both of rank
$\linv(y)+4$, namely $76854213$
and $78563412$, and closing $\Phi^+$ under minimal upper bounds adds $78563412$ and $78654312$, which lie outside
$K^+$. The involution $78563412$ lies above all four generators, and $C(2,7)=1>0=C_y(2,7)$ at a cell outside
$R_{\Phi^+}$. Section~\ref{sec:computations} records how this example was found.
\end{remark}

\section{Divided differences and the transport lemma}\label{sec:operators}

Fix $d<N$ and write $s=s_d$, $e=d+1$ and $\Dop=\Dop_d$. For an involution $u$ put
\[
  \theta(u)=\begin{cases} sus & \text{if } su\ne us,\\ su & \text{if } su=us,\end{cases}
\]
where $su=us$ means that $u$ maps $\{d,e\}$ to itself. Then $\theta$ is an involution on $\I_N$. We say $u$
\emph{ascends} at $d$ if $u(d)<u(e)$ and \emph{descends} otherwise. The map $\theta$ raises $\linv$ by one at an
ascent, lowers it by one at a descent, and swaps ascents with descents. (For non-commuting $u$ this is the type A
fact $\ell(sus)=\ell(u)\pm2$ with $\kappa$ unchanged. A commuting $u$ fixes $d$ and $e$ or has the arc $(d,e)$, and
then $\ell(su)=\ell(u)\pm1$ while $\kappa$ changes by $\pm1$.) So $\theta(u)=s\circ u\circ s$ at an ascent, and the
defining recursion reads as follows.

\begin{lemma}[{\cite[Thm.~3.3]{MW2027}}]\label{lem:Daction}
If $v$ descends at $d$ then $\Dop\hG_v=\hG_{\theta(v)}$. If $v$ ascends at $d$ then $\Dop\hG_v=-\beta\hG_v$.
\end{lemma}

\begin{proof}
We recall the short derivation. The descent case is the recursion applied to the lower element $\theta(v)$. At an ascent $\hG_v=\Dop\hG_{\theta(v)}$,
so $\Dop\hG_v=\Dop^2\hG_{\theta(v)}=-\beta\Dop\hG_{\theta(v)}=-\beta\hG_v$.
\end{proof}

\begin{lemma}\label{lem:sums}
Let $T$ be a finite set of involutions and $v_0$ a reference involution. Write $e(u)=\linv(u)-\linv(v_0)$.
\begin{enumerate}[label=(\alph*)]
\item $\Dop S_{v_0}[T]=\sum\beta^{e(u)}\hG_{\theta(u)}-\sum\beta^{e(u)+1}\hG_u$, where the first sum is over the
  descending $u\in T$ with $\theta(u)\notin T$ and the second over the ascending $u\in T$ with $\theta(u)\notin T$.
\item $(\Dop+\beta)S_{v_0}[T]=\sum\beta^{e(u)}\bigl(\hG_{\theta(u)}+\beta\hG_u\bigr)$, summed over the descending
  $u\in T$.
\end{enumerate}
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:Daction} term by term. A pair $\{u,\theta(u)\}\subseteq T$ with $u$ ascending has
$\linv(\theta(u))=\linv(u)+1$, and its two contributions $-\beta^{e(u)+1}\hG_u$ and $+\beta^{e(u)+1}\hG_u$ cancel.
This gives (a). For (b), each descending $u$ contributes $\beta^{e(u)}(\hG_{\theta(u)}+\beta\hG_u)$ and each
ascending $u$ contributes $(-\beta+\beta)\beta^{e(u)}\hG_u=0$.
\end{proof}

Now let $v$ descend at $d$ and $w=\theta(v)$, so $\linv(w)=\linv(v)-1$. For a descending $u$ we have
$\linv(\theta(u))-\linv(w)=\linv(u)-\linv(v)$, and $\linv(u)-\linv(v)+1=\linv(u)-\linv(w)$. Lemma~\ref{lem:sums} then
gives, for any finite $T$ with minimum $v$, two identities. Write $\Desc(T)$ for the set of elements of $T$ that
descend at $d$.
\begin{align}
  &\text{if every ascending }u\in T\text{ has }\theta(u)\in T\text{, then }
    \Dop S_v[T]=S_w\bigl[\theta\{u\in\Desc(T)\st\theta(u)\notin T\}\bigr];\label{eq:Dtransport}\\
  &(\Dop+\beta)S_v[T]=S_w\bigl[\Desc(T)\cup\theta(\Desc(T))\bigr],\label{eq:Dbtransport}
\end{align}
the union in \eqref{eq:Dbtransport} being disjoint because $\theta(\Desc(T))$ ascends. The first says that
$\Dop$ keeps exactly the descending elements whose partner has left $T$, moved down by $\theta$. The second says that
$\Dop+\beta$ keeps every descending element together with its partner. Neither identity uses linear independence of
the $\hG_v$.

\begin{definition}[transport statements]\label{def:transport}
Let $v$ descend at $d$ and $w=\theta(v)$, and let $K(v)$ and $K(w)$ be the $K^-$ sets (or the $K^+$ sets) of $v$ and
of $w$ for corresponding marked orbits (Section~\ref{subsec:marks}). We say that
\begin{itemize}[leftmargin=2em]
\item[(TD)] holds if every ascending $u\in K(v)$ has $\theta(u)\in K(v)$, and
  $\{\theta(u)\st u\in\Desc K(v),\ \theta(u)\notin K(v)\}=K(w)$;
\item[(TDb)] holds if $\Desc K(v)\cup\theta(\Desc K(v))=K(w)$.
\end{itemize}
\end{definition}

By \eqref{eq:Dtransport} and \eqref{eq:Dbtransport}, (TD) implies $\Dop S_v[K(v)]=S_w[K(w)]$ and (TDb) implies
$(\Dop+\beta)S_v[K(v)]=S_w[K(w)]$.

\subsection{Marks and the transport lemma}\label{subsec:marks}
Let $v$ descend at $d$ with marked orbit $(j,k)$, and assume that $v$ does not contain the arc $(d,e)$. Then $v$
does not commute with $s$: a commuting involution fixes $d$ and $e$, which is impossible at a descent, or has the arc
$(d,e)$. So $w=\theta(v)=svs$, and $w$ has the marked orbit $(s(j),s(k))$, with $s(j)\le s(k)$ because
$\{j,k\}\ne\{d,e\}$. Every step in Section~\ref{sec:assembly} has this form.

\begin{lemma}[transport lemma]\label{lem:T}
For $v$, $d$, $(j,k)$ and $w$ as above, the following statements hold, for the steps used in
Section~\ref{sec:assembly}.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
position of the marked orbit & minus side & plus side\\
\midrule
$\{d,e\}$ disjoint from $\{j,k\}$ & (TD) & (TD)\\
$d$ marked, $e$ not & (TDb) & (TD)\\
$e$ marked, $d$ not & (TD) & (TDb)\\
\bottomrule
\end{tabular}
\end{center}
\end{lemma}

We prove Lemma~\ref{lem:T} only for the steps that the induction uses: far steps of the two kinds selected by the
path lemma (Section~\ref{sec:path}) and all adjacent steps. The far steps are treated in Section~\ref{sec:far}, the
adjacent steps in Sections~\ref{sec:adjD} and~\ref{sec:adjDb}.

\subsection{Reversal}\label{subsec:reversal}
Let $\rho(u)=w_0uw_0$ with $w_0(i)=N+1-i$. It preserves $\I_N$, the Bruhat order and $\linv$, maps a descent at $d$ to
a descent at $N-d$, and satisfies $\rho\,\theta_d=\theta_{N-d}\,\rho$. Its effect on ranks is
\[
  C_{\rho u}(p,q)=p-q+C_u(N-p,N-q),
\]
so $\supp(C_{\rho g}-C_{\rho y})$ is the image of $\supp(C_g-C_y)$ under $(p,q)\mapsto(N-p,N-q)$. By the reversal
invariance of the table, $\rho(\tau_{ij}(z))=\tau_{N+1-j,N+1-i}(\rho(z))$. So $\rho$ maps
$\Phi^-(y;j,k)$ onto $\Phi^+(\rho y;N+1-k,N+1-j)$ and $K^-(y;j,k)$ onto $K^+(\rho y;N+1-k,N+1-j)$. A marked orbit
containing $d$ becomes one containing $N+1-d=(N-d)+1$. Hence the plus column of Lemma~\ref{lem:T} is the reversal of
the minus column with the two adjacent rows exchanged, and it suffices to prove the three minus statements: far
(TD), $e$ marked (TD), and $d$ marked (TDb).

\subsection{The induction step}
\begin{proposition}\label{prop:step}
Suppose \eqref{eq:main} holds for $v$ with marked orbit $(j,k)$, and Lemma~\ref{lem:T} holds for $(v,d,(j,k))$.
Then \eqref{eq:main} holds for $w=\theta(v)$ with marked orbit $(s(j),s(k))$.
\end{proposition}

\begin{proof}
Put $F_v=1+\beta\xs jk$. Then $F_v=(1+\beta x_j)(1+\beta x_k)$ if $j<k$ and $F_v=1+\beta x_j$ if $j=k$, and
$sF_v=F_w$. Expanding the definition of $\Dop$ gives the product rule
\[
  \Dop(fg)=(sf)\,\Dop g+(1+\beta x_{e})(\partial_d f)\,g .
\]
If neither $d$ nor $e$ is marked, $\partial_dF_v=0$. If $d$ is marked, $(1+\beta x_e)\partial_dF_v=\beta F_w$; if $e$
is marked, it is $-\beta F_v$. (For instance, if $j<k=d$ then $\partial_d(1+\beta x_d)=\beta$, and multiplying by
$(1+\beta x_j)(1+\beta x_e)$ gives $\beta F_w$. The other cases are the same computation.) Write
$P^\pm=S_v[K^\pm(v)]$ and $Q^\pm=S_w[K^\pm(w)]$, and assume $F_vP^-=P^+$.
\begin{itemize}[leftmargin=2em]
\item Far: $\Dop(F_vP^-)=F_w\Dop P^-=F_wQ^-$ and $\Dop P^+=Q^+$, so $F_wQ^-=Q^+$.
\item $d$ marked: $\Dop(F_vP^-)=F_w\Dop P^-+\beta F_wP^-=F_w(\Dop+\beta)P^-=F_wQ^-$, and $\Dop P^+=Q^+$.
\item $e$ marked: $\Dop(F_vP^-)=F_w\Dop P^--\beta F_vP^-=F_wQ^--\beta P^+$, while $\Dop P^+=Q^+-\beta P^+$ because
  $(\Dop+\beta)P^+=Q^+$. So $F_wQ^-=Q^+$.\qedhere
\end{itemize}
\end{proof}

\section{Rank matrices}\label{sec:ranks}

Throughout, $u$ and $x$ are permutations of $[N]$. For a fixed base involution $v$ write $\Delta_x=C_x-C_v$, and
$\Delta_{x,y}=C_x-C_y$ when the base is $y$. The facts below are used throughout. Items (R1) to (R4) are standard
counting; (R5) and (R6) let us restrict to the points that move; (R8) and (R9) describe multiplication by $s$.

\begin{lemma}\label{lem:ranks}
\leavevmode
\begin{enumerate}[label=(R\arabic*),leftmargin=3em]
\item \emph{Bruhat order.} $u\le x$ if and only if $C_u\le C_x$ entrywise \cite[Thm.~2.1.5]{BjornerBrenti2005}
  (there in the coordinates $r(p,q)=\#\{s\le p\st u(s)\ge q\}$, with $C(p,q)=r(p,q+1)$). The boundary values
  $C(0,q)=0$, $C(p,N)=0$, $C(p,0)=p$, $C(N,q)=N-q$ do not depend on $u$. So $\Delta_x\ge0$ when $x\ge v$, and
  $\Delta_x$ vanishes on the boundary.
\item \emph{Steps.} $C_u(p,q)-C_u(p-1,q)=[u(p)>q]$ and $C_u(p,q-1)-C_u(p,q)=[u^{-1}(q)\le p]$.
\item \emph{Symmetry.} For an involution $u$, $C_u(p,q)=p-q+C_u(q,p)$. Hence $\Delta_x(p,q)=\Delta_x(q,p)$ for
  involutions $x$ and $v$, and every generator support is symmetric.
\item \emph{Rectangles.} For $p<P$ and $q<Q$,
  $C_u(P,q)-C_u(p,q)-C_u(P,Q)+C_u(p,Q)=\#\{s\in(p,P]\st u(s)\in(q,Q]\}$. So if $v$ has no point in
  $(p,P]\times(q,Q]$ then $\Delta_x(p,q)+\Delta_x(P,Q)\le\Delta_x(p,Q)+\Delta_x(P,q)$. When $\Delta_x\ge0$, two zero
  corners on the anti-diagonal force the two diagonal corners to be zero.
\item \emph{Restriction length formula.} Let $g,v\in\I_N$ agree outside a set $S$ with $v(S)=S$. For a point
  $t\notin S$ and $u\in\{v,g\}$, the inversions between $t$ and $S$ number
  $2\#\{s\in S\st s<t,\ u(s)>v(t)\}+\#\{s\in S\st s<v(t)\}-\#\{s\in S\st s<t\}$. Pairs outside $S$, and cycles
  outside $S$, do not change. Hence
  \[
    \linv(g)-\linv(v)=\bigl[\linv(g|_S)-\linv(v|_S)\bigr]+\sum_{t\notin S}\Delta_g(t-1,v(t)),
  \]
  where $g|_S$ is the standardised restriction. If $g\ge v$, every summand is nonnegative.
\item \emph{Compression.} If $x$ and $v$ agree outside a set $E$ with $v(E)=E$, and $\epsilon(p)=\#\{a\in E\st a\le p\}$,
  then $\Delta_x(p,q)=\Delta_{x|_E}(\epsilon(p),\epsilon(q))$, computed for the standardised restrictions.
\item \emph{Order convexity.} If $v\le u\le x$ and $x\in K(v,R)$ then $u\in K(v,R)$.
\item \emph{Action of $s$.} $C_{us}(p,q)=C_u(p,q)$ for $p\ne d$, and $C_{us}(d,q)=C_u(d-1,q)+[u(e)>q]$. Also
  $C_{su}(p,q)=C_u(p,q)$ for $q\ne d$, and $C_{su}(p,d)=C_u(p,d)-[u^{-1}(e)\le p]+[u^{-1}(d)\le p]$. So $sus$
  differs from $u$ only on the \emph{cross} (row $d$ and column $d$), and $su$ differs from $u$ only on column $d$.
  In particular $\theta(u)$ and $u$ have equal ranks off the cross. We call $(d,d)$ the \emph{corner}.
\item \emph{Lifting for involutions.} Let $u,x\in\I_N$.
  \begin{enumerate}[label=(\alph*)]
  \item If $u\le x$ and both ascend at $d$, or both descend at $d$, then $\theta(u)\le\theta(x)$.
  \item If $u<x$, $x$ descends and $u$ ascends at $d$, then $\theta(u)\le x$ and $u\le\theta(x)$.
  \end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
(R2), (R4) and (R6) are direct counts. In (R6), points outside $E$ are common to $x$ and $v$ and cancel, and a point
of $E$ lies in $[1,p]\times(q,N]$ exactly when its standardisation lies in $[1,\epsilon(p)]\times(\epsilon(q),|E|]$.
For (R3), count the $s\le p$ with $u(s)>q$ as $p-\#\{s\le p\st u(s)\le q\}$ and use $u=u^{-1}$. For (R5), count
the $s<t$ in $S$ with $u(s)>v(t)$ and the $s>t$ in $S$ with $u(s)<v(t)$, using $u(S)=S$; the summand at $t$ is half
the difference of these counts for $g$ and $v$, which is $\Delta_g(t-1,v(t))$. (R7) holds because
$C_v\le C_u\le C_x$ with equality off $R$. (R8) is (R2) applied to the swapped entries.

(R9) uses three type A facts \cite[Prop.~2.2.7]{BjornerBrenti2005} and the equality of left and right descent sets
for involutions. (Lift) If $u<x$ and $s$ is a right descent of $x$ but not of $u$, then $u\le xs$ and $us\le x$;
the same holds on the left. (Z) If $s$ is a left descent of both $u$ and $x$, then $u\le x$, $su\le x$ and $su\le sx$
are equivalent; dually if $s$ is a left descent of neither. (Len) For non-commuting $u$, $\ell(sus)=\ell(u)\pm2$.

(a) Suppose both ascend. By (Z), $su\le sx$.
If neither commutes with $s$, then $s$ is not a right descent of $su$ or $sx$ by (Len), and right (Z) gives
$sus\le sxs$. If $u$ commutes and $x$ does not, $\theta(u)=su\le sx<sxs$. If $u$ does not commute and $x$ does, then
$x$ fixes $d$ and $e$, so $s$ is a right descent of $sx$ and not of $su$; also $su\ne sx$ (else $u=x$), so right
(Lift) gives $sus\le sx=\theta(x)$. If both commute, $su\le sx$.
Suppose both descend. By (Z), $su\le sx$. If neither commutes, $s$ is a right descent of both $su$ and $sx$, and
right (Z) gives $sus\le sxs$. If $u$ commutes and $x$ does not, $s$ is a right descent of $sx$ and not of $su$,
and $su<sx$, so right (Lift) gives $su\le sxs$. If $u$ does not commute and $x$ does, $sus<su\le sx$. If both commute,
$su\le sx$.

(b) Left (Lift) gives $su\le x$ and $u\le sx$. If $u$ commutes, $\theta(u)=su\le x$. Otherwise $s$ is not a right
descent of $su$ and is one of $x$, and $su\ne x$ since $su$ is not an involution, so right (Lift) gives $sus\le x$.
Symmetrically, if $x$ commutes then $\theta(x)=sx\ge u$; otherwise $s$ is a right descent of $sx$ and not of $u$, and
$u\ne sx$, so right (Lift) gives $u\le sxs$.
\end{proof}

\section{Free rises and locality}\label{sec:freerise}

Fix $v\in\I_N$ with marked orbit $v(j)=k$, $j\le k$. This section describes $\Phi^-(v;j,k)$ explicitly and shows that
every element of $K^-(v;j,k)$ agrees with $v$ away from a few points. For $i<j$ put $c=v(i)$.

\subsection{The six local moves}
If $c\ge k$ then $\tau_{ij}(v)=v$, since no case of the table applies. If $c<k$, put
\[
  B_i=[i,j)\times[c,k)\quad(\text{the cells }(p,q)\text{ with }i\le p<j,\ c\le q<k),\qquad S_i=B_i\cup B_i^{T}.
\]
The table gives exactly six configurations. A parenthesis with one entry denotes a fixed point.
\begin{center}\small
\begin{tabular}{@{}cllll@{}}
\toprule
row & configuration & old arcs on $A$ & new arcs on $A$ & $\linv$ of the standardised restriction\\
\midrule
1 & $j=k$, $c=i$ & $(i)$, $(j)$ & $(i,j)$ & $0\to1$\\
2 & $j=k$, $c\ne i$ & $(i,c)$, $(j)$ & $(\min(i,c),j)$, $\max(i,c)$ fixed & $1\to2$\\
3 & $j<k$, $c=i$ & $(i)$, $(j,k)$ & $(i,k)$, $(j)$ & $1\to2$\\
4 & $c<i<j<k$ & $(c,i)$, $(j,k)$ & $(c,j)$, $(i,k)$ & $2\to3$\\
5 & $i<c<j<k$ & $(i,c)$, $(j,k)$ & $(i,k)$, $(c)$, $(j)$ & $2\to3$\\
6 & $i<j<c<k$ & $(i,c)$, $(j,k)$ & $(i,k)$, $(j,c)$ & $3\to4$\\
\bottomrule
\end{tabular}
\end{center}

\begin{lemma}\label{lem:rect}
In each configuration $g=\tau_{ij}(v)$ satisfies $\Delta_g=C_g-C_v=\mathbf 1_{S_i}$, except in row~4, where
$\Delta_g=\mathbf 1_{B_i}+\mathbf 1_{B_i^T}$. In all cases $\Delta_g\ge0$ and $\supp\Delta_g=S_i$.
\end{lemma}

\begin{proof}
Only the points of the permutation matrix at positions in $A=\{i,j,c,k\}$ move, so each row of the table is a count
over at most four points. We give row~6, $i<j<c<k$; the other rows are the same computation. Here $v$ sends
$i,j,c,k$ to $c,k,i,j$ and $g$ sends them to $k,c,j,i$. For $p\in[i,j)$ the prefix $[1,p]$ contains the position $i$
only, and $\Delta_g(p,q)=[k>q]-[c>q]=[c\le q<k]$. For $p\in[j,c)$ the prefix values are $\{c,k\}$ for both, so
$\Delta_g=0$. For $p\in[c,k)$, $\Delta_g(p,q)=[j>q]-[i>q]=[i\le q<j]$. For $p\ge k$ it is $0$. So
$\Delta_g=\mathbf 1_{B_i}+\mathbf 1_{B_i^T}$, and here the two rectangles are disjoint.
\end{proof}

Reading off the table, the values of $g_i=\tau_{ij}(v)$ at the marked points are, for a two-cycle mark ($j<k$),
\begin{equation}\label{eq:markedvalues}
  g_i(k)=i,\qquad g_i(j)=\begin{cases}c & \text{if } c<i \text{ or } c>j,\\ j & \text{if } i\le c<j,\end{cases}
\end{equation}
and for a fixed mark ($j=k$), $g_i(j)=\min(i,c)$ (rows 1 and 2). In particular distinct indices give distinct
generators, except that for a fixed mark the two ends of one orbit $\{i,c\}$ give the same one.

\subsection{Free rises}
\begin{theorem}[free rise; {\cite[Cor.~3.17]{HMP2018}}]\label{thm:freerise}
$\tau_{ij}(v)\in\Phi^-(v;j,k)$ if and only if
\begin{equation}\label{eq:FR}
  c=v(i)<k\quad\text{and no }s\text{ with }i<s<j\text{ has }c<v(s)<k.\tag{FR}
\end{equation}
\end{theorem}

In the permutation matrix, \eqref{eq:FR} says that the open rectangle with corners at the points $(i,c)$ and $(j,k)$
contains no point of $v$ (Figure~\ref{fig:freerise}(a)). Since $j\le v(j)$, \cite[Cor.~3.17]{HMP2018} says that
$\tau_{ij}(v)$ covers $v$ exactly when $v(i,j)$ covers $v$ in $S_N$, which is \eqref{eq:FR}. We give a proof from
the rank matrices, since Lemma~\ref{lem:rect} and the length count are used again below.

\begin{proof}
Let $c<k$, $S=\{i,j,c,k\}$ and $g=\tau_{ij}(v)$; $S$ is stable under $v$ and $g$. By (R5) and the last column of the
table,
\[
  \linv(g)-\linv(v)=1+\sum_{t\notin S}\Delta_g(t-1,v(t)).
\]
By Lemma~\ref{lem:rect}, $\Delta_g(t-1,v(t))>0$ if and only if the point $(t,v(t))$ lies in the open rectangle
$(i,j)\times(c,k)$ or in its transpose $(c,k)\times(i,j)$. Since $v$ is an involution, one of the two contains a point
of $v$ exactly when the other does, and no point of $S$ lies in either. So the increase is $1$ exactly under
\eqref{eq:FR}.
\end{proof}

Let $\mathcal A=\mathcal A(v;j,k)$ be the set of indices $i$ satisfying \eqref{eq:FR}. We call them \emph{active}.

\begin{corollary}\label{cor:staircase}
If $i<i'$ are active then $v(i)>v(i')$. Hence $R_{\Phi^-(v)}=B\cup B^T$ with $B=\bigcup_{i\in\mathcal A}B_i$, a
symmetric staircase whose corners have decreasing heights.
\end{corollary}

\begin{proof}
If $v(i)<v(i')<k$, the point at $i'$ would lie in the rectangle of $i$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.62]

  \begin{scope}
    \foreach \t in {1,...,6} {\node[font=\scriptsize] at (\t,-0.3) {\t}; \node[font=\scriptsize] at (0.3,-\t) {\t};}
    \draw[gray!40] (0.5,-0.5) rectangle (6.5,-6.5);
    \fill[gray!25] (5,-2) rectangle (6,-4);
    \fill[gray!25] (1,-3) rectangle (6,-4);
    \draw[red,dashed,thick] (3,-1) rectangle (6,-4);
    \foreach \p/\q in {1/3,2/5,3/1,5/2} \fill (\q,-\p) circle (3.5pt);
    \foreach \p/\q in {4/6,6/4} \draw[thick,fill=white] (\q,-\p) circle (3.5pt);
    \draw[red,thick] (5,-2) circle (6pt);
    \node[font=\scriptsize,anchor=west] at (6.6,-4) {$(j,k)$};
    \node at (3.5,-7.4) {(a)};
  \end{scope}

  \begin{scope}[xshift=10cm]
    \foreach \t in {0,...,6} {\node[font=\scriptsize] at (\t,0.3) {\t}; \node[font=\scriptsize] at (-0.8,-\t) {\t};}
    \foreach \p in {0,...,6} \foreach \q in {0,...,6} \draw[gray!40] (\q-0.5,-\p+0.5) rectangle (\q+0.5,-\p-0.5);
    \foreach \p/\q in {2/5,3/5,3/1,3/2,3/3,3/4} \fill[gray!70] (\q-0.5,-\p+0.5) rectangle (\q+0.5,-\p-0.5);
    \foreach \p/\q in {5/2,5/3,1/3,2/3,4/3} \fill[gray!30] (\q-0.5,-\p+0.5) rectangle (\q+0.5,-\p-0.5);
    \node[font=\scriptsize] at (3,-3) {$2$};
    \node at (3,-7.4) {(b)};
  \end{scope}
\end{tikzpicture}
\caption{Free rises for $v=351624$ with marked orbit $(4,6)$ (open circles); rows are positions $p$, columns values
$q$. (a) Index $2$ ($v(2)=5$) and index $3$ ($v(3)=1$) are free: the open rectangles between their points and
$(4,6)$ (shaded) contain no point. Index $1$ ($v(1)=3$) is blocked: its rectangle (dashed) contains the point
$(2,5)$ (circled). (b) The cells $(p,q)$, $0\le p,q\le6$, where the generators $\tau_{24}(v)=361542$ and
$\tau_{34}(v)=456123$ raise the rank matrix: the staircase $B=B_2\cup B_3$ (dark) and its transpose (light). The
second generator is row~4 of the table and raises the cell $(3,3)$, which lies in both $B_3$ and $B_3^T$, by $2$. The
union is $R_{\Phi^-}$, and $K^-(v;4,6)$ has four elements.}\label{fig:freerise}
\end{figure}

On the plus side, by reversal (Section~\ref{subsec:reversal}), $\Phi^+(v;j,k)$ consists of the $\tau_{kl}(v)$ with
$l>k$, $v(l)>j$ and no $s\in(k,l)$ with $j<v(s)<v(l)$, and their supports are the reflected rectangles.

\subsection{Locality}
\begin{lemma}[row locality]\label{lem:rowloc}
Let $y$ be a permutation and $y(h)=m$. Call $a<h$ a \emph{free rise} into $h$ if $y(a)<m$ and no $s\in(a,h)$ has
$y(a)<y(s)<m$, and let $D=\bigcup_a[a,h)\times[y(a),m)$ over the free rises $a$. If $r$ is neither $h$ nor a free rise,
then the four cells $(r-1,y(r)-1)$, $(r-1,y(r))$, $(r,y(r)-1)$, $(r,y(r))$ lie outside $D$. Consequently, if
$C_x=C_y$ at these four cells then $x(r)=y(r)$.
\end{lemma}

\begin{proof}
For $r>h$ both row sections of $D$ are empty. For $r<h$, the sections of $D$ on rows $r-1$ and $r$ coincide, since
$r$ is not a corner: both are empty, or both are $[z,m)$ with $z$ the value of the last free rise before $r$. If
$y(r)<m$, freeness of that rise forces $y(r)<z$. If $y(r)>m$, both thresholds are at least $m$. ($y(r)=m$ means
$r=h$.) Then $[x(r)>q]=[y(r)>q]$ at $q=y(r)-1$ and $q=y(r)$ by (R2), so $x(r)=y(r)$.
\end{proof}

\begin{lemma}[locality]\label{lem:locality}
Every $x\in K^-(v;j,k)$ agrees with $v$ outside $E=\mathcal A\cup v(\mathcal A)\cup\{j,k\}$.
\end{lemma}

\begin{proof}
$B$ is the free-rise staircase of the permutation $v$ into position $j$. $B^T$ is the free-rise staircase into
position $k$, where $v(k)=j$, and its free rises are $v(\mathcal A)$: under $s\mapsto v(s)$, a point in
$(i,j)\times(v(i),k)$ corresponds to a point in the transpose rectangle. For $r\notin E$ apply
Lemma~\ref{lem:rowloc} to both staircases. The four cells are outside $B\cup B^T$, so $x(r)=v(r)$.
\end{proof}

\begin{lemma}[compression keeps the active set]\label{lem:compress}
With $E$ as above, the standardisation of $v|_E$ has as active set the image of $\mathcal A$, and its generator
supports are the images of the $S_i$.
\end{lemma}

\begin{proof}
An inactive index $i$ with $v(i)<k$ has a blocker. The blocker of largest value is itself active, since a later
larger value below $k$ would block it too. So it lies in $\mathcal A\subseteq E$ and still blocks $i$ after
compression. The rectangles have their corners in $E$, so they compress to rectangles.
\end{proof}

\begin{corollary}[stability]\label{cor:stable}
Let $y\in\I_n$, viewed in $\I_N$ with $N\ge n+1$. Then every element of $K^\pm(y;j,k)$ fixes $n+2,\dots,N$, and
$K^\pm(y;j,k)$ is the same set for every $N\ge n+1$.
\end{corollary}

\begin{proof}
On the minus side $E\subseteq[n]$. On the plus side, a generator $\tau_{kl}$ with $l>n+1$ is blocked by the fixed
point $n+1$, since $j<n+1<v(l)=l$; so the plus active set lies in $[n+1]$, and so does $E$. By
Lemma~\ref{lem:locality} and its reversal, every element of $K^\pm$ agrees with $y$ off $E$. The rank conditions that
define $K^\pm$ on $E$ do not depend on $N$, by (R6).
\end{proof}

\begin{lemma}[one generator]\label{lem:onegen}
If $\Phi^-(y;j,k)=\{g\}$ then $K^-(y;j,k)=\{y,g\}$. The same holds on the plus side.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:locality}, (R6) and Lemma~\ref{lem:compress} it suffices to work on the standardised
$E=\mathcal A\cup y(\mathcal A)\cup\{j,k\}$, whose active set is the image of $\mathcal A$. Since $\Phi^-=\{g\}$,
\eqref{eq:markedvalues} gives $\mathcal A=\{i\}$, or, for a fixed mark, $\mathcal A=\{i,c\}$ with $\tau_{ij}=\tau_{cj}$.
We go through the six configurations after compression.
\begin{itemize}[leftmargin=2em]
\item Rows 4 and 5. After compression $c$ is also active: the only point between $c$ and $j$ is $i$, or there is
  none, and it does not block. Also $g_c\ne g_i$, since they differ at $j$ by \eqref{eq:markedvalues}. So
  $|\Phi^-|\ge2$, and these rows do not occur.
\item Row 1: $E=\{i,j\}$ with base $12$; the involutions above it are $12$ and $21=g$.
\item Row 2: $E=\{i,c,j\}$ with base $213$ and $g=321$. The involutions above $213$ in $\I_3$ are $213$ and $321$;
  the involution $132$ has the same length as $213$ and is incomparable with it.
\item Row 3: $E=\{i,j,k\}$ with base $132$ and $g=321$; again only $132$ and $321$.
\item Row 6: $E=\{i,j,c,k\}$ with base $3412$ and $g=4321$. The involutions above $3412$ are $3412$ and $4321$, since
  $4231$ has the same length as $3412$.
\end{itemize}
In every case the involutions above the base are only $y$ and $g$, so the support condition is not needed. The plus
side follows by reversal.
\end{proof}

Rows 4 and 5 show why the hypothesis matters: for the base $2143$ with marked orbit $(3,4)$, both $3412$ and $4231$
are generators, as in the example of the introduction.

\section{The base family}\label{sec:base}

An ascent $d$ of $y$ is \emph{usable} if $y$ does not fix both $d$ and $d+1$. At a usable ascent $\theta(y)=s_dys_d$ has
the same number of two-cycles as $y$ and $\linv(\theta(y))=\linv(y)+1$.

\begin{lemma}[conjugation reduction]\label{lem:reduction}
Every $y\in\I_n$ with $c$ two-cycles is joined to
\[
  W_{n,c}=(1\;n)(2\;n{-}1)\cdots(c\;\,n{+}1{-}c)\qquad(\text{all other points fixed})
\]
by a chain $y=y_0,y_1,\dots,y_m=W_{n,c}$ with $y_{r+1}=s_dy_rs_d$ for a usable ascent $d$ of $y_r$. The involution
$W_{n,c}$ has no usable ascent.
\end{lemma}

\begin{proof}
At a usable ascent, $y(d)<y(d+1)$ and $(y(d),y(d+1))\ne(d,d+1)$, so $sys$ has length $\ell(y)+2$ and the same number of
two-cycles; $\linv$ rises by one, and the process terminates. At a terminal $y$ every ascent consists of two adjacent
fixed points. If fixed points $a<b$ have no fixed point between them and $b>a+1$, then $y(a),\dots,y(b)$ would be
strictly decreasing, contradicting $y(a)=a<b=y(b)$. So the fixed points are consecutive, every other adjacent pair is
a descent, and the decreasing segment to the left of the fixed block maps to the right of it and back. The two
segments have equal size $c$, and $y=W_{n,c}$.
\end{proof}

We prove \eqref{eq:main} by downward induction on $\linv$ along such chains, within each $(n,c)$. Here is the base.

\begin{theorem}[base family]\label{thm:base}
\eqref{eq:main} holds for $W=W_{n,c}$, regarded in $\I_N$ with $N\ge n+1$, for every marked orbit.
\end{theorem}

\begin{proof}
Put $a=c+1$ and $b=n-c$; the central fixed points are $a,\dots,b$ (possibly none). We first find the sets $K^\pm$
using Theorem~\ref{thm:freerise}.
\begin{itemize}[leftmargin=2em]
\item Marked arc $(j,n+1-j)$, $j\le c$. Minus: an index $i<j$ has $W(i)=n+1-i>k$, so $\Phi^-=\emptyset$ and
  $K^-=\{W\}$. Plus: an $l\in(k,n]$ has $W(l)<j$. The index $l=n+1$ is free, since the values strictly between
  are $W(s)<j$; larger $l$ are blocked by $n+1$. So $\Phi^+=\{z\}$, where $z$ is $W$ with the arc $(j,k)$ replaced
  by $(j,n+1)$, and $K^+=\{W,z\}$ by Lemma~\ref{lem:onegen}.
\item Marked central fixed point $r$. Minus: an active $i<r$ needs $W(i)<r$, so $i$ is central, and then $i=r-1$
  (a central fixed point in between would block). So $\Phi^-=\emptyset$ if $r=a$ and $\Phi^-=\{z_{r-1}\}$ otherwise.
  Plus: $l\in(r,b]$ is blocked unless $l=r+1$; $l\in(b,n]$ has $W(l)<r$; $l=n+1$ is blocked by $r+1$ if $r<b$. So
  $\Phi^+=\{z_r\}$, where
  \[
    z_t=W\cdot(t\;\,t{+}1)\ \ (a\le t<b),\qquad z_b=W\cdot(b\;\,n{+}1).
  \]
  By Lemma~\ref{lem:onegen}, $K^-=\{W\}$ or $\{W,z_{r-1}\}$, and $K^+=\{W,z_r\}$.
\end{itemize}

Now the polynomials. $W$ is dominant, and its involution diagram gives
\[
  P:=\hG_W=\prod_{i=1}^{c}\Bigl[x_i\prod_{h=i+1}^{n-i}(x_i\oplus x_h)\Bigr],
\]
which is symmetric in the central variables $x_a,\dots,x_b$. For a marked arc, $z$ is dominant and its involution
diagram is that of $W$ with the one extra cell $(k,j)$, so $\hG_z=(x_j\oplus x_k)P$, and \eqref{eq:main} reads
$(1+\beta\xs jk)P=P+\beta(x_j\oplus x_k)P$, which holds.

For a central fixed point we claim $\hG_{z_t}=PH_{a,t}$, where
\[
  H_{a,t}=\sum_{\emptyset\ne A\subseteq\{a,\dots,t\}}\beta^{|A|-1}\prod_{h\in A}x_h .
\]
Let $u_t=W\cdot(a\;\,t{+}1)$ for $t<b$ and $u_b=W\cdot(a\;\,n{+}1)$. Then $u_t$ is dominant, and its involution
diagram is that of $W$ together with the cells $(a,a)$ and $(h,a)$ for $a<h\le t$. (Compare $j<u(i)$ and $i<u(j)$ at
the changed endpoints; the outer arcs leave exactly the central positions free.) So
$\hG_{u_t}=P\,x_a\prod_{h=a+1}^{t}(x_a\oplus x_h)$. Conjugating by $s_a,s_{a+1},\dots,s_{t-1}$ in turn moves the left
endpoint of the new arc from $a$ to $t$ and gives $z_t$, one step lower each time. Since $P$ is symmetric in the
variables involved, it passes through each $\Dop_d$. What remains is the same recursion for the involution
$(a\;\,t{+}1)$ on the letters $a,\dots,t+1$, which ends at the simple transposition $(t\;\,t{+}1)$. Its involution
Grothendieck polynomial is the ordinary Grothendieck polynomial of $s_t$, because its only Hecke atom is $s_t$
\cite[(2.16)]{MMY2026}. By the pipe dream formula for Grothendieck polynomials \cite{FominKirillov1994}, after
relabelling the letters $a,\dots,t+1$, that polynomial is $H_{a,t}$: a subword with Demazure product $s_t$ uses
that letter at least once among its occurrences in rows $a,\dots,t$. This proves the claim. Since
$1+\beta H_{a,t}=\prod_{h=a}^{t}(1+\beta x_h)$,
\[
  S_W[K^-]=P\prod_{h=a}^{r-1}(1+\beta x_h),\qquad S_W[K^+]=P\prod_{h=a}^{r}(1+\beta x_h),
\]
and \eqref{eq:main} holds with $\xs rr=x_r$.
\end{proof}

\section{The path lemma}\label{sec:path}

The induction descends from $W_{n,c}$ one conjugation at a time, and the transport lemma is proved below only for
some kinds of step. This section shows that a step of a proved kind is always available.

Let $w\in\I_n$ be different from every $W_{n,c}$, with marked orbit $w(j)=k$, $j\le k$. For a usable ascent $d$ of $w$
put $v=sws$. Then $v$ descends at $d$, does not commute with $s$, and $w=\theta(v)$. The step at $d$ is called
\begin{itemize}[leftmargin=2em]
\item \emph{adjacent} if $\{d,d+1\}$ meets $\{j,k\}$;
\item \emph{of type A} if it is not adjacent and every generator on both sides, in $\Phi^-(v;j,k)$ and in
  $\Phi^+(v;j,k)$, descends at $d$;
\item \emph{of type C} if it is not adjacent, one side has exactly two generators of which exactly one descends, and
  every generator on the other side descends.
\end{itemize}
Steps that are not adjacent are called \emph{far}.

\begin{theorem}[path lemma]\label{thm:path}
Every $w\ne W_{n,c}$ with a marked orbit has a usable ascent whose step is adjacent, of type A, or of type C. One
such ascent is found by the following rule: (1) a usable ascent meeting the marked orbit, if there is one; (2) else
the largest usable $d<j$; (3) else the smallest usable $d>k$; (4) else any usable $d$.
\end{theorem}

We use four facts about $\tau$. (T0) $\tau_{ab}(u)$ agrees with $u$ outside $\{a,b,u(a),u(b)\}$. (T1) If $u$ has an arc
$(p,q)$ enclosing the marked orbit, $p<j\le k<q$, then every $\tau$ acting on these two orbits is the identity: nested
arcs, or a fixed point inside an arc, have no row in the table. (T2) For $r$ fixed and $i<r$, the non-identity
$\tau_{ir}(u)$ are these: if $i$ is fixed, add the arc $(i,r)$; if $i$ is an endpoint of an arc $(p,q)$ with $q<r$,
replace it by $(p,r)$ and fix $q$. (T3) Reversal, as in Section~\ref{subsec:reversal}.

We also need two length formulas. For a permutation $u$ with $u(a)<u(b)$ and $a<b$,
\begin{equation}\label{eq:transplen}
  \ell(u\,(a\;b))-\ell(u)=1+2\#\{x\st a<x<b,\ u(a)<u(x)<u(b)\}.
\end{equation}
Let $r$ be fixed by $u$.
\begin{enumerate}[label=(\roman*)]
\item If $p<r$ is fixed and $g$ adds the arc $(p,r)$, then $g=u\,(p\;r)$, $\kappa$ rises by one, and
  \begin{equation}\label{eq:addarc}
    \linv(g)-\linv(u)=1+\#\{x\st p<x<r,\ p<u(x)<r\}.
  \end{equation}
\item If $u$ has an arc $(p,q)$ with $p<q<r$ and $g$ replaces it by $(p,r)$, then $g=(q\;r)\,u\,(q\;r)$, $\kappa$ is
  unchanged, and
  \begin{equation}\label{eq:extarc}
    \linv(g)-\linv(u)=1+\alpha+\gamma,
  \end{equation}
  where $\alpha=\#\{x\in(q,r)\st p<u(x)<r\}$ and $\gamma=\#\{x\in(q,r)\st p<u(x)<q\}$.
\end{enumerate}
For \eqref{eq:extarc}, apply \eqref{eq:transplen} to $u\,(q\;r)$, which adds $1+2\alpha$, then to its inverse
$(q\;r)\,u$, whose values at $q,r$ are $p,q$ and at $x\in(q,r)$ are $u(x)$, which adds $1+2\gamma$; then halve. So
the extension is a cover if and only if $\alpha=0$. In particular a fixed point between $q$ and $r$ blocks it, and if
$r=q+1$ it is always a cover.

\begin{lemma}[ascent-free interval]\label{lem:ascfree}
Let $L<R$ with $w(R)\ge R$, and suppose no index in $[L,R-1]$ is a usable ascent. Then either $w(L)>w(R)$, or all of
$L,\dots,R$ are fixed.
\end{lemma}

\begin{proof}
If some $t\in[L,R]$ is fixed, then all later positions up to $R$ are fixed. Otherwise let $r>t$ be the first
non-fixed one. Then $r-1$ is fixed, so the comparison at $r-1$ is a descent and $w(r)<r-1$. Since $w(R)\ge R$ there
is a first ascent $s\in[r,R-1]$, and $w(s)\le w(r)<s$, so $s$ is not fixed and the ascent is usable, a
contradiction. If $L$ is fixed we are in the second case. If no position is fixed, all comparisons are descents and
$w(L)>w(R)$. Otherwise the first fixed $t>L$ has $w(L)>t$ (descents before $t$), $[t,R]$ is fixed, and injectivity
gives $w(L)>R=w(R)$.
\end{proof}

\begin{lemma}[left exterior step]\label{lem:leftext}
Let $d\le j-2$ be a usable ascent with no usable ascent in $[d+1,j-1]$. The far step at $d$ is of type A, unless
$j=k=d+2$ and $d+1$, $d+2$ are fixed, in which case it is of type C with the minus side mixed.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:ascfree} on $[d+1,j]$; note $w(j)=k\ge j$.

\emph{Case I: $b=w(d+1)>k$.} With $a=w(d)<b$, we get $v(d)=b$ and $v(d+1)=s(a)<b$; $v$ keeps the marked orbit and
has the arc $(d,b)$ enclosing it. A generator that changes position $d$ must use the orbit $(d,b)$ by (T0), and is
then the identity by (T1). So $g(d)=b$ for every generator, while $g(d+1)$ is one of $d+1$, $v(d+1)$, $j$, $k$, all
smaller than $b$. Every generator descends: type A.

\emph{Case II: $[d+1,j]$ is fixed}, so $j=k$. Usability with $w(d+1)=d+1$ gives $a=w(d)<d$. So $v$ has the arc
$(a,d+1)$ and fixes $d$ and $d+2,\dots,j$. A plus generator uses an orbit with an endpoint greater than $j$, which is
neither $(a,d+1)$ nor $d$, so it leaves $d$ and $d+1$ alone by (T0) and descends. A minus generator changes the
comparison at $d$ only through $d$ or $(a,d+1)$. Using $d$ adds the arc $(d,j)$, giving value $j$ at $d$ and $a$ at
$d+1$: still a descent. Using $(a,d+1)$ extends it to $(a,j)$ by (T2) and leaves $d$, $d+1$ fixed: an ascent. If
$j>d+2$, the fixed point $d+2$ lies between $d+1$ and $j$ with $a<d+2<j$, so by \eqref{eq:extarc} the extension is
not a cover: type A. If $j=d+2$ the extension is a cover by \eqref{eq:extarc}, and it ascends. Counting all minus
generators: a fixed $i<d$ has the fixed point $d$ in $(i,j)$ and is not a cover by \eqref{eq:addarc}; $i=d$ gives a
cover by \eqref{eq:addarc} (the only intervening position is $d+1$, with value $a<d$), which descends; an arc $(p,q)$
with $q<d$ has $p<d<j$ and the fixed point $d$ between $q$ and $j$, and is blocked by \eqref{eq:extarc}; the only arc
ending at $d+1$ is $(a,d+1)$. So the minus side consists of the descending addition of $(d,j)$ and the ascending
extension: two distinct generators. Type C.
\end{proof}

By reversal (T3): if $d\ge k+1$ is a usable ascent with no usable ascent in $[k,d-1]$, then the far step at $d$ is of
type A, or of type C with $j=k=d-1$ and the plus side mixed.

\begin{lemma}\label{lem:nousable}
The involutions of $[n]$ with no usable ascent are exactly the $W_{n,c}$.
\end{lemma}

\begin{proof}
If $w(1)=1$ then, by induction, $w$ fixes everything: a non-fixed $t+1$ after the fixed points $1,\dots,t$ would be a
usable ascent at $t$. Otherwise $w(1)=m>1$. If $m<n$ then $w(m)=1<w(m+1)$ is a usable ascent at $m$. So $m=n$;
remove the arc $(1,n)$ and repeat on $[2,n-1]$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:path}]
Let $\mathcal U$ be the set of usable ascents of $w$, nonempty by Lemma~\ref{lem:nousable}. If some $d\in\mathcal U$
meets $\{j,k\}$, the step is adjacent. Otherwise, if some usable $d<j$ exists, the largest one satisfies $d\le j-2$
and Lemma~\ref{lem:leftext} applies. Otherwise, if some usable $d>k$ exists, the smallest one satisfies the reversed
lemma ($k$ itself is excluded). Otherwise every usable $d$ has $j<d<d+1<k$, so $j<k$. For $i<j$,
Lemma~\ref{lem:ascfree} on $[i,j]$ gives $w(i)>k$, since the all-fixed case is impossible as $w(j)=k>j$; by reversal
$w(l)<j$ for $k<l\le n$. Pick $d\in\mathcal U$. Then $s$ fixes every label outside $(j,k)$, so $v$ agrees with $w$ at
$j$, at $k$ and at every position outside $[j,k]$. A minus generator $\tau_{ij}(v)$ moves only points of
$\{i,j,v(i),k\}$, which avoids $(j,k)$ since $v(i)=w(i)>k$. A plus generator $\tau_{kl}(v)$ moves only points of
$\{k,l,j,v(l)\}$ with $v(l)<j$, or $l$ a fixed point beyond $n$. So no generator touches $d$ or $d+1$, and all
descend: type A.
\end{proof}

For a marked arc the chosen step is adjacent or of type A; type C occurs only for fixed marks.

\section{Far steps}\label{sec:far}

\emph{Setting.} In this section $v\in\I_N$ descends at $d$ and does not contain the arc $(d,e)$, $e=d+1$; put
$A=v(d)>B=v(e)$ and $w=svs=\theta(v)$. The marked orbit $(j,k)$ is disjoint from $\{d,e\}$. We work on the minus side,
with $G=\Phi^-(v;j,k)$ and $H=\{g\in G\st g\text{ descends at }d\}$; the plus side follows by reversal. Since $A\ne e$,
the permutation $s$ preserves the set of values $\ge A$: it moves only $d$ and $e$, which lie on the same side of $A$.

Two facts hold for every generator $g=\tau_{ij}(v)\in G$, with $c=v(i)$.
\begin{enumerate}[label=(\roman*)]
\item Its local set $\{i,c,j,k\}$ contains at most one of $d$, $e$; otherwise $\{i,c\}=\{d,e\}$ and $v$ has the arc
  $(d,e)$.
\item Every new arc of $g$ contains $j$ or $k$ (read off the table of Section~\ref{sec:freerise}). So $g$ never has the
  arc $(d,e)$, and if $g$ descends it does not commute with $s$.
\end{enumerate}

\subsection{The witness}
\begin{lemma}[witness]\label{lem:witness}
Every $g\in G$ satisfies $\Delta_g(d-1,A-1)=\Delta_g(d,A-1)=0$, hence $g(d)\ge A$. Moreover
$\Delta_g(d+1,A-1)=[g(e)>A]$, which is $0$ if and only if $g$ descends.
\end{lemma}

\begin{proof}
First a local fact: for a non-marked point $x$ of the local set, $g(x)>v(x)$ and $\Delta_g(x-1,v(x)-1)=0$. The values
rise because, in the six rows of the table, the non-marked points are $i$ and $c$, and their new values are $j$, $k$,
or a fixed value above the old one (for example in row 6, $g(i)=k>c$ and $g(c)=j>i$). For the rank cell: among the
positions of the local set before $x$, the number of values $\ge v(x)$ is the same before and after the move. Row by
row, the smaller non-marked point has no earlier local position. For the larger one the earlier local positions are
the smaller non-marked point, whose old and new values both exceed $v(x)$, and, in row 6 only, $j$; the positions $i,j$
carry the values $\{c,k\}$ before and $\{k,c\}$ after.
\begin{itemize}[leftmargin=2em]
\item If $d$ is in the local set, it is a non-marked point, and $\Delta_g(d-1,A-1)=0$ by the local fact. As $g(d)>A$,
  $\Delta_g(d,A-1)=\Delta_g(d-1,A-1)+[g(d)\ge A]-[A\ge A]=0$. The point $e$ is unchanged, $g(e)=B$, so
  $\Delta_g(d+1,A-1)=[B\ge A]-[B\ge A]=0$, and $g$ descends since $g(d)>A>B$.
\item If $d$ is not in the local set, the restriction formula (R5) for the cover $g$ has every outside term zero; the
  term at $t=d$ is $\Delta_g(d-1,A)=0$. The value $A$ is outside the local set, which is $v$-stable, so $g^{-1}(A)=d$
  and $\Delta_g(d-1,A-1)=\Delta_g(d-1,A)=0$. Then $g(d)=A$ gives $\Delta_g(d,A-1)=0$, and
  $\Delta_g(d+1,A-1)=[g(e)\ge A]-[B\ge A]=[g(e)>A]$, as $g(e)\ne A$. This is $0$ exactly when $g(e)<A=g(d)$.\qedhere
\end{itemize}
\end{proof}

\subsection{The far generator law}
\begin{proposition}\label{prop:fargen}
$\Phi^-(w;j,k)=\theta(H)=\{shs\st h\in H\}$.
\end{proposition}

\begin{proof}
If a local set meets $\{d,e\}$ at most once, $s$ preserves its internal order, so applying $s$ to the table gives
$s\,\tau_{ij}(z)\,s=\tau_{s(i),s(j)}(szs)$; here $s(j)=j$.

($\supseteq$) For $h=\tau_{ij}(v)\in H$, $h$ is non-commuting by (ii), so $\theta(h)=shs=\tau_{s(i),j}(w)$ with
$s(i)<j$, since the step is far. Its length is $\linv(h)-1=\linv(v)=\linv(w)+1$, so it lies in $\Phi^-(w)$.

($\subseteq$) Let $\psi=\tau_{i'j}(w)\in\Phi^-(w)$. If $\psi$ descends at $d$, then $w<\psi$ with $w$ ascending, so
$v=\theta(w)\le\psi$ by (R9b), and equal lengths give $\psi=v$. But a nontrivial $\tau$ changes the partner of $j$
(in every row), while $v(j)=w(j)$ since $j,k$ avoid $\{d,e\}$. So $\psi$ ascends. Suppose $\psi$ commutes with $s$;
then it fixes $d$ and $e$. Its local set meets $\{d,e\}$ at most once ($w$ has no arc $(d,e)$), and $w$ does not fix
both ($w$ is non-commuting), so exactly one of $d$, $e$ becomes fixed. The table creates a fixed non-marked point only
as the upper endpoint of an old arc (rows 2 and 5). If that point is $e$, then $d$ was already fixed in $w$ and
$w(d)=d>w(e)$, because the lower endpoint of the old arc is less than $d$: a descent, a contradiction. So the old arc
is $(a,d)$ with $a<d$, $e$ is fixed in $w$, and the new partner of $a$ is $j$ or $k$, both greater than $e$. Then the
outside term of (R5) at $t=e$ is $\Delta_\psi(d,e)\ge1$ (position $a$ now carries a value above $e$, position $d$ does
not), so $\psi$ is not a cover, a contradiction. Hence $\psi$ is non-commuting, $\theta(\psi)=s\psi s=\tau_{s(i'),j}(v)$
has length $\linv(v)+1$ and descends, so it lies in $H$, and $\psi=\theta(\theta(\psi))$.
\end{proof}

\subsection{The selector}
The next theorem is the main tool for far steps. Multiplying by $s$ on the right changes only row $d$ of the rank
matrix, and the new row $d$ is a mixture of rows $d-1$ and $d+1$. If a column $t-1$ is known where the old row $d$
agrees with row $d+1$ on one side and with row $d-1$ on the other, the mixture is a fixed rule, which we call a
\emph{selector}: to the left of the column it copies row $d+1$, and from the column on it copies row $d-1$
(Figure~\ref{fig:selector}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.55]
  \foreach \r/\lab in {0/{d-1},1/{d},2/{d+1}} {
    \node[font=\small,anchor=east] at (-0.3,-\r) {row $\lab$};
    \foreach \q in {0,...,10} \draw[gray!50] (\q,-\r+0.5) rectangle (\q+1,-\r-0.5);
  }
  \fill[blue!25] (0,-1.5) rectangle (5,-2.5);
  \fill[blue!25] (0,-0.5) rectangle (5,-1.5);
  \fill[orange!35] (5,0.5) rectangle (11,-0.5);
  \fill[orange!35] (5,-0.5) rectangle (11,-1.5);
  \foreach \r in {0,1,2} \foreach \q in {0,...,10} \draw[gray!50] (\q,-\r+0.5) rectangle (\q+1,-\r-0.5);
  \draw[very thick] (5,1.1) -- (5,-2.9);
  \node[font=\small,anchor=south] at (2.5,0.6) {$Q<t$};
  \node[font=\small,anchor=south] at (8,0.6) {$Q\ge t$};
  \node[font=\scriptsize] at (2.5,-1) {copy of row $d+1$};
  \node[font=\scriptsize] at (8,-1) {copy of row $d-1$};
\end{tikzpicture}
\caption{The selector \eqref{eq:selector}. When $u$ and $v$ both satisfy $u(d)\ge t>u(e)$, row $d$ of the rank
difference after right multiplication by $s$ is row $d+1$ of the old difference in the columns $Q<t$ (blue) and row
$d-1$ in the columns $Q\ge t$ (orange). All other rows are unchanged. Nonnegativity and supports are carried along.}
\label{fig:selector}
\end{figure}

\begin{theorem}[selector]\label{thm:selector}
Let $v$ be non-commuting and descending at $d$, and let $H'$ be a family of involutions $\ge v$. Suppose there is
$t$ with $A\ge t>B$ and $t\ne e$ such that $\Delta_h(p,t-1)=0$ for $p=d-1,d,d+1$ and every $h\in H'$. Let
$R=R_{H'}$ and $R'=\bigcup_{h\in H'}\supp(C_{shs}-C_w)$. Then
\[
  \theta\bigl(K(v,R)\bigr)=K(w,R'),
\]
every element of $K(v,R)$ descends and is non-commuting, and every element of $K(w,R')$ ascends and is
non-commuting.
\end{theorem}

\begin{proof}
Put $T=t-1$. The three cells $(d-1,T)$, $(d,T)$, $(d+1,T)$ lie outside $R$, so every $u\in K(v,R)$ has
$[u(d)>T]=[A>T]=1$ and $[u(e)>T]=[B>T]=0$:
\begin{equation}\label{eq:cut}
  u(d)\ge t>u(e).
\end{equation}
A commuting descending $u$ has $u(d)=e$ and $u(e)=d$, and satisfies \eqref{eq:cut} only if $t=e$; so $u$ is
non-commuting.

\emph{Row selector.} Let $u$ and $v$ both satisfy \eqref{eq:cut} and put $\Delta=C_u-C_v$. By (R8) the ranks of $us$
and $vs$ differ from those of $u$ and $v$ only on row $d$, where
$C_{us}(d,Q)=C_u(d-1,Q)+[u(e)>Q]=C_u(d+1,Q)-[u(d)>Q]$. For $Q<t$ both $u(d)$ and $v(d)$ exceed $Q$, so
$C_{us}(d,Q)=C_u(d+1,Q)-1$, likewise for $v$, and the difference is $\Delta(d+1,Q)$. For $Q\ge t$ both $u(e)$ and
$v(e)$ are at most $Q$, so $C_{us}(d,Q)=C_u(d-1,Q)$ and the difference is $\Delta(d-1,Q)$. So
\begin{equation}\label{eq:selector}
  (C_{us}-C_{vs})(d,Q)=\begin{cases}\Delta(d+1,Q) & Q<t,\\ \Delta(d-1,Q) & Q\ge t,\end{cases}
\end{equation}
and all other cells are unchanged. This selector preserves nonnegativity and maps the support of $\Delta$ onto the
support of the selected function, and selecting commutes with taking unions of supports of nonnegative functions.

\emph{Column selector.} For any permutation $p$, $C_p(P,Q)=P-Q+C_{p^{-1}}(Q,P)$, so column operations are row
operations on inverses. The inverse $(us)^{-1}=su^{-1}=su$ has the values $s(u(d))$, $s(u(e))$ at $d$, $e$, and since
$t\ne e$, $s$ preserves the cut ``$>T$''. So these values again satisfy \eqref{eq:cut}, and likewise for $v$. Applying
\eqref{eq:selector} to the inverses, left multiplication by $s$ acts on column $d$ by the selector (column $d+1$ for
$P<t$, column $d-1$ for $P\ge t$). The corner is covered by applying the row selector and then the column selector.

So $C_{sus}-C_w$ is obtained from $\Delta_u$ by two selectors. It is nonnegative, and its support lies in the image of
$R$, which is $R'$ (apply the same selectors to each $h$). This proves $\theta(K(v,R))\subseteq K(w,R')$, including
$sus\ge w$.

\emph{Reverse.} The selectors preserve the zeros at the witness cells, (R8) does not touch column $T$ (as $T\ne d$),
and $w(d)=s(B)<t\le s(A)=w(e)$. So every $x\in K(w,R')$ satisfies $x(d)<t\le x(e)$, and $x$ is non-commuting, since a
commuting ascending $x$ fixes $d$ and $e$ and the cut would force $t=e$. The same computation with an ascending
witness gives the inverse selectors (row $d$ copies row $d-1$ for $Q<t$ and row $d+1$ for $Q\ge t$, and similarly for
columns), and they map $R'$ back onto $R$ since $s(shs)s=h$. Hence $sxs\ge v$ with support in $R$, that is,
$\theta(x)\in K(v,R)$.
\end{proof}

\begin{corollary}[all-descending far side]\label{cor:alldesc}
If every minus generator descends at $d$, then every element of $K^-(v)$ descends and $\theta(K^-(v))=K^-(w)$. In
particular (TD) holds on this side.
\end{corollary}

\begin{proof}
Lemma~\ref{lem:witness} gives the hypothesis of Theorem~\ref{thm:selector} with $t=A$ and $H'=G$; here $t\ne e$ since
$v$ does not contain $(d,e)$. Proposition~\ref{prop:fargen} with $H=G$ gives $R'=R_{\Phi^-(w)}$. So
$\theta(K^-(v))=K^-(w)$, all of $K^-(v)$ descends, and each $\theta(u)$ ascends and so is not in $K^-(v)$. In (TD) the
ascent condition is vacuous and the image of the boundary is $\theta(K^-(v))=K^-(w)$.
\end{proof}

\subsection{Mixed far sides}
From now on $G$ may contain ascending generators. Put $K=K(v,R_G)=K^-(v)$ and
\[
  F=\{u\in K\st u(e)<A\},
\]
the \emph{witness face}.

\begin{lemma}[descending boundary]\label{lem:boundary}
Every $u\in K$ has $u(d)\ge A$. Every $u\in F$ descends and is non-commuting, and
\[
  \{u\in K\st u\text{ descends},\ \theta(u)\notin K\}=F .
\]
Also $K(v,R_H)\subseteq F$.
\end{lemma}

\begin{proof}
Lemma~\ref{lem:witness} puts $(d-1,A-1)$ and $(d,A-1)$ outside $R_G$, so $\Delta_u=0$ there and $u(d)\ge A$. Then
$u\in F$ gives $u(d)\ge A>u(e)$, a descent; a commuting descent would need $A=e$. For $u\in F$,
$C_{us}(d,A-1)=C_u(d-1,A-1)+[u(e)\ge A]=C_v(d-1,A-1)$, and left multiplication by $s$ preserves the cut ``$>A-1$''
($A\ne e$), so $C_{\theta(u)}(d,A-1)=C_v(d-1,A-1)=C_v(d,A-1)-1$. Thus $\theta(u)\not\ge v$, and $\theta(u)\notin K$.

Conversely let $u\in K$ descend with $u(e)\ge A$. Then $us\ge v$: off row $d$ nothing changes, and
$C_{us}(d,Q)=C_u(d-1,Q)+[u(e)>Q]\ge C_v(d-1,Q)+[A>Q]=C_v(d,Q)$. If $u$ commutes, $\theta(u)=su=us\ge v$. Otherwise
$su=(us)^{-1}\ge v^{-1}=v$ and $(su)(e)=s(u(e))\ge A$, so the same argument gives $sus\ge v$. Since
$v\le\theta(u)\le u$ and $u\in K$, (R7) gives $\theta(u)\in K$.

Finally, every $h\in H$ descends, so $\Delta_h(d+1,A-1)=0$ by Lemma~\ref{lem:witness}. The cell $(d+1,A-1)$ is
outside $R_H$, and every $x\in K(v,R_H)$ has $x(e)<A$.
\end{proof}

\begin{lemma}[region profile]\label{lem:profile}
If $Q\ge A$ and $(e,Q)\in R_G$ then $(d,Q)\in R_G$.
\end{lemma}

\begin{proof}
By Corollary~\ref{cor:staircase}, $R_G=B\cup B^T$.
\emph{$B$ part.} Let $(e,Q)\in B_i$, so $i\le e<j$ and $v(i)\le Q<k$. If $i\le d$ then $(d,Q)\in B_i$. Otherwise $i=e$
is active and $A\le Q<k$. Then $d$ is active: $A<k$, $d<j$, and a blocker $r\in(d,j)$ with $A<v(r)<k$ cannot be $e$
(as $v(e)=B<A$), so $r\in(e,j)$ with $v(r)\in(A,k)\subseteq(B,k)$, and $r$ would block $e$. Hence
$(d,Q)\in B_d=[d,j)\times[A,k)$.
\emph{$B^T$ part.} Let $(e,Q)\in B_i^T$, so $v(i)\le e<k$ and $i\le Q<j$. If $v(i)\le d$ then $(d,Q)\in B_i^T$.
Otherwise $v(i)=e$, so $i=B$ is active, and $A\le Q<j$ gives $A<j$. Then $A$, the position with value $d$, is active:
$d<k$, and a blocker $r\in(A,j)$ with $d<v(r)<k$ has $v(r)\ne e$ (the value $e$ sits at $B<A$), so $v(r)>e$, and $r$,
which lies in $(B,j)$, would block $B$. Hence $(d,Q)\in B_A^T=[d,k)\times[A,j)$.
\end{proof}

\begin{theorem}[ascent pairing]\label{thm:ascpair}
If $u\in K$ ascends at $d$ then $\theta(u)\in K$.
\end{theorem}

\begin{proof}
Let $a=u(d)<b=u(e)$; $a\ge A$ by Lemma~\ref{lem:boundary}. Put $z=us\ge u\ge v$. Only row $d$ changes (R8), and only
at $a\le Q<b$, where $C_z(d,Q)=C_u(d+1,Q)$. Since $Q\ge A>B$, $C_v(d,Q)=C_v(d+1,Q)$, so
$C_z(d,Q)-C_v(d,Q)=\Delta_u(d+1,Q)$. This is $0$ unless $(d+1,Q)\in R_G$, and then $(d,Q)\in R_G$ by
Lemma~\ref{lem:profile}. So $z\ge v$ and $\supp(C_z-C_v)\subseteq R_G$. The permutation $z$ need not be an involution;
this step uses only that $u\ge v$ has the ascending values $a<b$ at $d,e$ with $a\ge A$ and rank differences
supported in $R_G$.

If $u$ commutes, it fixes $d$ and $e$ and $\theta(u)=us=z$. Otherwise $z^{-1}=su$, whose values at $d,e$ are
$s(a)<s(b)$ (the order flips only if $\{a,b\}=\{d,e\}$, the commuting case), both at least $A$. The difference
$C_{z^{-1}}-C_v$ is the transpose of $C_z-C_v$, by (R3) for $v$ and the inverse relation for $z$, and $R_G$ is
symmetric; so $z^{-1}\ge v$ with support in $R_G$. The first step applied to $z^{-1}$ gives $z^{-1}s\ge v$ with support
in $R_G$, and $z^{-1}s=sus=\theta(u)$ is an involution, so it lies in $K$.
\end{proof}

\begin{theorem}[face identity for one descending generator]\label{thm:face}
If $|H|=1$ then $F=K(v,R_H)$.
\end{theorem}

\begin{proof}
$K(v,R_H)\subseteq F$ is Lemma~\ref{lem:boundary}. If $G$ has no ascending generator then $R_G=R_H$ and
$F\subseteq K=K(v,R_H)$; so assume an ascending generator exists. Let $H=\{h\}$, let $\mathcal A$ be the active set,
and $E=\mathcal A\cup v(\mathcal A)\cup\{j,k\}$.

\emph{Step 1: $E=\{d,A,e,B,j,k\}$.}
(a) Each ascending $g_i$ changes $e$: $g_i(e)>g_i(d)\ge A>B$ (Lemma~\ref{lem:witness}). A move changes only the orbit
of $i$ and the marked orbit, so $i=e$ or $i=B$.
(b) If $i=e$: then $e<j$, and $A<g_e(e)\le k$, since the table gives $g_i(i)\in\{i,j,k\}$ with $g_i(i)\le k$. A blocker
$r\in(d,j)$ for $d$ with $A<v(r)<k$ is not $e$ (whose value is $B<A$), and if $r>e$ it would block $e$. So $d$ is
active.
(c) If $i=B\ne e$: the table gives $g_B(e)\le j$. (If $e<B$ we are in row 2 or 4 and the value is $j$; if
$B<e<j$, $e$ becomes fixed; if $B<j<e$, row 6 gives the value $j$.) So $B<A<j$ and $e<k$. A blocker $r\in(A,j)$ for
$A$ (whose value is $d$) has $v(r)>e$, since the value $e$ is at $B<A$, and it would block $B$. So $A$ is active.
In both cases $d,A\in E$. Every non-marked orbit in $E$ contains an active index; ascending generators have their
index in the orbit of $e$; distinct orbits give distinct generators, by \eqref{eq:markedvalues}, or by $\min(i,c)$ for
a fixed mark. As $|H|=1$, there is at most one other non-marked orbit, and the orbit $\{d,A\}$ is one; it differs from
$\{e,B\}$, since otherwise $v$ has the arc $(d,e)$. So $E=\{d,A,e,B,j,k\}$ and the unique descending generator $h$
belongs to the orbit of $d$.

\emph{Step 2: compression.} By Lemma~\ref{lem:locality} every $x\in K$ agrees with $v$ off $E$. By (R6) and
Lemma~\ref{lem:compress} the problem compresses to the standardisation of $v|_E$ with its full free-rise family;
$d$ and $e$ stay adjacent, and the face condition $x(e)<A$ compresses to the same condition.

\emph{Step 3: the cores.} The orbits $\{d,A\}$ and $\{e,B\}$ are not both fixed, since $v(d)>v(e)$.
For a fixed mark, the active set is $v$-stable (for $j=k$ the transpose of an empty free-rise rectangle is empty, so
partners of active indices are active), and $v$ is decreasing on it with the mark largest; the core is $3214$ or
$43215$.
For a two-cycle mark, every non-marked orbit has an active endpoint, and active values decrease, so no two non-marked
orbits are disjoint and a fixed point lies inside every arc. All left endpoints and the fixed point come before all
right endpoints and before $j$, and $k$ is the largest label. Every right endpoint $r<j$ is active: if its partner $l$
is inactive, $r$ is the active endpoint of its orbit; if $l$ is active and $r$ is blocked by $t\in(r,j)$ with
$l<v(t)<k$, freeness of $l$ forces $v(t)<r$, and then the position $v(t)\in(l,r)$, with value $t\in(r,k)$, blocks $l$.
Left endpoints whose partner exceeds $j$ are active, and active values decrease. One arc and one fixed point give the
cores $32154$ and $42513$; two arcs give $546213$ (no right endpoint below $j$), $351624$ and $532614$ (one), and
$432165$ (two). The generator sets (free-rise test and the table) and the far non-commuting descents $d$ with their
$H$ are as follows.
\begin{center}\footnotesize
\begin{tabular}{@{}lllll@{}}
\toprule
$v$ & $j$ & active & $G$ & $d$ : $H$\\
\midrule
3214 & 4 & 1,2,3 & 3412, 4231 & 1 : 4231;\quad 2 : 3412\\
43215 & 5 & 1,2,3,4 & 45312, 53241 & 1 : 53241;\quad 3 : 45312\\
32154 & 4 & 1,2,3 & 52341, 35142, 42513 & 1 : 52341, 42513;\quad 2 : 35142\\
42513 & 3 & 1,2 & 52431, 45312 & 1 : 52431\\
546213 & 3 & 1,2 & 645231, 564312 & 1 : 645231;\quad 4 : 564312\\
351624 & 4 & 2,3 & 361542, 456123 & 2 : 361542\\
532614 & 4 & 1,2,3 & 632541, 563412, 546213 & 1 : 632541, 546213\\
432165 & 5 & 1,2,3,4 & 632451, 463152, 456123, 532614 & 1 : 632451, 532614;\quad 3 : 463152, 456123\\
\bottomrule
\end{tabular}
\end{center}
In $351624$ the index $1$, with value $3$, is blocked by position $2$, with value $5$ (Figure~\ref{fig:freerise}); in
the other cores every $i<j$ is active. For fixed marks the two indices of one orbit give one generator. Discarding
the pairs $(v,d)$ with $|H|=2$ leaves nine.

\emph{Step 4: the nine cases.} For $x\in F$ the face inequality and the lower rank bounds force one old orbit:
\begin{itemize}[leftmargin=2em]
\item $3214$, $d=1$: $x(2)<3$ and $C_v(2,1)=2$ force $x(2)=2$.
\item $3214$, $d=2$: $x(3)<2$ forces $x(3)=1$, $x(1)=3$.
\item $43215$, $d=1$: $x(2)<4$ and $C_v(2,2)=2$ force $x(2)=3$, $x(3)=2$.
\item $43215$, $d=3$: $x(4)<2$ forces $x(4)=1$, $x(1)=4$.
\item $32154$, $d=2$: $x(3)<2$ forces the pair $(1,3)$.
\item $546213$, $d=1$: $x(2)<5$ and $C_v(2,3)=2$ force $x(2)=4$, $x(4)=2$.
\item $546213$, $d=4$: $x(5)<2$ forces the pair $(1,5)$.
\item $42513$, $d=1$: $x(2)<4$, and $C_v(1,3)=1$ forces $x(1)\ge4$. If $x(2)=1$ then $x(1)=2$, impossible. If
  $x(2)=3$ then $x(3)=2$, and only $x(1)$ can exceed $3$ among the first three positions, against $C_v(3,3)=2$. So
  $x(2)=2$.
\item $351624$, $d=2$: the cell $(1,4)$ is outside $[2,4)\times[5,6)$, $[3,4)\times[1,6)$ and their transposes, so
  $C_x(1,4)=0$; with $C_x(1,2)\ge1$ this gives $3\le x(1)\le4$. Also $C_x(2,4)\ge1$ and $C_x(4,4)\ge2$, and the face
  gives $x(3)<5$. If $x(3)=2$ then $x(2)=3$ and no value above $4$ occurs among $x(1),x(2)$. If $x(3)=3$ then
  $x(1)=4$, $x(4)=1$, and only $x(2)$ can exceed $4$ among the first four positions. If $x(3)=4$ then $x(4)=3$ and
  no value is left for $x(1)$. So $x(3)=1$ and $x(1)=3$.
\end{itemize}
Deleting the forced orbit leaves the residual bases $213$, $12$, $213$, $213$, $132$, $3412$, $3412$, $3412$, $3412$
respectively, each with exactly two involutions above it, as listed in the proof of Lemma~\ref{lem:onegen}. Lifting
back gives $F\subseteq\{v,h\}\subseteq K(v,R_H)$.
\end{proof}

\begin{corollary}[mixed far side]\label{cor:mixed}
If a far side has exactly one descending generator, (TD) holds on that side.
\end{corollary}

\begin{proof}
Ascent pairing is Theorem~\ref{thm:ascpair}. By Lemma~\ref{lem:boundary} the descending $u\in K$ with
$\theta(u)\notin K$ form $F$, and $F=K(v,R_H)$ by Theorem~\ref{thm:face}. Lemma~\ref{lem:witness} gives the hypothesis
of Theorem~\ref{thm:selector} for $H'=H$ with $t=A$, and Proposition~\ref{prop:fargen} gives $R'=R_{\Phi^-(w)}$. So
$\theta(F)=K^-(w)$.
\end{proof}

By Theorem~\ref{thm:path}, every far step the induction uses is of type A or C, and each of its sides is either
all-descending (Corollary~\ref{cor:alldesc}) or has exactly one descending generator (Corollary~\ref{cor:mixed}).
So Lemma~\ref{lem:T} holds for these steps.

\section{Adjacent steps with operator \texorpdfstring{$\Dop_d$}{D}}\label{sec:adjD}

\emph{Setting.} $v$ descends at $d$ and does not contain the arc $(d,e)$, $e=d+1$; $A=v(d)>B=v(e)$ and $w=svs$. We
treat the minus side with $e$ marked and $d$ not marked. This is the row ``$e$ marked, minus'' of
Lemma~\ref{lem:T}; the row ``$d$ marked, plus'' is its reversal.

\begin{theorem}\label{thm:adjD}
Every generator in $\Phi^-(v)$ descends at $d$, $\theta(K^-(v))=K^-(w)$, and every element of $K^-(v)$ descends.
Hence (TD) holds.
\end{theorem}

\begin{proof}
There are two placements of the mark.

(a) $e$ is the right endpoint: $k=e$ and $j=B<e$. Since $v$ is non-commuting, $B\ne d$, so $j<d$. The value $d$ sits
at position $A>j$ and the value $e$ at position $j$. For an active $i<j$, $c=v(i)<e$ and $c\ne d$, so $c<d$, and the
local set $\{i,c,j,e\}$ misses $d$. In $w$ the marked orbit is $(j,d)$, and $w(p)=v(p)$ for $p<j$. The admissibility
conditions ``$c<e$'' and ``$c<d$'' agree (as $c\ne d$), and the blocking values in $(c,e)$ and in $(c,d)$ differ only
by the value $d$, which sits at $A>j$. So $v$ and $w$ have the same active sets. Each generator $g$ of $v$ has
$g(d)=A$ and $g(e)=g(k)=i<j<A$ by \eqref{eq:markedvalues}, so it descends.

(b) $e$ is the left endpoint: $j=e$ and $k=B\ge e$ ($k=e$ for a fixed mark). Then $A>k$. The index $i=d$ is not
active, since its value $A$ exceeds $k$. For $i<d$, $c\ne d$ because the value $d$ sits at $A>k$, so the local set
misses $d$, and in the old test the extra position $d$ (value $A>k$) never blocks. Also $w$ agrees with $v$ below
$d$; for $k>e$ the bound $k$ is unchanged, and for $k=e$ the conditions ``$c<e$'' and ``$c<d$'' agree. So the active
sets are equal. Each generator $g$ of $v$ has $g(d)=A>k\ge g(e)$, since by \eqref{eq:markedvalues} $g(e)$ is $c$, $e$
or $\min(i,c)$, all at most $k$. So $g$ descends.

In both cases $g$ is non-commuting, because it descends and $g(d)=A\ne e$; its local set meets $\{d,e\}$ only in
$e$; and the relabelling $s\,\tau_{ij}(v)\,s=\tau_{s(i),s(j)}(w)$ shows that $\theta(g)$ is the generator of $w$
with the same index. Conversely each generator of $w$ arises in this way, as the active sets agree. So
$\Phi^-(w)=\theta(\Phi^-(v))$.

For the witness: $d$ is outside every local set and $g(d)=A$, so, exactly as in the second case of the proof of
Lemma~\ref{lem:witness}, $\Delta_g(d-1,A-1)=\Delta_g(d,A-1)=0$ and $\Delta_g(d+1,A-1)=[g(e)>A]=0$.
Theorem~\ref{thm:selector} with $t=A$ (and $A\ne e$) and $H'=\Phi^-(v)$ gives $\theta(K^-(v))=K(w,R')$ with
$R'=R_{\Phi^-(w)}$. All of $K^-(v)$ descends and each $\theta(u)$ ascends, so it is not in $K^-(v)$, and (TD) follows.
\end{proof}

\section{Adjacent steps with operator \texorpdfstring{$\Dop_d+\beta$}{D+beta}}\label{sec:adjDb}

\emph{Setting.} $v$ descends at $d$ and does not contain the arc $(d,e)$, $e=d+1$; $a=v(d)>b=v(e)$ and $w=svs$. We
treat the minus side with $d$ marked and $e$ not marked (the row ``$d$ marked, minus''; the row ``$e$ marked, plus''
is its reversal). The marked orbit is $(j,k)=(\min(d,a),\max(d,a))$, in one of three placements:
\begin{itemize}[leftmargin=3em]
\item[(P1)] right endpoint: $a=j<d=k$;
\item[(P2)] fixed: $a=d=j=k$;
\item[(P3)] left endpoint: $d=j<k=a$, with $a\ge d+2$.
\end{itemize}
Let $G=\Phi^-(v)$, let $H$ be the set of descending members of $G$, $R_H$ the union of their supports, and
\[
  J=\supp(C_v-C_w).
\]
We prove (TDb): $\Desc K(v)\cup\theta(\Desc K(v))=K(w)$, where $K=K^-$. Here is the plan. The proof has two halves.
The first, (\(\beta\)), identifies the descending part of $K(w)$ with that of $K(v)$; it needs the generators of $w$
(Proposition~\ref{prop:Glaw}), the region they cover (Theorem~\ref{thm:region}), the fact that $J$ adds nothing
(Theorem~\ref{thm:b1}), and the fact that ascending generators do not matter for descending elements
(Theorem~\ref{thm:b2}, through the threshold-face Theorem~\ref{thm:TF}). The second, (\(\alpha\)), is an ascent
pairing inside $K(w)$ (Theorem~\ref{thm:alpha}).

\subsection{Where the generators send \texorpdfstring{$d$}{d} and \texorpdfstring{$e$}{e}}
\begin{lemma}\label{lem:gde}
Every generator $g\in G$ has $g(e)=b$, with one exception: in (P3), when $b<d$ and $b$ is active, the generator
$g_b=\tau_{b,d}(v)$ has the arc $(d,e)$, so $g_b(d)=e$ and $g_b(e)=d$; it commutes with $s$ and descends.
Consequently $H=\{g\in G\st g(d)>b\}$.
\end{lemma}

\begin{proof}
A move changes only the orbit of its index and the marked orbit. The point $e$ lies in the orbit of $i$ only if
$i=e$ or $v(i)=e$. In (P1) and (P2) all indices and their values are less than $d$: the indices satisfy $i<j\le d$,
and the values satisfy $c<k\le d$ with $c\ne d$, since $d$ is marked or $v(d)=d$. In (P3), $i<d$, so $i\ne e$, and
$v(i)=e$ means $i=b<d$; then $i<j=d<e=c<k$ is row 6 of the table, with new arcs $(b,k)$ and $(d,e)$. In every other
case $g(e)=b$, and $g$ descends exactly when $g(d)>b$. The generator $g_b$ descends ($e>d$) and has $g_b(d)=e>b$.
\end{proof}

The marked value $g_i(d)$ is read from \eqref{eq:markedvalues}: in (P1), $g_i(d)=g_i(k)=i$; in (P2), $g_i(d)=\min(i,c)$;
in (P3), $g_i(d)=c$ if $c<i$ or $c>d$, and $g_i(d)=d$ if $i\le c<d$.

\subsection{The generator law}
\begin{proposition}\label{prop:Glaw}
$\Phi^-(w)=\theta(H)\cup\{v\}$. Here $\theta(h)=shs$ for non-commuting $h$, and $\theta(g_b)=sg_b$.
\end{proposition}

\begin{proof}
In all three placements, for a non-commuting $h\in H$ the local set of $h$ meets $\{d,e\}$ only in $d$, since $e$ is
not touched (Lemma~\ref{lem:gde}). So relabelling gives $\theta(h)=\tau_{s(i),s(j)}(w)=\tau_{i,s(j)}(w)$ (as $i<d$). We
determine the active set $\mathcal A_w$ of $w$ at its marked orbit $(s(j),s(k))$ and check that it consists of the
indices of $H$ together with indices whose generator is $v$.

(P1) $a=j<d=k$. The old orbit of $e$ is $(b,e)$ with $b<j$. The involution $w$ has the marked orbit $(j,e)$ and the
point $(b,d)$, which is the only admissible new value below $e$ not present before; $b$ is active in $w$, since no
integer lies strictly between $d$ and $e$. For another candidate $i<j$, admissibility needs $c<d$ as before; if $i<b$
the point $(b,d)$ blocks it, and if $i>b$ nothing has changed. So $\mathcal A_w=\{i\in\mathcal A\st i>b\}\cup\{b\}$.
By Lemma~\ref{lem:gde}, $g_i(d)=i$, so $i>b$ exactly when $g_i\in H$. In $w$ the arcs $(b,d)$ and $(j,e)$ cross with
$b<j<d<e$, and row 6 at index $b$ gives $(b,e)$, $(j,d)$: this is $v$.

(P2) $a=d$ fixed. Here $b<d$, $v$ has the arc $(b,e)$ and fixes $d$, and $w$ has the arc $(b,d)$ and fixes $e$. Old
active indices have $i,c<d$, and neither equals $b$. The new candidates $b$ and $d$ are free: at $b$ the new value $d$
lies just below $e$, and at $d$ the interval is empty. For an old candidate, the new point $(b,d)$ blocks it if $i<b$,
the new row $d$ (value $b$) blocks it if $c<b$, and if $i>b$ and $c>b$ neither blocks; the old value $e$ at $b$ was
never a blocker. So $\mathcal A_w=\{i\in\mathcal A\st\min(i,c)>b\}\cup\{b,d\}$. The old marked value is $\min(i,c)$,
so the retained indices are exactly those of $H$. Both new indices extend $(b,d)$ to $(b,e)$ and fix $d$: they give
$v$.

(P3) $d=j<k=a$. The new marked orbit is $(e,k)$. For an old candidate $i\ne b$, $c$ is neither $d$ (that value sits at
$k$) nor $e$ (that value sits at $b$). In $w$ the new row $d$ has value $s(b)$ and blocks such a candidate exactly
when $c<b$. If $b<d$, the point at $b$ moved from value $e$ to value $d$, which has the same blocking effect for
$i<b$ ($c$ is neither, and no integer lies between $d$ and $e$) and lies before $i$ for $i>b$. So ordinary candidates
are active in $w$ exactly when they were active in $v$ and $c>b$. The candidate $i=b$ (possible only if $b<d$, with
$c=e$) has the same empty-rectangle condition before and after. The new candidate $i=d$ is always active (empty
interval, and $w(d)=s(b)<k$). So $\mathcal A_w=\{i\in\mathcal A\st v(i)>b\}\cup\{d\}$.
For ordinary indices, $g_i(d)>b$ exactly when $c>b$. Indeed, if $b<d$ and $i<b$, freeness gives $c>e$ (otherwise the
point $(b,e)$ blocks), and both hold; if $i>b$, then $c<b$ gives $g_i(d)=c<b$, while $c>b$ gives $g_i(d)\in\{c,d\}$,
both above $b$; if $b\ge e$, the possible values at most $d$ cannot exceed $b$, and the remaining case $c>d$ gives
$g_i(d)=c$. So the retained ordinary indices are those of $H\setminus\{g_b\}$. The index $b$, when active, gives in
$w$, from the arcs $(b,d)$ and $(e,k)$ with $b<d<e<k$, the move $\tau_{b,e}(w)$, which has the arc $(b,k)$ and fixes
$d$ and $e$; this is $sg_b=\theta(g_b)$. Finally $\tau_{d,e}(w)=v$: if $b<d$ it turns $(b,d),(e,k)$ into
$(b,e),(d,k)$ (row 4); if $b=e$ it turns the fixed point $d$ and the arc $(e,k)$ into $(d,k)$ (row 3); if $b>e$ it turns
$(d,b),(e,k)$ into $(d,k),(e,b)$ (row 6).

In each case every element of $\mathcal A_w$ gives either $\theta(h)$ for some $h\in H$ or $v$, and each $h\in H$
arises.
\end{proof}

\subsection{The region identity}
The set $J$ has the following shape. For $Q\ne d$, (R8) gives $C_w(d,Q)=C_v(d-1,Q)+[b>Q]$ and
$C_v(d,Q)=C_v(d-1,Q)+[a>Q]$, so the row-$d$ cells of $J$ are the $(d,Q)$ with $b\le Q<a$ and $Q\ne d$, the column-$d$
cells are their transposes, and $J$ has no other cells except possibly the corner $(d,d)$. For the corner, any
involution $x$ satisfies
\begin{equation}\label{eq:corner}
  C_x(d,d)=C_x(d-1,d+1)+\psi(x),\qquad C_{sxs}(d,d)=C_x(d-1,d+1)+\phi(x),
\end{equation}
the second for non-commuting $x$, where $\psi(x)=[x(e)\le d-1]+[x(d)\ge d+1]$ and $\phi(x)=[x(d)\le d-1]+[x(e)\ge d+2]$.
To see this, count positions $p\le d$ with values above $d$; the position of the value $d+1$ is $x(e)$, and
$C(d-1,d+1)$ is unchanged by $s$. So the corner lies in $J$ exactly when $\psi(v)>\phi(v)$.

\begin{theorem}[region identity]\label{thm:region}
$R_{\Phi^-(w)}=R_H\cup J$.
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:Glaw}, $R_{\Phi^-(w)}=J\cup\bigcup_{h\in H}\supp(C_{\theta(h)}-C_w)$. Off the cross, $\theta(h)$
and $h$ have the same ranks, and so do $w$ and $v$ (R8), so $\supp(C_{\theta(h)}-C_w)$ and $\supp\Delta_h$ agree off
the cross. Both are symmetric, so it suffices to compare the row-$d$ cells $(d,Q)$, $Q\ne d$, and the corner. Write
$\Delta'=C_{\theta(h)}-C_w$. For non-commuting $h$, (R8) gives $\Delta'(d,Q)=\Delta_h(d-1,Q)+[h(e)>Q]-[b>Q]
=\Delta_h(d-1,Q)$, using $h(e)=b$ (Lemma~\ref{lem:gde}), and $\Delta_h(d,Q)=\Delta_h(d-1,Q)+[h(d)>Q]-[a>Q]$.

($R_{\Phi^-(w)}\subseteq R_H\cup J$.) Let $\Delta'(d,Q)>0$, so that $(d-1,Q)\in\supp\Delta_h=B_i\cup B_i^T$.
\begin{itemize}[leftmargin=2em]
\item (P1): the rows of $B_i$ are less than $j\le d-1$, so $(d-1,Q)\in B_i^T=[c,d)\times[i,j)$. Then $Q\ge i>b$ (by
  Lemma~\ref{lem:gde} and the description of $H$ in the proof of Proposition~\ref{prop:Glaw}) and $Q<j=a$. So
  $b<Q<a$ and $(d,Q)\in J$.
\item (P2): $(d-1,Q)$ in $B_i$ or $B_i^T$ gives $Q\ge\min(i,c)>b$ and $Q<d=a$, so $(d,Q)\in J$.
\item (P3): if $(d-1,Q)\in B_i=[i,d)\times[c,k)$ then $Q\ge c>b$ and $Q<k=a$, so $(d,Q)\in J$. If
  $(d-1,Q)\in B_i^T=[c,k)\times[i,d)$ then $c\le d-1<d<k$, so $(d,Q)\in B_i^T$ and $\Delta_h(d,Q)>0$.
\item The commuting $g_b$ in (P3): $\theta(g_b)=sg_b$, and for $Q\ne d$, $C_{sg_b}(d,Q)=C_{g_b}(d,Q)$, so
  $\Delta'(d,Q)=\Delta_{g_b}(d,Q)+[a>Q]-[b>Q]$, which is positive only if $\Delta_{g_b}(d,Q)>0$ or $(d,Q)\in J$.
\item The corner. For non-commuting $h$, \eqref{eq:corner} gives $\Delta'(d,d)=\Delta_h(d-1,d+1)+\phi(h)-\phi(v)$ and
  $\Delta_h(d,d)=\Delta_h(d-1,d+1)+\psi(h)-\psi(v)$. If the corner is not in $J$ then $\psi(v)=\phi(v)$, and
  $\Delta_h(d,d)\ge\Delta'(d,d)$ because $\psi(h)\ge\phi(h)$ for a descending $h$: if $h(d)\le d-1$ then
  $h(e)\le d-2$ and both are $1$; if $h(e)\ge d+2$ then $h(d)\ge d+3$ and both are $1$; and the two terms of $\phi$
  cannot both be $1$ at a descent. For $g_b$: its values $d,e$ sit at $e,d$, so positions up to $d-1$ carry neither,
  and $C_{sg_b}(d,d)=\#\{p\le d-1\st g_b(p)>d\}=C_{g_b}(d-1,d+1)$; also $C_w(d,d)=C_v(d-1,d+1)+\phi(v)$ and
  $\psi(g_b)=1$, so $\Delta_{g_b}(d,d)=\Delta'(d,d)+1-\psi(v)+\phi(v)$, which is $\Delta'(d,d)+1$ when the corner is
  not in $J$.
\end{itemize}

($R_H\subseteq R_{\Phi^-(w)}$.) Let $(d,Q)\in\supp\Delta_h$ with $Q\ne d$ and $(d,Q)\notin J$, so $Q<b$ or $Q\ge a$.
In (P1) and (P2) the rows of $B_i$ are less than $j\le d$ and the rows of $B_i^T$ are less than $k\le d$, so row $d$
meets no support. In (P3) row $d$ meets only $B_i^T=[c,k)\times[i,d)$, so $Q<d<a$ and hence $Q<b$. Then
$\Delta'(d,Q)=\Delta_h(d-1,Q)$ and $\Delta_h(d,Q)=\Delta_h(d-1,Q)+[h(d)>Q]-1\le\Delta_h(d-1,Q)$, so
$\Delta'(d,Q)\ge\Delta_h(d,Q)>0$. The support $S_b=[b,d)\times[e,k)\cup[e,k)\times[b,d)$ of $g_b$ misses row $d$.
The corner is never in $R_H$: in (P1) and (P2) row $d$ meets no support; in (P3) $B_i^T$ has columns less than $d$,
$B_i$ has rows less than $d$, and $S_b$ misses row $d$.

Finally $J\subseteq R_{\Phi^-(w)}$ because $v\in\Phi^-(w)$.
\end{proof}

Since $J$ lies on the cross, rows $d-1$ and $d+1$ meet $J$ only in column $d$.

\subsection{Ascent pairing in \texorpdfstring{$K(w)$}{K(w)}}
\begin{theorem}[$\alpha$]\label{thm:alpha}
If $u\in K(w)$ ascends at $d$ then $\theta(u)\in K(w)$.
\end{theorem}

\begin{proof}
We have $\theta(u)\ge u\ge w$, and $\theta(u)$ has the ranks of $u$ off the cross (R8). Write
$\delta(p)=C_u(p,Q)-C_w(p,Q)$ for a fixed column $Q$.

\emph{Row cells $(d,Q)$, $Q\ne d$, outside $R(w):=R_{\Phi^-(w)}$.} Then $\delta(d)=0$. Since $Q\ne d$,
$C_{\theta(u)}(d,Q)=C_{us}(d,Q)=C_u(d-1,Q)+[u(e)>Q]$; this also holds when $u$ commutes, since then $u$ fixes $d,e$
and $\theta(u)=su=us$. With $C_u(d,Q)=C_u(d-1,Q)+[u(d)>Q]$ this gives
\[
  C_{\theta(u)}(d,Q)-C_w(d,Q)=[u(e)>Q]-[u(d)>Q]\in\{0,1\},
\]
which is $1$ exactly when $u(d)\le Q<u(e)$. Suppose so. Then $\delta(d-1)=[w(d)>Q]$ and $\delta(d+1)=1-[w(e)>Q]$,
where $w(d)=s(b)$ and $w(e)=s(a)$.
\begin{itemize}[leftmargin=2em]
\item $b\le Q<a$: then $(d,Q)\in J\subseteq R(w)$, contrary to assumption.
\item $Q\ge a$: $s(a)>Q$ would need $a=d=Q$, which is excluded; so $\delta(d+1)=1$, and $(e,Q)\in R(w)=R_H\cup J$,
  hence in $R_H$, since row $e$ meets $J$ only in column $d$. But no support of $H$ meets row $e$ in a column
  $Q\ge a$: in (P1) and (P2) the rows of $B_i$ are less than $d$ and those of $B_i^T$ less than $k\le d$; in (P3) row
  $e$ lies in $B_i^T=[c,k)\times[i,d)$ only for $Q<d<a$, and $S_b$ meets row $e$ only in the columns $[b,d)$. A
  contradiction.
\item $Q<b$: $s(b)\le Q$ would need $b=e$ and $Q=d$, which is excluded; so $\delta(d-1)=1$ and $(d-1,Q)\in R_H$. In
  (P1) and (P2) the supports meeting row $d-1$ have columns at least $i>b$ or at least $\min(i,c)>b$, impossible for
  $Q<b$. In (P3), $B_i$ gives $Q\ge c>b$, impossible; $B_i^T=[c,k)\times[i,d)$ contains $(d-1,Q)$ only if $c\le d-1$,
  and then it also contains $(d,Q)$, so $(d,Q)\in R_H\subseteq R(w)$; and $S_b$ meets row $d-1$ only in columns at
  least $e>b$. A contradiction.
\end{itemize}
Column cells follow by symmetry, since $u$, $\theta(u)$ and $w$ are involutions.

\emph{The corner.} If $u$ commutes (fixes $d,e$), $C_{su}(d,d)=C_u(d,d)+1$ by (R8). If not, \eqref{eq:corner} gives
$C_{\theta(u)}(d,d)-C_u(d,d)=\phi(u)-\psi(u)$, and at an ascent this is positive only if $u(d)\le d$ and $u(e)\ge d+1$.
So suppose the corner is outside $R(w)$, so that $C_u(d,d)=C_w(d,d)$, and that $u(d)\le d$ and $u(e)\ge d+1$. Then
\[
  C_u(d-1,d)-C_w(d-1,d)=[w(d)>d],\qquad C_u(d+1,d)-C_w(d+1,d)=1-[w(e)>d].
\]
\begin{enumerate}[label=(\roman*)]
\item $w(d)\le d$ and $w(e)>d$: then $b\le d-1$ or $b=e$, and $a\ge d+2$ or $a=d$. The three possibilities
  $(b\le d-1,\ a\ge d+2)$, $(b\le d-1,\ a=d)$, $(b=e,\ a\ge d+2)$ give $\psi(v)=2,1,1$ and $\phi(v)=0$, so the corner
  is in $J$.
\item $w(e)\le d$: $s(a)\le d$ means $a\le d-1$ ($a=e$ is excluded), so we are in (P1), and $(e,d)\in R(w)$. This
  cell is not in $J$ (the column-$d$ cells of $J$ have rows in $[b,a)\subseteq[1,d-1]$) and not in $R_H$ (in (P1)
  no support meets row $e$). A contradiction.
\item $w(d)>d$: $s(b)>d$ means $b\ge d+2$ ($b=d$ would be the arc $(d,e)$), so $a>b\ge d+2$ and we are in (P3). Then
  $(d-1,d)\in R(w)$, not in $J$ (as $d-1<b$), so in $R_H$: $\Delta_h(d-1,d)\ge1$ for some $h\in H$. Since $h(d)>b>d$
  (Lemma~\ref{lem:gde}; for $g_b$, $h(d)=e$), $\Delta_h(d,d)=\Delta_h(d-1,d)+[h(d)>d]-[a>d]\ge1$, so the corner is
  in $R_H\subseteq R(w)$. A contradiction.
\end{enumerate}
These cases are exhaustive.
\end{proof}

\subsection{Adding \texorpdfstring{$J$}{J} does not enlarge the set}
\begin{lemma}\label{lem:ZH}
If $(d,Q)\in J\setminus R_H$ with $Q\ne d$, then $(d-1,Q)$ or $(d+1,Q)$ is outside $R_H$.
\end{lemma}

\begin{proof}
In (P1) and (P2) no support meets row $d+1$. In (P3), rows $\ge d$ meet no $B_i$ (whose rows are less than $j=d$).
The row sections of $B_i^T=[c,k)\times[i,d)$ on rows $d$ and $d+1$ coincide unless $c=e$, that is $i=b$, the
generator $g_b$, whose columns are $[b,d)$. So $(d+1,Q)\in R_H$ and $(d,Q)\notin R_H$ force $g_b\in H$ and
$b\le Q\le d-1$. Suppose also $(d-1,Q)\in R_H$. This cannot come from some $B_i^T$, which would then contain $(d,Q)$
as $c\le d-1<k$. So $(d-1,Q)\in B_i=[i,d)\times[c,k)$ with $g_i\in H$ and $c\le Q$. If $c\ge i$ then $i\le Q$ and
$(d,Q)\in B_i^T$, a contradiction. So $c<i$, $g_i(d)=c$, and $g_i\in H$ means $c>b$ (Lemma~\ref{lem:gde}). If $c$ is
active, then $g_c(d)=d>b$ (as $c\le i<d$), so $g_c\in H$, and $B_c^T=[i,k)\times[c,d)$ contains $(d,Q)$, a
contradiction. If $c$ is inactive, its blocker $s^*$ of largest value is active (proof of Lemma~\ref{lem:compress}),
with $c<s^*<d$ and $i<v(s^*)<k$. As $s^*>c>b$ and both $b$ and $s^*$ are active, $v(s^*)<v(b)=e$; and $v(s^*)\ne d$,
since the value $d$ sits at $k$. So the position $p=v(s^*)$ lies in $(i,d)$ and carries the value $s^*\in(c,k)$: it
blocks $i$, a contradiction.
\end{proof}

\begin{theorem}[b1]\label{thm:b1}
$K(v,R_H\cup J)=K(v,R_H)$.
\end{theorem}

\begin{proof}
Let $x\in K(v,R_H\cup J)$; we show that $\Delta_x$ vanishes on $J\setminus R_H$.

\emph{Row cells $(d,Q)\in J\setminus R_H$, $Q\ne d$,} so $b\le Q<a$. By Lemma~\ref{lem:ZH} a neighbour $(d-1,Q)$ or
$(d+1,Q)$ is outside $R_H$, and it is outside $J$ since rows $d\pm1$ meet $J$ only in column $d$. So $\Delta_x=0$
there. If the neighbour is $(d-1,Q)$: $\Delta_x(d,Q)=\Delta_x(d-1,Q)+[x(d)>Q]-[a>Q]\le0$. If it is $(d+1,Q)$:
$\Delta_x(d,Q)=\Delta_x(d+1,Q)-[x(e)>Q]+[b>Q]\le0$. So $\Delta_x(d,Q)=0$. Column cells follow by symmetry.

\emph{The corner $(d,d)$, when it is in $J\setminus R_H$.} The row steps give
$\Delta_x(d,d)=\Delta_x(d-1,d)+[x(d)>d]-[a>d]=\Delta_x(d+1,d)-[x(e)>d]+[b>d]$.
\begin{enumerate}[label=(\roman*)]
\item (P1) or (P2): $b<a\le d$, so $\Delta_x(d,d)\le\Delta_x(d+1,d)$. The cell $(d+1,d)$ is outside $R_H$ (no support
  meets row $e$) and outside $J$ (the column-$d$ cells of $J$ have rows less than $a\le d$). So $\Delta_x(d,d)=0$.
\item (P3) with $b\le d$: $\Delta_x(d,d)\le\Delta_x(d+1,d)=\Delta_x(d,d+1)$. The cell $(d,d+1)$ is a row cell of $J$
  (as $b\le d+1<a$) and is not in $R_H$ (row $d$ meets only $B_i^T$, whose columns are less than $d$). So it vanishes
  by the previous paragraph.
\item (P3) with $b=e$: $\Delta_x(d,d)\le\Delta_x(d-1,d)=\Delta_x(d,d-1)$. Now $H=\{g_i\st c\ge d+2\}$, since $g_i(d)$
  is $c$ or $d$ and must exceed $e$; so no $B_i^T$ of $H$ meets row $d$, and $(d,d-1)$ is outside $R_H$. It is outside
  $J$ since $d-1<b$. So $\Delta_x(d,d)=0$.
\item (P3) with $b\ge d+2$: $\psi(v)=\phi(v)=1$, so the corner is not in $J$.\qedhere
\end{enumerate}
\end{proof}

\subsection{The threshold face}
The next theorem holds for every involution and marked orbit, with no step $d$ in view. It says that on a face
$\{x(p)>t\}$ of $K^-$ only the generators that already satisfy $g(p)>t$ matter.

\begin{theorem}[threshold face]\label{thm:TF}
Let $v\in\I_N$ have marked orbit $v(j)=k$, $j\le k$, let $G=\Phi^-(v;j,k)$, $p\in\{j,k\}$ and $1\le t<v(p)$. Put
$H_t=\{g\in G\st g(p)>t\}$. Then
\[
  \{x\in K(v,R_G)\st x(p)>t\}=\{x\in K(v,R_{H_t})\st x(p)>t\}.
\]
\end{theorem}

The right side is contained in the left since $R_{H_t}\subseteq R_G$; we prove the other inclusion. Write
$\mathcal A$ for the active set and $B=\bigcup_{i\in\mathcal A}B_i$, so that $R_G=B\cup B^T$
(Corollary~\ref{cor:staircase}), and $\Delta=C_x-C_v$.

\subsubsection{Fixed marks}\label{subsec:TFfixed}
Let $j=k$. For active $i$, $c=v(i)<j$ and the free-rise rectangle $(i,j)\times(c,j)$ is empty; so is its transpose,
so $c$ is active. Thus $\mathcal A$ is $v$-stable, and since active values decrease, $\mathcal A=\{a_1<\dots<a_m\}$
with $v(a_r)=a_{m+1-r}$. Also $B_i^T=B_c$, so $R_G=B$. By Lemma~\ref{lem:rowloc} applied to the staircase $B$ into $j$,
every $x\in K(v,R_G)$ agrees with $v$ off $E=\mathcal A\cup\{j\}$. On $E$, $v$ standardises to
$(m,m-1,\dots,1,m+1)=w_0^{(m)}\oplus1$, and by (R6) $x|_E$ is an involution above it. The generator of the orbit
$\{i,c\}$ joins $\min(i,c)$ to $j$, so its value at $j$ is $\min(i,c)$, and $H_t$ consists of the orbits with
$\min(i,c)>t$.

Let $x(j)>t$ and $\ell=\#\{r\st a_r\le t\}$. Standardised Bruhat comparison with $w_0^{(m)}\oplus1$ forces
$x(a_1)\ge m$ in $E$, so $x(a_1)$ is $a_m$ or $j$. If $a_1\le t$, then $x(a_1)=j$ would give $x(j)=a_1\le t$; so
$x(a_1)=a_m$ and $x(a_m)=a_1$. Delete this common pair; by (R6) the rest lies above the same form with $m-2$. Repeat
while the first remaining $a_r$ is at most $t$. A remaining central fixed active point $\le t$ cannot pair with $j$
either, so it stays fixed. If $\ell\ge\lceil m/2\rceil$ this gives $x=v$. Otherwise all changes are confined to
$E'=\{a_{\ell+1},\dots,a_{m-\ell}\}\cup\{j\}$, with base $w_0^{(L)}\oplus1$, $L=m-2\ell$. Every permutation of $L+1$
letters is at most $w_0^{(L+1)}$, and
\begin{equation}\label{eq:w0diff}
  C_{w_0^{(L+1)}}(p,q)-C_{w_0^{(L)}\oplus1}(p,q)=\begin{cases}1 & 1\le p,q\le L\text{ and }p+q\ge L+1,\\
  0&\text{otherwise,}\end{cases}
\end{equation}
since for $p\le L$ the two ranks are $\min(p,\max(0,L+1-q))$ and $\min(p,\max(0,L-q))$. The support of
\eqref{eq:w0diff} is the union over $r=1,\dots,L$ of $[r,L+1)\times[L+1-r,L+1)$, which lifts to the union of the $B_i$
over the inner active indices, that is, over the orbits with $\min(i,c)>t$. This is $R_{H_t}$; the set is closed
under partners, so transposes add nothing. So $\Delta$ vanishes off $R_{H_t}$.

\subsubsection{Two-cycle marks: the normal form}
Let $j<k$. By Lemma~\ref{lem:locality} every $x\in K(v,R_G)$ agrees with $v$ off $E=\mathcal A\cup v(\mathcal A)\cup
\{j,k\}$; by (R6) and Lemma~\ref{lem:compress} we may work on the standardised $E$ with its full free-rise family, and
a threshold $t$ becomes $\#\{a\in E\st a\le t\}$. Set the marked orbit aside for the moment, and let $\mathcal L$ and
$\mathcal R$ be the sets of left and right endpoints of the other two-cycles.
\begin{itemize}[leftmargin=2em]
\item All left endpoints precede all right endpoints: two disjoint arcs would carry active indices whose positions
  and values both increase. At most one other fixed point $f$ exists (two would have increasing values), and it lies
  strictly between $\mathcal L$ and $\mathcal R$. Every left endpoint is less than $j$, since each orbit has an active
  endpoint less than $j$, and $k$ is the largest label.
\end{itemize}
So, with $m=|\mathcal L|$, $\varepsilon=[f\text{ present}]$ and $n_-=|\mathcal R_-|$,
\begin{gather*}
  \mathcal L=\{1,\dots,m\},\quad f=m+1\ (\text{if present}),\quad \mathcal R_-=\{m+\varepsilon+1,\dots,j-1\},\\
  j,\quad \mathcal R_+=\{j+1,\dots,k-1\},\quad k,
\end{gather*}
listed in increasing order, with $j=m+\varepsilon+n_-+1$ and $k=2m+\varepsilon+2$.
\begin{itemize}[leftmargin=2em]
\item Every point of $\mathcal R_-$ is active. Let $a<c<j$ with $a$ active and $v(a)=c$, and suppose $c$ is blocked
  by some $s\in(c,j)$ with $a<v(s)<k$. Freeness at $a$ gives $v(s)<c$; then $r=v(s)$ has $a<r<c$ and
  $v(r)=s\in(c,k)$, and $r$ blocks $a$.
\item Left endpoints with partner in $\mathcal R_+$ are active, since the partner is not a candidate; call them
  $\mathcal P$, and the other left endpoints $\mathcal Q$. Partners decrease along $\mathcal P$ and along
  $\mathcal R_-$, hence along $\mathcal Q$. Let $b_0=\max\mathcal P$ ($b_0=0$ if $\mathcal P$ is empty). A point of
  $\mathcal Q$ is active exactly when it exceeds $b_0$: a later high left endpoint blocks an earlier point of
  $\mathcal Q$, and after the last one the remaining low partners decrease while later central and right positions
  before $j$ have smaller values. The point $f$ is active.
\end{itemize}
So $\mathcal A=\mathcal P\cup\mathcal R_-\cup(\mathcal Q\cap(b_0,m])\cup\{f\text{ if present}\}$. We call this the
\emph{binary-shuffle normal form}. It has three consequences.
\begin{enumerate}[label=(N\arabic*),leftmargin=3em]
\item $x(a)>m+\varepsilon$ for every $a\in\mathcal L$, from $m\ge C_x(m,m+\varepsilon)\ge C_v(m,m+\varepsilon)=m$.
\item $\Delta(p',j)=0$ for $0\le p'\le b_0$: there $B$ has only high corners, with values above $j$, and $B^T$ has
  columns less than $j$.
\item $x(k)\in\mathcal A\cup\{j\}$. Cells with both coordinates at least $j$ are outside $R_G$, so $x$ has no pair
  with both endpoints above $j$, and $x(k)\le j$. At a point $a$ of $\mathcal Q\cap[1,b_0]$, (N2) on rows $a-1$ and $a$
  gives $[x(a)>j]=[v(a)>j]=0$, so $x(a)\ne k$.
\end{enumerate}
By \eqref{eq:markedvalues}, $g_i(k)=i$, and $g_i(j)=v(i)$ if $v(i)<i$ or $v(i)>j$, while $g_i(j)=j$ if $i\le v(i)<j$.

\subsubsection{Two support lemmas}
\begin{enumerate}[label=(S\arabic*),leftmargin=3em]
\item If $c<i<j$ are partners and both are active, then $S_i\subseteq S_c$. A cell of $B_i$ with column less than $j$
  lies in $B_c^T$, and one with column at least $j$ lies in $B_c$; transpose for $B_i^T$.
\item Let $i\in\mathcal R_-$ have an inactive partner $c\in\mathcal Q$, and suppose $x(i)=c$. Then $\Delta=0$ off
  $T=\bigcup_{a\in\mathcal A\setminus\{i\}}S_a$.
\end{enumerate}

\begin{proof}[Proof of (S2)]
By symmetry consider a cell of $B_i\setminus T$. The next low right endpoint $i+1$, if any, has partner less than
$c$, so its rectangle covers $B_i$ below row $i$; if $i$ is the last one, $i=j-1$. So the cell is in row $i$. The
sections of $T$ on rows $i-1$ and $i$ agree, since no other active index or active value equals $i$ ($c$ being
inactive). For $q<i$ or $q\ge j$, the cell $(i-1,q)$ is outside $S_i$ and $T$, so $\Delta(i-1,q)=0$, and as
$x(i)=v(i)=c$, $\Delta(i,q)=\Delta(i-1,q)=0$. For $i<q<j$ the cell lies in the transpose of the next low right
generator, so it is not private to $S_i$. For $q=i$, $\Delta(i,i)=\Delta(i-1,i-1)$ by the fixed row $i$ and symmetry;
$(i-1,i-1)$ is outside $S_i$, and it is not in $T$, since raising both coordinates to $i$ would keep it in $T$,
against the privacy of $(i,i)$. So $\Delta(i,i)=0$.
\end{proof}

Deleting the common pair $(c,i)$ leaves a core of the same form with active set $\mathcal A\setminus\{i\}$, so (S2)
can be applied repeatedly.

\subsubsection{A decreasing-prefix lemma}\label{subsec:prefix}
Let $\alpha_0=(m,m-1,\dots,1,m+1)\in S_{m+1}$. If $\alpha\ge\alpha_0$ and $\alpha(m+1)>r$, then the values
$1,\dots,r$ keep their positions $m,m-1,\dots,m+1-r$. (For the value $1$: comparison with $\alpha_0$ forces the
first $m-1$ entries to exceed $1$, and $\alpha(m+1)>r\ge1$ excludes the last position; delete and repeat.) After
deleting these values the base is again a decreasing prefix followed by its largest value. By \eqref{eq:w0diff} the
difference to the longest permutation on $s+1$ letters is supported on $[a,s+1)\times[s+1-a,s+1)$, $1\le a\le s$, that
is, on the corners whose base values exceed $r$.

\emph{Crossing-only case.} Suppose that after compression $\mathcal L=\{1,\dots,m\}$, $j=m+1$,
$\mathcal R=\{m+2,\dots,2m+1\}$ and $k=2m+2$, so that every other arc crosses the marked one. Then every $x\ge v$ pairs
the first $m+1$ labels with the last $m+1$, since $C_v(m+1,m+1)=m+1$ is maximal. So $x$ is a bijection $\alpha$ from
$\mathcal L\cup\{j\}$ to $\mathcal R\cup\{k\}$ with $\alpha\ge\alpha_0$ on the ordered sets. With
$r=\#\{\text{old partners}\le t\}$, the lemma proves the theorem at $p=j$ in this case: $\Delta$ is supported on the
$S_i$ with $g_i(j)=v(i)>t$.

\subsubsection{The theorem at \texorpdfstring{$p=j$}{p=j}}
\emph{Case $t<j$.} Let $x(j)>t$. Each inactive low left endpoint $a\le t$ keeps its partner. Indeed $a\le b_0$, so by
(N2) on the rows through $a$ the entries above $j$ are as in $v$; no position $\le t$ carries $j$, as $x(j)>t$; by
(N1) and (N2) the new values of the low left positions through $a$ lie in $\mathcal R_-$; and comparing ranks at
(old value $-1$) at the first such position, after subtracting the unchanged count of entries above $j$, forces the
largest member of $\mathcal R_-$, which is its old value. Inductively each takes its old value. Delete these pairs
by (S2). The remaining generators are the high left ones, $f$, the active low left ones (all with $g(j)>t$ by
\eqref{eq:markedvalues}), and the low right $i$ with $v(i)>t$. A low right $i$ with $v(i)\le t$ has an active low left
partner, and $S_i$ lies in that partner's retained support by (S1). So $\Delta=0$ off $R_{H_t}$.

\emph{Case $t\ge j$.} Now $x(j)>j$, so $j$ is not matched into $\mathcal L$. By (N1), $x$ maps $\mathcal L$ into
$\mathcal R\cup\{k\}$, $f$ is not used, and the partner of $j$ lies in $\mathcal R_+\cup\{k\}$; counting then forces
$f$ to be fixed. Exactly $|\mathcal P|$ values above $j$ go to $\mathcal L$ (namely $\mathcal R_+\cup\{k\}$ minus the
partner of $j$). By (N2) the positions of $\mathcal P$ keep values above $j$ and the low positions before $b_0$ keep
values below $j$; so $\mathcal Q$ uses exactly $\mathcal R_-$. A rank comparison at the first low left position, at
(largest low value $-1$), with the unchanged number of preceding high positions, forces its old value; repeat along
$\mathcal Q$. So all low pairs and $f$ are fixed. Cancel them. What remains is the crossing-only case with the same
threshold, and the $S_i$ allowed there are those of the high left generators with partner above $t$, which is $H_t$
by \eqref{eq:markedvalues}.

\subsubsection{A terminal matching bound}\label{subsec:terminal}
Let $v=w_0^{(2s)}\oplus21$ on $\mathcal L=\{1,\dots,s\}$, $\mathcal R=\{s+1,\dots,2s\}$, $j=2s+1$, $k=2s+2$. Suppose
$x$ pairs $\mathcal L$ into $\mathcal R\cup\{j\}$, and pairs $k$ with the one unused label of $\mathcal R\cup\{j\}$.
Let $z$ be given by $z(i)=2s+2-i$ on $\mathcal L$ and $z(s+1)=k$. Then $x\le z$ for every such $x$, and
$\supp(C_z-C_v)=\bigcup_{i\in\mathcal R}S_i$.

\begin{proof}
On $\mathcal L\times\mathcal L$ the ranks do not depend on $x$. On $\mathcal L\times(\mathcal R\cup\{j\})$ they are
prefix ranks of a bijection, maximised by the longest one. For $p\le q$ in $\mathcal R\cup\{j\}$, with $a$ the label
paired to $k$, $C_x(p,q)=j-q-[a>q]+[a\le p]$, maximised by $a=s+1$ as in $z$. Symmetry gives the rest, and the border
at $k$ is fixed. For the support: on $\mathcal L\times\mathcal R$ the difference is positive exactly when $p+q\ge j$
(by \eqref{eq:w0diff}); on $\mathcal L\times[j,k]$ it is $0$; on $\mathcal R\times\mathcal R$ it is $2$; on
$\mathcal R\times\{j\}$ it is $1$; at $(j,j)$ it is $0$. These cells are exactly the symmetric union of the
rectangles $[i,j)\times[2s+1-i,k)$, $i=s+1,\dots,2s$.
\end{proof}

\subsubsection{The theorem at \texorpdfstring{$p=k$}{p=k}}
By \eqref{eq:markedvalues}, $H_t=\{g_i\st i>t\}$. Let $x(k)>t$, and let $r_0=\min\mathcal R_-$ ($r_0=j$ if
$\mathcal R_-$ is empty).

\emph{Early case, $t<r_0$.} Let $a'=\min(\{i\in\mathcal A\st i>t\}\cup\{j\})$; by (N3), $x(k)\ge a'$. A cell of $B$
outside $R_{H_t}$ comes from an index $i\le t$ and has row $p'<a'$, since a later corner has a smaller value and
covers the rest. Take such a cell with column $q\ge j$. Then $p'<j$, $q<k$, some active $i\le p'$ has $v(i)\le q$, and
the rectangle $(p',j]\times(q,k-1]$ contains no point of $v$ (positions before $j$ by freeness at $i$; $v(j)=k$ is
outside). Also $\Delta(p',k-1)=0$, since the value $k$ sits at $x(k)>p'$ and at $j>p'$, and $\Delta(j,q)=0$, since
both coordinates are at least $j$. By (R4), $\Delta(p',q)=0$. This clears the high-column strip and, by symmetry, the
high-row strip. Now take a private cell of $B_i$ with $q<j$. No low right index was discarded, since $t<r_0$. A
discarded high left corner has $v(i)>j$ and gives no such cell. An active low left endpoint has its partner in
$\mathcal R_-$ retained, and the transpose of that partner's rectangle covers $B_i$ below column $j$. The only
remaining discarded index is $f$. If $f\le t$, then $x(k)>t$ excludes $\mathcal L$ and $f$ as partners of $k$; by
(N1), $\mathcal L$ uses $m$ of the $m+1$ labels in $\mathcal R\cup\{j\}$, leaving one label $a''$; $x(k)\le j$ and
$x(k)\ne f$ force $x(k)=a''$, so $f$ is fixed and $C_x(f,f)=m=C_v(f,f)$. If $\mathcal R_-$ is nonempty, $r_0=f+1$ has
partner less than $f$, and its rectangle and transpose cover $B_f$ below $j$ except $(f,f)$; if $\mathcal R_-$ is
empty, $j=f+1$ and the exceptional set is again $\{(f,f)\}$. So all private cells vanish.

\emph{Late case, $t\ge r_0$.} Then $t$ exceeds all of $\mathcal L$ and $f$, so $k$ is not matched to $\mathcal L$ or
$f$; $\mathcal L$ uses $m$ labels of $\mathcal R\cup\{j\}$, the unused one pairs with $k$, and $f$ is fixed. All high
left pairs are fixed: process $\mathcal P$ in increasing order. For $i\in\mathcal P$ with $c=v(i)>j$, the cell
$(i-1,c-1)$ is outside $R_G$ (earlier high corners have larger values, no active low left corner precedes the last
high one, and $c-1\ge j$ excludes $B^T$), so Bruhat comparison at $(i,c-1)$ forces $x(i)\ge c$, and the only
available such value is $c$. Cancel the high pairs and $f$. The base is $w_0^{(2n_-)}\oplus21$ on the low labels and
$j,k$, and $x$ is a bijection $\alpha$ from (low left)${}\cup\{k\}$ to (low right)${}\cup\{j\}$ with
$\alpha\ge(n_-,n_--1,\dots,1,n_-+1)$. With $\ell=\#\{\text{low right labels}\le t\}$, the condition $x(k)>t$ says
$\alpha(n_-+1)>\ell$, and Section~\ref{subsec:prefix} fixes the old low pairs whose right endpoint is at most $t$.
Cancel them. The rest has the terminal form of Section~\ref{subsec:terminal} with $s=n_--\ell$ pairs, so $\Delta$ is
supported on the $S_i$ of the remaining low right indices. These are the members of $\mathcal R_-$ greater than $t$,
which is $H_t$, since all left and central indices are at most $t$. This completes the proof of
Theorem~\ref{thm:TF}.\qed

\subsection{Ascending generators do not matter for descending elements}
\begin{theorem}[b2]\label{thm:b2}
$\Desc K(v,R_G)=\Desc K(v,R_H)$.
\end{theorem}

\begin{proof}
First, every $x\in K(v,R_G)$ has $x(e)\ge b$. The cells $(d,b-1)$ and $(e,b-1)$ are outside $R_G$: in (P1) and (P2)
every support has rows less than $d$. In (P3) the rows of $B$ are less than $d$, and a cell $(p',b-1)$ with
$p'\in\{d,e\}$ in $B_i^T=[c,k)\times[i,d)$ needs $i\le b-1$ and $c\le p'$. Then $i<b<d$. For $p'=d$, $c<d$ (the value
$d$ sits at $k$), and the point $(b,e)$ blocks $i$, as $b\in(i,d)$ and $e\in(c,k)$. For $p'=e$, $c=e$ would give
$i=b$, so again $c<e$ and $b$ blocks $i$. So $\Delta_x$ vanishes at both cells, and
$[x(e)>b-1]=C_x(e,b-1)-C_x(d,b-1)=C_v(e,b-1)-C_v(d,b-1)=1$.

Now let $x\in K(v,R_G)$ descend: $x(d)>x(e)\ge b$. By Lemma~\ref{lem:gde}, $H=\{g\st g(d)>b\}=H_b$ with $p=d\in\{j,k\}$
and $t=b<a=v(d)$, $b\ge1$. Theorem~\ref{thm:TF} gives $x\in K(v,R_H)$. The other inclusion holds since
$R_H\subseteq R_G$.
\end{proof}

\subsection{Assembly of the adjacent \texorpdfstring{$(\Dop_d+\beta)$}{(D+beta)} step}
\begin{theorem}\label{thm:adjDb}
In the adjacent minus step with $d$ marked, (TDb) holds:
\[\Desc K(v)\cup\theta(\Desc K(v))=K(w).\]
\end{theorem}

\begin{proof}
($\beta$) $\Desc K(w)=\Desc K(v)$. Let $x$ descend. If $x\in K(w)$ then $w\le x$ with $w$ ascending, so
$v=\theta(w)\le x$ by (R9b). If $x\in K(v)$ then $x\ge v\ge w$. In both cases $x\ge v$, and then
$C_x-C_w=\Delta_x+(C_v-C_w)$ with both terms nonnegative, so $\supp(C_x-C_w)=\supp\Delta_x\cup J$. As
$J\subseteq R_{\Phi^-(w)}$, $x\in K(w)$ if and only if $\supp\Delta_x\subseteq R_{\Phi^-(w)}=R_H\cup J$
(Theorem~\ref{thm:region}), that is, if and only if $x\in K(v,R_H\cup J)=K(v,R_H)$ (Theorem~\ref{thm:b1}). And
$\Desc K(v,R_H)=\Desc K(v)$ by Theorem~\ref{thm:b2}.

($\alpha$) is Theorem~\ref{thm:alpha}.

Now $K(w)$ is the disjoint union of its descending and ascending parts. If $x\in K(w)$ descends, then
$\theta(x)\le x$, and $\theta(x)\ge w$ by (R9b) applied to $w<x$, so $\theta(x)\in K(w)$ by (R7). With ($\alpha$),
$\theta$ is a bijection between the descending and the ascending elements of $K(w)$. So
$K(w)=\Desc K(w)\cup\theta(\Desc K(w))=\Desc K(v)\cup\theta(\Desc K(v))$.
\end{proof}

\section{Proof of the main theorem}\label{sec:assembly}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix $n$ and $c$, and argue by downward induction on $\linv$ over the involutions of $[n]$ with $c$ two-cycles, for
all marked orbits at once, with $K^\pm$ computed in $\I_N$, $N\ge n+1$ (Corollary~\ref{cor:stable}). The maximum is
$W_{n,c}$ (Lemmas~\ref{lem:reduction} and~\ref{lem:nousable}), where \eqref{eq:main} holds for every marked orbit
(Theorem~\ref{thm:base}). Let $y\ne W_{n,c}$ have marked orbit $(j,k)$. By Theorem~\ref{thm:path} there is a usable
ascent $d$ of $y$ whose step is adjacent, of type A, or of type C. Put $v=sys$. Then $y=\theta(v)$,
$\linv(v)=\linv(y)+1$, $v$ has $c$ two-cycles, descends at $d$, does not commute with $s$, and does not contain the
arc $(d,e)$. The marked orbit of $v$ corresponding to $(j,k)$ is $(s(j),s(k))$; it is never $(d,e)$, since $y$
ascends at $d$. By induction \eqref{eq:main} holds for $v$ with this marked orbit. Lemma~\ref{lem:T} holds for the
step:
\begin{itemize}[leftmargin=2em]
\item far, type A: both sides by Corollary~\ref{cor:alldesc}, the plus side by reversal;
\item far, type C: the all-descending side by Corollary~\ref{cor:alldesc}, and the side with exactly one descending
  generator by Corollary~\ref{cor:mixed}, reversed if it is the plus side;
\item adjacent with $d$ marked: minus (TDb) by Theorem~\ref{thm:adjDb}, plus (TD) by Theorem~\ref{thm:adjD} reversed;
\item adjacent with $d+1$ marked: minus (TD) by Theorem~\ref{thm:adjD}, plus (TDb) by Theorem~\ref{thm:adjDb}
  reversed.
\end{itemize}
Proposition~\ref{prop:step} transfers \eqref{eq:main} from $v$ to $y$.
\end{proof}

\subsection{A one-sided transition formula}
For $1\ne z\in\I_n$ let $(q,p)$ be its maximal Rothe element (the lexicographically largest cell of the Rothe
diagram), so that $p\le q$ \cite[Cor.~2.15]{MMY2026}, and let $\eta(z)$ be the involution of
\cite[Prop.-Def.~4.26]{HMP2019}, \cite[Def.~2.18]{MMY2026}. Then $\eta(z)(q)=p$, $\linv(\eta(z))=\linv(z)-1$, and
$\Phi^+(\eta(z);p,q)=\{z\}$ \cite[Lem.~4.29]{HMP2019}, \cite[Lem.~2.20]{MMY2026}. At $\beta=0$ this gives the
recurrence $\hS_z=x_{(p,q)}\hS_{\eta(z)}+\sum_{v\in\Phi^-(\eta(z);p,q)}\hS_v$ \cite[(2.18)]{MMY2026}, which together with
$\hS_1=1$ determines all involution Schubert polynomials. Here is its K-theoretic form.

\begin{corollary}[one-sided transition]\label{cor:onesided}
For $1\ne z\in\I_n$ with maximal Rothe element $(q,p)$ and $y=\eta(z)$,
\[
  \hG_z=\xs pq\,\hG_{y}+(1+\beta\,\xs pq)\sum_{v\in K^-(y;p,q)\setminus\{y\}}\beta^{\linv(v)-\linv(z)}\hG_v .
\]
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:onegen}, $K^+(y;p,q)=\{y,z\}$, so the right side of \eqref{eq:main} is $\hG_y+\beta\hG_z$. Subtract
$\hG_y$ from both sides, divide by $\beta$ (the ring $\mathbb Z[\beta][x]$ has no zero divisors), and use
$\linv(z)=\linv(y)+1$.
\end{proof}

Every $v$ in the sum has $\linv(v)>\linv(y)=\linv(z)-1$, so the exponent of $\beta$ is nonnegative. At $\beta=0$
only the terms with $\linv(v)=\linv(z)$ survive, and the corollary takes the shape of \cite[(2.18)]{MMY2026}, with the
covers of $y$ in $K^-(y;p,q)$ in place of $\Phi^-(\eta(z);p,q)$. The minus generators are among these covers.
The sum can contain involutions longer than $z$. For $z=21543$ the maximal Rothe element is $(4,3)$ and
$y=\eta(z)=2143$, and $K^-(y;3,4)=\{2143,3412,4231,4321\}$ by the example of Section~1; here $\linv(4321)=4>3=\linv(z)$.
So induction on $\linv$ cannot drive Corollary~\ref{cor:onesided}; induction on the maximal Rothe element does
(Theorem~\ref{thm:decrease} and Corollary~\ref{cor:recursion}).

\section{The maximal Rothe element decreases}\label{sec:decrease}

This section shows that Corollary~\ref{cor:onesided} is a recursion on the maximal Rothe element. Order pairs of positive integers lexicographically, and declare the identity smaller than
every pair; this is a well-order. Recall that the Rothe diagram of a permutation $w$ is
$D(w)=\{(i,c)\st c<w(i),\ w^{-1}(c)>i\}$, so a row $i$ meets $D(w)$ only if $w$ has an inversion $(i,t)$, $t>i$.

\begin{theorem}[decrease]\label{thm:decrease}
Let $1\ne z\in\I_n$ have maximal Rothe element $(q,p)$, let $y=\eta(z)$ and $N\ge n+1$. Every $v\in K^-(y;p,q)$,
including $v=y$, satisfies
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item $v(r)=y(r)$ for every $r>q$, and $v(q+1)<v(q+2)<\dots<v(N)$;
\item $v(q)\le p$.
\end{enumerate}
Consequently every cell of $D(v)$ lies in a row $r<q$, or in row $q$ and a column smaller than $p$. In particular
$v=1$ or the maximal Rothe element of $v$ is lexicographically smaller than $(q,p)$.
\end{theorem}

\begin{proof}
\emph{The rank support.} By Corollary~\ref{cor:staircase} with marked orbit $(j,k)=(p,q)$,
$R_{\Phi^-}=B\cup B^T$ with $B=\bigcup_{i\in\mathcal A}[i,p)\times[y(i),q)$. Every cell of $B$ has row $<p\le q$ and
column $<q$, so every cell of $R_{\Phi^-}$ has both coordinates smaller than $q$. Moreover $R_{\Phi^-}$ contains no
cell $(q-1,s)$ with $s\ge p$: in $B^T$ the columns are smaller than $p$, and a cell of $B$ in row $q-1$ forces
$p-1\ge q-1$, so $p=q$, and then its column is smaller than $q=p$.

\emph{(a) and (b).} Let $v\in K^-(y;p,q)$, so $C_v=C_y$ off $R_{\Phi^-}$. All cells $(r,s)$ with $r\ge q$ are off
$R_{\Phi^-}$, so (R2) gives $v(r)=y(r)$ for $r>q$. The cells $(q,p)$ and $(q-1,p)$ are off $R_{\Phi^-}$, so
\[
  [v(q)>p]=C_v(q,p)-C_v(q-1,p)=C_y(q,p)-C_y(q-1,p)=[y(q)>p]=0,
\]
since $y(q)=p$ (Definition 2.18 of \cite{MMY2026}). It remains to show that $y$ increases after $q$. Put $p'=z(p)$
and $q'=z(q)$, in the Cases (A), (B), (C) of \cite[Lem.~2.17]{MMY2026}: (A) $p=q<q'=p'$; (B) $p<q=q'<p'$;
(C) $p<q'<q<p'$. The tail $z(q+1),\dots,z(N)$ increases \cite[Lem.~2.16]{MMY2026}. The involution $y$ agrees with $z$
off $\{p,p',q,q'\}$, and the only element of this set larger than $q$ is $p'$. So the $y$-tail differs from the
$z$-tail only at $p'$, where $z(p')=p$ is replaced by $c=y(p')$, with $c=p'$ in Cases (A) and (B) and $c=q'$ in
Case (C). In all cases $c>p$. Tail entries before $p'$ are smaller than $z(p')=p<c$, so it suffices to show
$t=z(p'+1)>c$ when $p'<N$. We have $t>p$, and $t\ne c$ (in Cases (A), (B) $c=p'=z(p)$ and $p\ne p'+1$; in Case (C)
$c=q'=z(q)$ and $q\ne p'+1$). Suppose $t<c$; note $z(t)=p'+1$.
\begin{itemize}[leftmargin=2em]
\item Case (C): $p<t<q'=z(q)$ and $z^{-1}(t)=p'+1>q$, so $(q,t)\in D(z)$ with $t>p$, contradicting maximality.
\item Cases (A), (B): $p<t<p'$. If $t>q$ then $t<z(t)=p'+1$ and $z^{-1}(t)>t$, so $(t,t)\in D(z)$ lies in a row
  below $q$; contradiction. $t=q$ is impossible: in Case (A) $t>p=q$, and in Case (B) $z(q)=q\ne p'+1$. If $t<q$,
  Case (A) is impossible since $t>p=q$, and in Case (B) $t<q=z(q)$ and $z^{-1}(t)=p'+1>q$, so $(q,t)\in D(z)$ with
  $t>p$; contradiction.
\end{itemize}
So $y$, and hence $v$, increases after $q$.

\emph{Rothe cells.} By (a) $v$ has no inversion starting after $q$, so $D(v)$ has no cell in a row $r>q$. A cell
$(q,s)$ has $s<v(q)\le p$ by (b).
\end{proof}

\begin{corollary}\label{cor:recursion}
Corollary~\ref{cor:onesided}, together with $\hG_1=1$, determines $\hG_z$ for every involution $z$ by recursion on
the maximal Rothe element.
\end{corollary}

\begin{proof}
Every involution on the right side of Corollary~\ref{cor:onesided}, including $\eta(z)$, lies in $K^-(\eta(z);p,q)$
and so is the identity or has a smaller maximal Rothe element (Theorem~\ref{thm:decrease}). The order is a
well-order.
\end{proof}

For $z=21543$ the maximal Rothe element is $(4,3)$, and the members of $K^-(2143;3,4)$ are $2143$, $3412$, $4231$
and $4321$, with maximal Rothe elements $(3,3)$, $(2,2)$, $(3,1)$ and $(3,1)$. The last one is longer than $z$ but
lower in this order.

\section{The bumpless pipe dream formula}\label{sec:bpd}

This section proves Conjecture~3.8 of Marberg, Morales and Yu \cite{MMY2026}. We restate it for alternating sign
matrices, then show that the generating function over them obeys Corollary~\ref{cor:onesided}, through an explicit
bijection under which the weight of each matrix is the weight of its image times $\xs pq$ or
$1+\beta\,\xs pq$, and conclude by Corollary~\ref{cor:recursion}.

\subsection{Alternating sign matrices and keys}
Positions in an $N\times N$ matrix are written $(a,b)$, row first. For a matrix $A$ and a position $(a,b)$ put
\[
  h_A(a,b)=\sum_{j<b}A(a,j),\qquad s_A(a,b)=\sum_{i\le a}A(i,b).
\]
An $N\times N$ matrix with entries in $\{0,\pm1\}$ is an \emph{alternating sign matrix} (ASM) when all partial row
sums and all partial column sums lie in $\{0,1\}$ and every row and column sums to $1$. Write $P_w$ for the
permutation matrix of $w\in S_N$, with $P_w(i,w(i))=1$, and $E(a,b)$ for the matrix unit. Weigandt's bijection
$\Phi$ from ASMs to square bumpless pipe dreams \cite[Lem.~3.1]{Weigandt2021} reads the tile at $(a,b)$ off $A$: a
downward elbow if $A(a,b)=1$, an upward elbow (an \emph{upturn}) if $A(a,b)=-1$, and otherwise a blank, a crossing, a
horizontal or a vertical tile according as $(h_A,s_A)(a,b)$ is $(0,0)$, $(1,1)$, $(1,0)$ or $(0,1)$. Under $\Phi$ the
upturns are the entries $-1$ and the blanks form the diagram $D(A)$ \cite[Sec.~3.1]{Weigandt2021}. The tile at
$(a,b)$ depends only on the entries of $A$ in $[1,a]\times[1,b]$. A set $M$ of positions is an \emph{order ideal} if
$(a,b)\in M$ implies $[1,a]\times[1,b]\subseteq M$; so on an order ideal the tiles of $A$ depend only on $A|_M$.

\emph{Inflation} \cite[Sec.~4.1]{Weigandt2021}. Let $A(a,b)=-1$. A \emph{pivot} of $(a,b)$ is a position
$(i,j)\ne(a,b)$ weakly northwest of $(a,b)$ with $A(i,j)=1$ such that the only nonzero entries of $A$ in
$[i,a]\times[j,b]$ are $A(i,j)$ and possibly $A(a,b)$; the same definition applies when $A(a,b)=0$. List the
pivots of a $-1$ at $(a,b)$ as $(i_1,j_1),\dots,(i_k,j_k)$ with $i_1<\dots<i_k$ and $j_1>\dots>j_k$. The $-1$ is
\emph{removable} if $A$ has no negative entry other than $A(a,b)$ in $\bigcup_{\ell<k}[i_\ell,a]\times[j_{\ell+1},b]$.
Inflating it sets the pivots and $(a,b)$ to $0$ and puts $1$ at $(i_1,j_2),\dots,(i_{k-1},j_k)$. Whether a $-1$ at
$(a,b)$ is removable, its pivots, and the result of inflating it depend only on $A|_{[1,a]\times[1,b]}$, and inflation
changes $A$ only there. The \emph{key} $\kappa(A)$ is the permutation reached by inflating removable $-1$'s until none
is left. We use three facts.

\begin{enumerate}[label=(W\arabic*),leftmargin=3em]
\item \cite[Thm.~4.3, Cor.~4.4]{Weigandt2021} $\kappa(A)$ is the Demazure product of $\Phi(A)$, and inflating any
  removable $-1$ does not change the key.
\item \cite[Lem.~4.6(3)]{Weigandt2021} Let $\mathrm{Mute}(w)=\bigcup_{(i,c)\in D(w)}[1,i]\times[1,c]$, an order
  ideal. If $\kappa(A)=w$ then $\Phi(A)$ agrees with $\Phi(P_w)$ outside $\mathrm{Mute}(w)$. Hence $A=P_w$ outside
  $\mathrm{Mute}(w)$, and every $-1$ and every blank of $A$ lies in $\mathrm{Mute}(w)$, since the blanks of
  $\Phi(P_w)$ form $D(w)$.
\item \cite[Rem.~3.20]{MMY2026} If $A$ is symmetric then $\kappa(A)$ is an involution.
\end{enumerate}

\emph{The conjecture as a statement about ASMs.} The set $\mathrm{BPD}_K(w)$ of \cite[Def.~3.18]{MMY2026} consists of the
square bumpless pipe dreams with Demazure permutation $w$, so by (W1) it is $\Phi(\{A\st\kappa(A)=w\})$. For an
involution $z$, $\mathrm{InvBPD}_K(z)$ consists of the lower halves of the symmetric elements of $\mathrm{BPD}_K(z)$,
and halving is a bijection onto them \cite[Prop.~3.19]{MMY2026}. Halving keeps the tiles strictly below the diagonal
and keeps blank and upturn tiles on the diagonal blank and upturn \cite[(1.5), (3.4)]{MMY2026}. For $z\in\I_N$ let
$\mathcal S_N(z)$ be the set of symmetric $N\times N$ ASMs with key $z$, and for an ASM $A$ let $\mathrm{bl}(A)$ be
the number of blanks of $\Phi(A)$ at positions $(a,b)$ with $a\ge b$, and
\[
  \mathrm{wt}(A)=\prod_{\substack{(a,b)\text{ blank}\\ a\ge b}}\xs ba\prod_{\substack{A(a,b)=-1\\ a\ge b}}(1+\beta\,\xs ba),
  \qquad
  B^{(N)}_z=\sum_{A\in\mathcal S_N(z)}\beta^{\mathrm{bl}(A)-\linv(z)}\,\mathrm{wt}(A).
\]
Then for $z\in\I_n$, Conjecture~3.8 of \cite{MMY2026}, with the weight \cite[(3.9)]{MMY2026}, states exactly that
$\hG_z=B^{(n)}_z$.

\begin{lemma}[stability]\label{lem:bpdstable}
For $z\in\I_n$ and $N\ge n$, $B^{(N)}_z=B^{(n)}_z$.
\end{lemma}

\begin{proof}
Every cell $(i,c)$ of $D(z)$ has $i<z^{-1}(c)\le n$ and $c<z(i)\le n$, so $\mathrm{Mute}(z)\subseteq[n]\times[n]$.
If $A\in\mathcal S_N(z)$ then $A=P_z$ off $\mathrm{Mute}(z)$ by (W2), so $A=A'\oplus I_{N-n}$ with $A'$ an $n\times n$
ASM. All $-1$'s lie in $[n]\times[n]$, where the inflations of $A$ and of $A'$ coincide, so $\kappa(A')=z$. Conversely
$A'\oplus I_{N-n}\in\mathcal S_N(z)$ for $A'\in\mathcal S_n(z)$. Tiles in $[n]\times[n]$ agree, and outside
$[n]\times[n]$ there is no blank (W2) and no $-1$.
\end{proof}

So we write $B_z$. Since $\mathrm{Mute}(1)=\emptyset$, $\mathcal S_N(1)=\{I_N\}$ and $B_1=1$.

\subsection{The transition data}
Fix $1\ne z\in\I_n$ with maximal Rothe element $(q,p)$, $p'=z(p)$, $q'=z(q)$, Cases (A), (B), (C) as in
Section~\ref{sec:decrease}, and $y=\eta(z)$. Work in $\I_N$ with $N\ge n+1$, write $K^-=K^-(y;p,q)$, and put
\[
  c=(q,p),\quad c^*=(p,q),\quad R=P_y-P_z,\qquad B_v=P_v-R=P_v-P_y+P_z\quad(v\in S_N).
\]
From Definition~2.18 of \cite{MMY2026}, the nonzero entries of $R$ are
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Case & entries of $R$\\
\midrule
(A) & $+1$ at $(q,q)$ and $(p',p')$; $-1$ at $(q,p')$ and $(p',q)$\\
(B) & $+1$ at $(q,p)$, $(p,q)$, $(p',p')$; $-1$ at $(q,q)$, $(p',p)$, $(p,p')$\\
(C) & $+1$ at $(q,p)$, $(p,q)$, $(p',q')$, $(q',p')$; $-1$ at $(q,q')$, $(q',q)$, $(p',p)$, $(p,p')$\\
\bottomrule
\end{tabular}
\end{center}
In Case (A), $c=c^*$. Let $M_0=\mathrm{Mute}(z)\setminus\{c,c^*\}$.

\begin{lemma}[the corner]\label{lem:corner}
\leavevmode
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item $\mathrm{Mute}(z)\subseteq[q]\times[q]$; its positions in row $q$ are the $(q,b)$ with $b\le p$, and in
  column $q$ the $(a,q)$ with $a\le p$. Hence $M_0$ is an order ideal.
\item $\supp R\cap\mathrm{Mute}(z)=\{c,c^*\}$, and $R(c)=R(c^*)=1$.
\item For $v\in K^-$, $\mathrm{Mute}(v)$ is disjoint from $\supp R$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) $D(z)$ has no cell below row $q$, its cells in row $q$ have column at most $p$, and $D(z)$ is symmetric. So
$c$ and $c^*$ are maximal elements of $\mathrm{Mute}(z)$, and removing them leaves an order ideal.
(b) Read off the table: in Case (A) every entry other than $(q,q)=c$ has a coordinate $p'>q$; in Case (B) the
entries other than $c,c^*$ are $(q,q)$, which is in row $q$ with column $q>p$, and entries with a coordinate $p'$;
in Case (C) they are $(q,q')$ with $q'>p$, its transpose, and entries with a coordinate $p'$.
(c) By Theorem~\ref{thm:decrease}, every cell of $D(v)$ lies in a row $r<q$, or in row $q$ with column $<p$; by
symmetry also in a column $<q$, or in column $q$ with row $<p$. So $\mathrm{Mute}(v)\subseteq[q]\times[q]$ contains
no $(q,b)$ with $b\ge p$ and no $(a,q)$ with $a\ge p$. The list in (b) shows that every position of $\supp R$ has a
coordinate larger than $q$ or is one of these.
\end{proof}

\subsection{Free rises and cycles}
For a permutation $u$ and an index $h$ let $A_h(u)$ be the set of free rises into $h$ (Lemma~\ref{lem:rowloc}): the
$i<h$ with $u(i)<u(h)$ such that no $t\in(i,h)$ has $u(i)<u(t)<u(h)$. Their values decrease as $i$ increases
(Corollary~\ref{cor:staircase}). Put $H_h(u)=\bigcup_{i\in A_h(u)}[i,h)\times[u(i),u(h))$, a set of cells. For
$I=\{i_1<\dots<i_k\}\subseteq A_h(u)$ let $c^{(h)}_I$ be the cycle $h\mapsto i_k\mapsto\dots\mapsto i_1\mapsto h$
($c^{(h)}_\emptyset=1$). Then $uc^{(h)}_I$ puts $u(h)$ in row $i_1$, $u(i_{\ell-1})$ in row $i_\ell$, and $u(i_k)$
in row $h$. Counting prefixes,
\begin{equation}\label{eq:cyclerank}
  C_{uc^{(h)}_I}-C_u=\mathbf 1_{H_h(u;I)},\qquad H_h(u;I)=\bigcup_{i\in I}[i,h)\times[u(i),u(h))\subseteq H_h(u),
\end{equation}
since between rows $i_\ell$ and $i_{\ell+1}$ the prefix has gained $u(h)$ and lost $u(i_\ell)$. The marked orbit of
$y$ is $(p,q)$, and by Corollary~\ref{cor:staircase} and the proof of Lemma~\ref{lem:locality},
\begin{equation}\label{eq:RH}
  R_{\Phi^-(y;p,q)}=H_p(y)\cup H_q(y),\qquad H_q(y)=H_p(y)^T .
\end{equation}

The next lemma is the inverse of inflation, \cite[Lem.~4.1]{HW2026}; we restate it with the explicit formula and
the location of the pivots used below, and include the short proof in our notation.

\begin{lemma}[deflation {\cite[Lem.~4.1]{HW2026}}]\label{lem:deflation}
Let $A$ be an ASM and $(a,b)$ a blank of $\Phi(A)$. Its pivots lie strictly northwest of it. For a set
$S=\{(i_1,j_1),\dots,(i_k,j_k)\}$ of pivots, $k\ge1$, $i_1<\dots<i_k$, put
\[
  \mathrm{def}_S(A)=A-\sum_{\ell}E(i_\ell,j_\ell)+E(i_1,b)+\sum_{\ell\ge2}E(i_\ell,j_{\ell-1})+E(a,j_k)-E(a,b).
\]
and put $\mathrm{def}_\emptyset(A)=A$.
For $S\ne\emptyset$, $\mathrm{def}_S(A)$ is an ASM, its entry $-1$ at $(a,b)$ is removable with pivots $(i_1,b)$,
$(i_\ell,j_{\ell-1})$ and $(a,j_k)$, and inflating it returns $A$; so $\kappa(\mathrm{def}_S A)=\kappa(A)$.
Conversely, if $A'$ is an ASM whose removable $-1$ at $(a,b)$ inflates to $A$, then $(a,b)$ is a blank of $\Phi(A)$
and $A'=\mathrm{def}_S(A)$ for a nonempty set $S$ of pivots of $(a,b)$ in $A$.
\end{lemma}

\begin{proof}
Blankness means $h_A(a,b)=s_A(a,b)=0$. A pivot $(a,j)$ in row $a$ would make $h_A(a,b)=1$, since row $a$ vanishes
on $(j,b]$; likewise a pivot in column $b$ would make $s_A(a,b)=1$. So pivots are strictly northwest. Two pivots with $i<i'$ and $j<j'$ cannot coexist, since $(i',j')$
would lie in the rectangle of $(i,j)$. So $j_1>\dots>j_k$. The rectangle $[i_\ell,a]\times[j_\ell,b]$ contains no
nonzero entry of $A$ other than $(i_\ell,j_\ell)$.

\emph{ASM.} In row $i_\ell$ a $1$ moves from $j_\ell$ to a later column ($b$ or $j_{\ell-1}$) across zeros of $A$,
and the prefix before $j_\ell$ is $0$ because $A(i_\ell,j_\ell)=1$; so the row prefixes stay in $\{0,1\}$. In row
$a$, $+1$ at $j_k$ and $-1$ at $b$ are added across zeros, and the prefix before $j_k$ is $0$ because
$h_A(a,b)=0$. Columns are the same with $s_A(a,b)=0$.

\emph{Pivots and inflation.} Let $A'=\mathrm{def}_S(A)$, and list its new $1$'s as
\[
  (i_1,b),\ (i_2,j_1),\ \dots,\ (i_k,j_{k-1}),\ (a,j_k).
\] The region of the removability condition is $\bigcup_\ell[i_\ell,a]\times[j_\ell,b]$, where
the only nonzero entries of $A'$ are these new $1$'s and $(a,b)$; so the $-1$ is removable once we know these are
its pivots. Each new $1$ is a pivot, since its rectangle lies in the region and contains no other new $1$. An
unselected pivot $(i,j)$ of $A$ is not a pivot of $A'$: its rectangle contains $(i_1,b)$ if $i<i_1$, $(a,j_k)$ if
$i>i_k$, and $(i_{\ell+1},j_\ell)$ if $i_\ell<i<i_{\ell+1}$. Any other $1$ of $A'$ weakly northwest of $(a,b)$ is a
$1$ of $A$ whose rectangle in $A$ contains another nonzero entry; that entry, or the new $1$ replacing it, is still
in the rectangle. Inflation puts $1$ at the pairs (row of one pivot, column of the next), which are the
$(i_\ell,j_\ell)$, and returns $A$. The key is unchanged by (W1).

\emph{Converse.} Let the pivots of the $-1$ in $A'$ be $(i'_1,j'_1),\dots,(i'_{k+1},j'_{k+1})$. The partial sum of
row $a$ of $A'$ just before $b$ is $1$, so its last nonzero entry before $b$ is a $1$, and that is a pivot in row
$a$; likewise there is a pivot in column $b$. So $j'_1=b$, $i'_{k+1}=a$ and $k\ge1$. The $1$'s that inflation
creates, $(i'_\ell,j'_{\ell+1})$, are pivots of $(a,b)$ in $A$, since $A'$ had no other nonzero entries in the
region. After inflation row $a$ has no nonzero entry in $[j'_{k+1},b]$, and before $j'_{k+1}$ it agrees with row $a$ of $A'$,
whose prefix sum there is $0$ since $A'(a,j'_{k+1})=1$ and the partial sums of $A'$ lie in $\{0,1\}$. So
$h_A(a,b)=0$; likewise $s_A(a,b)=0$, and $(a,b)$ is blank. With $S=\{(i'_\ell,j'_{\ell+1})\}$ the formula gives back
$A'$.
\end{proof}

For a permutation matrix the pivots of a blank $(a,b)$ are the points $(i,w(i))$ with $i<a$, $w(i)<b$ and no other
point of $P_w$ in $[i,a]\times[w(i),b]$.

\begin{lemma}[one deflation is one cycle]\label{lem:defcycle}
Let $u\in S_N$ with $u(a)=b$, and let $A$ be an ASM with $A=P_u-E(a,b)$ on $[1,a]\times[1,b]$. Then $(a,b)$ is a
blank of $\Phi(A)$, its pivots in $A$ are the $(i,u(i))$, $i\in A_a(u)$, and for $I\subseteq A_a(u)$ with pivot
set $S$,
\[
  \mathrm{def}_S(A)=A+P_{uc^{(a)}_I}-P_u .
\]
\end{lemma}

\begin{proof}
Since $u(a)=b$, $h_A(a,b)=\sum_{j<b}P_u(a,j)=0$ and $s_A(a,b)=\sum_{i<a}P_u(i,b)=0$. Pivots depend only on
$A|_{[1,a]\times[1,b]}$, which is $P_u$ there with the point $(a,b)$ removed. So a pivot is a point $(i,u(i))$ with $i<a$, $u(i)<b=u(a)$ and no point $(t,u(t))$, $i<t<a$, with $u(i)<u(t)<u(a)$; that is, $i\in A_a(u)$. For $I=\emptyset$ both sides equal $A$. For $I=\{i_1<\dots<i_k\}$ nonempty, $P_{uc_I}-P_u$ removes the points $(i_\ell,u(i_\ell))$ and $(a,b)$ and adds
$(i_1,b)$, $(i_\ell,u(i_{\ell-1}))$ and $(a,u(i_k))$; this is the difference in Lemma~\ref{lem:deflation}.
\end{proof}

\subsection{The base lemma}
We now identify the involutions $v$ for which $B_v$ is an ASM with key $z$.

\begin{proposition}[ASM side]\label{prop:asmside}
Let $F$ be the set of permutations $yc^{(q)}_I$, $I\subseteq A_q(y)$, in Case (A), and
$yc^{(q)}_Ic^{(p)}_J$, $I\subseteq A_q(y)$, $J\subseteq A_p(yc^{(q)}_I)$, in Cases (B) and (C). Every $v\in F$ has
$B_v$ an ASM with key $z$. Conversely, if $v\in\I_N$ and $B_v$ is an ASM with key $z$, then $v\in F$.
\end{proposition}

\begin{proof}
\emph{First corner.} $P_z$ agrees with $P_y$ on $[1,q]\times[1,p]$ except at $c$, where $P_y(c)=1$ (since $y(q)=p$)
and $P_z(c)=0$; indeed by Lemma~\ref{lem:corner}(b) no other entry of $R$ lies there. Lemma~\ref{lem:defcycle} with $A=P_z$, $u=y$, $(a,b)=c$ shows that for $I\subseteq A_q(y)$ with pivot set
$S$, $\mathrm{def}_S(P_z)=P_z+P_{yc_I}-P_y=B_{yc_I}$, an ASM with key $z$ (Lemma~\ref{lem:deflation}).

\emph{Second corner, Cases (B), (C).} Let $u=yc^{(q)}_I$ and $A_1=B_u$. Since $p\notin I\cup\{q\}$ (as
$y(p)=q>p=y(q)$, $p$ is not a free rise into $q$), $u(p)=y(p)=q$. On $[1,p]\times[1,q]$ the only entry of $R$ is
$R(c^*)=1$ (the table, with $q>p$, $q'>p$ and $p'>q$), so $A_1=P_u-E(c^*)$ there. Lemma~\ref{lem:defcycle} gives, for
$J\subseteq A_p(u)$, $\mathrm{def}_{S'}(A_1)=A_1+P_{uc_J}-P_u=B_{uc_J}$, an ASM with key $\kappa(A_1)=z$.

\emph{Converse.} Let $v\in\I_N$ with $B_v$ an ASM of key $z$. A negative entry of $B_v=P_v-R$ needs $R=+1$ there.
By (W2) and Lemma~\ref{lem:corner}(b) the only possible negative entries are at $c$ and $c^*$, and since $B_v$ is
symmetric they occur together. If there are none, $B_v$ is a permutation matrix with key $z$, so $B_v=P_z$ and
$v=y$, which lies in $F$. In Case (A) the $-1$ at $c$ is removable (no other negative entry), it inflates to a
permutation matrix of key $z$, that is to $P_z$, and Lemmas~\ref{lem:deflation} and~\ref{lem:defcycle} give
$B_v=B_{yc_I}$, so $v=yc_I$. In Cases (B) and (C) the $-1$ at $c^*=(p,q)$ is removable, since $c$ is not in
$[1,p]\times[1,q]$. Inflating it gives an ASM $A_1$ of key $z$ whose only $-1$ is at $c$; inflating that gives
$P_z$. By the converse in Lemma~\ref{lem:deflation} and the first corner, $A_1=B_{yc_I}$ for some $I\subseteq A_q(y)$,
and then, by the second corner, $B_v=B_{yc_Ic_J}$ for some $J\subseteq A_p(yc_I)$. So $v\in F$.
\end{proof}

\begin{lemma}[$F$ lies in $K^-$]\label{lem:FinK}
$F\cap\I_N\subseteq K^-$.
\end{lemma}

\begin{proof}
By \eqref{eq:cyclerank}, $C_{yc_I}-C_y=\mathbf 1_{H_q(y;I)}$, which settles Case (A), where $H_p(y)=H_q(y)$ and
$K^-$ is the set of involutions $x$ with $C_x\ge C_y$ and $C_x=C_y$ off $H_q(y)$ (by \eqref{eq:RH} and (R1)). In
Cases (B) and (C), put $u=yc^{(q)}_I$, $d=y(p)=q$ and $b=y(q)=p<d$. For $t<p$, $u(t)\ge y(t)$, and if
$u(t)\ne y(t)$ then $u(t)\le b$. We show $A_p(u)\subseteq A_p(y)$. Let $i\in A_p(u)$ and suppose $t\in(i,p)$ has
$y(i)<y(t)<d$. If $u(i)=y(i)$, then $u(t)\ge y(t)>u(i)$ and $u(t)<d$, so $t$ blocks $i$ in $u$. If $u(i)\ne y(i)$,
then $i\in I\subseteq A_q(y)$ and $u(i)\le b$; freeness of $i$ into $q$ forces $y(t)\ge b$, so $b<y(t)<d$, $t\notin I$,
$u(t)=y(t)$, and again $t$ blocks $i$ in $u$. Both contradict $i\in A_p(u)$. Since $u(i)\ge y(i)$ and
$u(p)=y(p)$, each rectangle of $H_p(u)$ lies in the rectangle of $H_p(y)$ in the same row, so $H_p(u)\subseteq H_p(y)$.
Now \eqref{eq:cyclerank} gives $C_{uc_J}-C_y=\mathbf 1_{H_p(u;J)}+\mathbf 1_{H_q(y;I)}\ge0$, supported in
$H_p(y)\cup H_q(y)=R_{\Phi^-}$.
\end{proof}

The reverse inclusion is a statement about ordinary permutations. Its proof scans the rows from the top, keeping
track of the values that are still available.

\begin{lemma}[monotonicity]\label{lem:mono}
Let $y\in S_N$, let $Q$ be a set of indices and $H=\bigcup_{h\in Q}H_h(y)$. Let $v\in S_N$ with $C_v\ge C_y$ and
$C_v=C_y$ off $H$.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item For $t\notin Q$, $v(t)\ge y(t)$, and if $v(t)>y(t)$ then $t\in\bigcup_{h\in Q}A_h(y)$.
\item For values $c\notin y(Q)$, $v^{-1}(c)\ge y^{-1}(c)$: such a value never moves to an earlier row.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $c=y(t)$. If a rectangle $[i,h)\times[y(i),y(h))$ of $H$ contained $(t,c-1)$ or $(t-1,c-1)$, then $i\ne t$
(its first column would be $c$), so $i<t<h$ and $y(i)<c<y(h)$ ($c=y(h)$ would mean $t=h$), and $t$ would block $i$.
So both cells are off $H$, and (R2) gives $[v(t)>c-1]=[y(t)>c-1]=1$. If $v(t)>c$ then
$(C_v-C_y)(t,c)-(C_v-C_y)(t-1,c)=1$, so $(t,c)\in H$; a rectangle containing it and starting at $i<t$ would again be
blocked by $t$, so it starts at $t$, and $t\in A_h(y)$.
(b) For any $w$, $C_{w^{-1}}(x,a)=C_w(a,x)+x-a$, and $i\in A_h(y)$ if and only if $y(i)\in A_{y(h)}(y^{-1})$, so
$H_h(y)^T=H_{y(h)}(y^{-1})$. Apply (a) to $v^{-1}$ and $y^{-1}$ with the index set $y(Q)$.
\end{proof}

\begin{lemma}[one star]\label{lem:onestar}
For $y\in S_N$ and an index $h$,
$\{v\in S_N\st C_v\ge C_y,\ C_v=C_y\text{ off }H_h(y)\}=\{yc^{(h)}_I\st I\subseteq A_h(y)\}$.
\end{lemma}

\begin{proof}
The inclusion $\supseteq$ is \eqref{eq:cyclerank}. Let $v$ be in the left side. Rows after $h$ are unchanged by
Lemma~\ref{lem:mono}(a), since $H_h(y)$ has no cell in a row $\ge h$. By Lemma~\ref{lem:mono}(b), for $t<h$ the
values $v(1),\dots,v(t)$ lie in $\{y(1),\dots,y(t),y(h)\}$, so exactly one value of this set, the \emph{carrier}, is
unused after row $t$; before row $1$ it is $y(h)$. At row $t<h$ the available values are the carrier and $y(t)$. If
$v(t)=y(t)$ nothing changes. Otherwise $v(t)$ is the carrier, $t\in A_h(y)$ by Lemma~\ref{lem:mono}(a), and $y(t)$
becomes the carrier. Row $h$ takes the last carrier. With $I$ the set of changed rows before $h$, this is
$v=yc^{(h)}_I$.
\end{proof}

\begin{theorem}[two stars]\label{thm:twostar}
Let $y\in S_N$, $p<q$, $d=y(p)>b=y(q)$, and $H=H_p(y)\cup H_q(y)$. Then
\[
  \{v\in S_N\st C_v\ge C_y,\ C_v=C_y\text{ off }H\}
  =\{yc^{(q)}_Ic^{(p)}_J\st I\subseteq A_q(y),\ J\subseteq A_p(yc^{(q)}_I)\}.
\]
\end{theorem}

\begin{proof}
The inclusion $\supseteq$ is the computation in the proof of Lemma~\ref{lem:FinK}, which did not use involutions.
Let $v$ be in the left side and $D=C_v-C_y$.

\emph{Step 1: two carriers, then one.} By Lemma~\ref{lem:mono}, rows after $q$ are unchanged, a changed row
$t\notin\{p,q\}$ has $v(t)>y(t)$ and $t\in A_p(y)\cup A_q(y)$, and only the values $b,d$ can move to earlier rows.
So for $t<p$ the values $v(1),\dots,v(t)$ lie in $\{y(1),\dots,y(t),b,d\}$ and two of these, the \emph{carriers},
are unused; for $p\le t<q$ they lie in $\{y(1),\dots,y(t),b\}$ and one, $e_t$, is unused. At a changed row the row
takes a carrier and its own value $y(t)$ becomes a carrier. Counting the values above each threshold,
\begin{equation}\label{eq:Dcarriers}
  D(t,x)=[d>x]+[b>x]-[P>x]-[Q>x]\ (t<p),\qquad D(t,x)=[b>x]-[e_t>x]\ (p\le t<q),
\end{equation}
where $\{P,Q\}$ are the carriers after row $t$. Let $e=e_p$. From $D(p,b)\ge0$ we get $e\le b$.

\emph{Step 2: a lower bound for $e$.} Let $M=\max(\{y(t)\st p<t<q,\ y(t)<b\}\cup\{0\})$. If $M>0$, say $M=y(t_0)$,
the cell $(p,M)$ is off $H$: it is not in $H_p(y)$, whose rows are below $p$, and a rectangle of $H_q(y)$ containing
it would start at some $i<p$ with $y(i)<M<b$, which $t_0$ blocks. So $D(p,M)=0$, and \eqref{eq:Dcarriers} gives
$e>M$.

\emph{Step 3: the changed rows before $p$.} Let $r=\max(\{t<p\st b<y(t)<d\}\cup\{0\})$. A changed row $t<p$ is of one
of four types:
\begin{itemize}[leftmargin=2em]
\item[(H)] $t\le r$, $t\in A_p(y)$, $b<y(t)<d$;
\item[(Q)] $t<r$, $t\in A_q(y)$, $y(t)<b$;
\item[(B)] $r<t<p$, $t\in A_p(y)\cap A_q(y)$, $M<y(t)<b$;
\item[(L)] $r<t<p$, $t\in A_p(y)$, $y(t)<M$.
\end{itemize}
Indeed, a changed row lies in $A_p(y)\cup A_q(y)$, so $y(t)<d$. If $y(t)>b$ then $t\notin A_q(y)$, so
$t\in A_p(y)$ and $t\le r$: an (H) row. If $t<r$ and $y(t)<b$, then $r$ blocks $t$ into $p$, so $t\in A_q(y)$. If $t>r$, then $y(t)<b$ (values in
$(b,d)$ before $p$ occur only up to $r$, and values $\ge d$ are in neither free-rise set). For such $t$ the possible
blockers in $(t,p)$ are the same into $p$ and into $q$, and a blocker into $q$ after $p$ exists exactly when
$y(t)<M$. So $t\in A_q(y)$ implies $t\in A_p(y)$, with $t\in A_q(y)$ if and only if $y(t)>M$. Free-rise values
decrease along $A_p(y)$, so every (B) row comes before every (L) row.

\emph{Step 4: labelling the carriers.} Label the carriers $P=d$, $Q=b$ before row $1$. Up to row $r$ we keep
$P>b\ge Q$. A changed (H) row takes a value larger than $y(t)>b$, so it takes $P$, and $P$ becomes $y(t)$. For a
changed (Q) row $t$, the cells $(t,b)$ and $(t-1,b)$ are off $H$: $H_q(y)$ has columns below $b$, and a rectangle of
$H_p(y)$ containing them would start at some $i<r$ with $y(i)\le b$, which $r$ blocks. So $D(t,b)=D(t-1,b)=0$,
$v(t)\le b<P$, the row takes $Q$, and $Q$ becomes $y(t)<b$.

Let $P_0>b$ and $Q_0\le b$ be the carriers after row $r$. Both exceed every (B) value: $Q_0$ is $b$ or the value of a
(Q) row, which is larger than every later free-rise value into $q$. Every value entering the reserve after $r$ is the
value of a changed (B) or (L) row. Since $e\le b<P_0$ and (L) values are below $M<e$, either $e=Q_0$ or $e$ is the
value of a changed (B) row; in both cases $e\le Q_0$. Call a changed (B) row \emph{selected} if its value is at
least $e$. These rows form an initial segment of the changed (B) rows (none if $e=Q_0$). At a selected row with value $a$,
both carriers exceed $a$. If the row takes $Q$, set $Q=a$. If it takes $P$, set $P$ to the old $Q$ and $Q=a$. In
both cases $P>Q$ again, and after the last selected row $Q=e$. The value $e$ stays unused through row $p$, so every
later changed row before $p$ takes $P$, and $P$ becomes its value. Row $p$ takes $P$, leaving $e=Q$. Between $p$ and
$q$ every changed row lies in $A_q(y)$ and takes the single carrier $Q$, which becomes its value; row $q$ takes $Q$.

\emph{Step 5: the factorisation.} Let $I$ consist of the changed (Q) rows, the selected (B) rows, and the changed
rows in $(p,q)$; all lie in $A_q(y)$. Explicitly,
$I=\{i\in A_q(y)\st v(i)\ne y(i),\ i>p\text{ or }y(i)\ge e\}$. Let $u=yc^{(q)}_I$. The carrier $Q$ starts at $b=y(q)$,
and at each row of $I$ the old $Q$ is the value $u$ puts there and the row's own value becomes $Q$; so $u$ is the
permutation recorded by $Q$. Hence $u$ and $v$ agree after $p$, and before $p$ they differ exactly on the set
$J=\{j<p\st v(j)\ne u(j)\}$, which consists of the changed (H) rows, the selected rows that took $P$, and the
changed (B) and (L) rows after the selected ones.
At each $j\in J$ the row takes the current $P$, and $P$ becomes $u(j)$ (for a selected row that took $P$, the new
$P$ is the old $Q$, which is $u(j)$). $P$ starts at $d=u(p)$ and row $p$ takes the last $P$. So $v=uc^{(p)}_J$.

\emph{Step 6: $J\subseteq A_p(u)$.} Each $j\in J$ has $u(j)<d=u(p)$. We check that no $t\in(j,p)$ has
$u(j)<u(t)<d$. If $j$ is an (H) row, $u(j)=y(j)>b$; rows of $I$ have $u$-values at most $b$, and other rows keep
their $y$-values, which do not block $j$ in $y$. If $j$ is a selected row that took $P$, then $u(j)$ is the old $Q$,
larger than $y(j)$; a row $t\notin I$ blocking $j$ in $u$ would block it in $y$, and a later selected row $t$ has
$u(t)$ equal to the value of an earlier selected row at or after $j$, so $u(t)\le y(j)<u(j)$. If $j$ is a changed (B)
or (L) row after the selected ones, no row of $I$ lies in $(j,p)$, so $u=y$ there and freeness in $y$ gives freeness
in $u$.
\end{proof}

\begin{proposition}[base lemma]\label{prop:base}
For $v\in\I_N$: $B_v$ is an ASM with key $z$ if and only if $v\in K^-$. In that case $B_v(c)\in\{0,-1\}$, and
$B_v(c)=0$ if and only if $v=y$.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:asmside} and Lemma~\ref{lem:FinK}, it remains to show $K^-\subseteq F$. By \eqref{eq:RH}
and (R1), $K^-$ is the set of involutions $v$ with $C_v\ge C_y$ and $C_v=C_y$ off $H_p(y)\cup H_q(y)$. In Case (A)
this is Lemma~\ref{lem:onestar} with $h=q$. In Cases (B) and (C), $p<q$ and $y(p)=q>p=y(q)$, so
Theorem~\ref{thm:twostar} applies. For the corner, $B_v(c)=P_v(c)-1=[v(q)=p]-1$. If $v\in K^-$ and $v(q)=p$, then
$v(p)=q$, and Lemma~\ref{lem:mono}(a) gives $v(t)\ge y(t)$ for all other $t$; the values sum to the same total, so
$v=y$.
\end{proof}

\subsection{The bijection}
\begin{lemma}[splicing]\label{lem:splice}
Let $M$ be an order ideal and $X,Y$ ASMs such that every row, and every column, has the same sum over $M$ in $X$ as
in $Y$. Then the matrix equal to $X$ on $M$ and to $Y$ off $M$ is an ASM.
\end{lemma}

\begin{proof}
A row meets $M$ in an initial segment. A partial row sum ending in $M$ is a partial sum of $X$; one ending after $M$
is the sum over $M$, which is the same for $X$ and $Y$, plus entries of $Y$, so it is a partial sum of $Y$.
Columns are the same.
\end{proof}

\begin{lemma}[reduction]\label{lem:reduce}
Let $A$ be an ASM with key $z$. Inflate, as long as possible, a $-1$ at a position $(a,b)\in M_0$ such that no other
$-1$ lies in $M_0\cap[1,a]\times[1,b]$. Each such $-1$ is removable, every step changes only entries in $M_0$, and
the result $A^*$ has key $z$, agrees with $A$ off $M_0$, and has no $-1$ except possibly at $c$ and $c^*$. Moreover
$A^*+R$ is a permutation matrix.
\end{lemma}

\begin{proof}
Every intermediate matrix has key $z$ (W1), so its $-1$'s lie in $\mathrm{Mute}(z)=M_0\cup\{c,c^*\}$ (W2). As $M_0$
is an order ideal, $[1,a]\times[1,b]\subseteq M_0$ contains neither corner, so the chosen $-1$ is the only negative
entry there and is removable, and its inflation stays in $[1,a]\times[1,b]$. Each step removes a $-1$. For the last
claim, $A^*+R$ equals $A^*\ge0$ on $M_0$ (where $R=0$), equals $P_z+R=P_y$ off $\mathrm{Mute}(z)$ (W2), and equals
$A^*+1\ge0$ at $c,c^*$. Its rows and columns sum to $1$, so it is a nonnegative integer matrix with unit line
sums, a permutation matrix.
\end{proof}

\begin{theorem}[the bijection]\label{thm:bij}
The map $t(A)=A+R$ is a bijection
\[
  t\colon\mathcal S_N(z)\longrightarrow\bigsqcup_{v\in K^-}\mathcal S_N(v).
\]
Every
$A\in\mathcal S_N(z)$ has $A(c)\in\{0,-1\}$, and $t(A)\in\mathcal S_N(y)$ if and only if $A(c)=0$. If $A(c)=0$ then
$\mathrm{bl}(A)=\mathrm{bl}(tA)+1$ and $\mathrm{wt}(A)=\xs pq\,\mathrm{wt}(tA)$; if $A(c)=-1$ then
$\mathrm{bl}(A)=\mathrm{bl}(tA)$ and $\mathrm{wt}(A)=(1+\beta\,\xs pq)\,\mathrm{wt}(tA)$.
\end{theorem}

\begin{proof}
\emph{Forward.} Let $A\in\mathcal S_N(z)$, let $A^*$ be as in Lemma~\ref{lem:reduce} and $P_v=A^*+R$. Off $M_0$,
$A=A^*$, so $t(A)=P_v$ there; on $M_0$, $R=0$, so $t(A)=A$. The rows and columns of $A$ and $A^*$ have equal sums over
$M_0$ (they agree off $M_0$ and every line sums to $1$), and $A^*=P_v$ on $M_0$. By Lemma~\ref{lem:splice}, $t(A)$ is
an ASM. The inflations of Lemma~\ref{lem:reduce} also apply to $t(A)$: at each stage the two matrices differ by $R$,
which vanishes on $[1,a]\times[1,b]\subseteq M_0$, and removability, pivots and the effect of inflation depend only
on that rectangle. They end at $A^*+R=P_v$, so $\kappa(tA)=v$ by (W1). As $t(A)$ is symmetric, $v$ is an involution
(W3). Now $B_v=P_v-R=A^*$ is an ASM with key $z$, so $v\in K^-$ by Proposition~\ref{prop:base}, and
$A(c)=A^*(c)=B_v(c)$, which is $0$ exactly when $v=y$ and $-1$ otherwise.

\emph{Inverse.} Let $A'\in\mathcal S_N(v)$ with $v\in K^-$, and $A=A'-R$. On $\mathrm{Mute}(v)$, $R=0$ by
Lemma~\ref{lem:corner}(c), so $A=A'$; off $\mathrm{Mute}(v)$, $A'=P_v$ by (W2), so $A=B_v$. The sums over $\mathrm{Mute}(v)$ of each line of $A'$ and of $P_v$ agree,
and $P_v=B_v$ on $\mathrm{Mute}(v)$. Since $B_v$ is an ASM (Proposition~\ref{prop:base}), $A$ is an ASM by
Lemma~\ref{lem:splice}. Inflate $A'$ to $P_v$ by removable $-1$'s; all of them lie in $\mathrm{Mute}(v)$ (W1, W2), so
the same inflations apply to $A$ and end at $P_v-R=B_v$. Hence $\kappa(A)=\kappa(B_v)=z$, and $A$ is symmetric. The
two maps add and subtract $R$, so they are inverse.

\emph{Weights.} $A$ and $t(A)$ differ only on $\supp R$. Off $\{c,c^*\}$ the positions of $\supp R$ lie outside
$\mathrm{Mute}(z)$ and $\mathrm{Mute}(v)$, where $A=P_z$ and $t(A)=P_v$ have no $-1$. So the $-1$'s agree except that
$c,c^*$ are $-1$ in $A$ and not in $t(A)$ when $A(c)=-1$.

For blanks, tiles in the order ideal $M_0$ depend only on entries in $M_0$, where $A=t(A)$, so they agree. At $c$:
row $q$ meets $M_0$ in $(q,1),\dots,(q,p-1)$ and column $p$ in $(1,p),\dots,(q-1,p)$, and on $M_0$ the line sums of
$A$ equal those of $A^*$, hence of $P_v$; so $h_A(c)=[v(q)<p]$ and $s_A(c)=[v^{-1}(p)<q]+A(c)$. If $A(c)=0$ then
$v=y$, both are $0$, $c$ is blank in $A$, and $t(A)(c)=1$ is not. If $A(c)=-1$ then $t(A)(c)=0$ with
$h_{tA}(c)=h_A(c)=[v(q)<p]=1$, since $v(q)\le p$ (Theorem~\ref{thm:decrease}) and $v\ne y$; so $c$ is not blank in
$t(A)$. The same holds at $c^*$ by symmetry. Outside $\mathrm{Mute}(z)$, $A$ has no blank (W2). Suppose $t(A)$ had a
blank at $(a,b)\notin\mathrm{Mute}(z)$. Then $(a,b)\in\mathrm{Mute}(v)$ (W2), so $a,b\le q$, $(a,b)$ is not of the
form $(q,\ge p)$ or $(\ge p,q)$, and $R(a,b)=0$ (Lemma~\ref{lem:corner}(c)), so $A(a,b)=0$ and $A$ is not blank
there. The prefix sums change by
\[
  h_{tA}-h_A=[y(a)<b]-[z(a)<b],\qquad s_{tA}-s_A=[y(b)\le a]-[z(b)\le a],
\]
so one of them is $-1$. For $a\le q$ the rows where $y$ and $z$ differ are $p$, $q$ and, in Case (C), $q'$. In row
$p$, $y(p)=q<p'=z(p)$; in row $q$, $y(q)=p<q'=z(q)$; so the first difference is $\ge0$ there. In row $q'$ of Case
(C), $y(q')=p'$ and $z(q')=q\ge b$, so it is $0$. The same rows, read as columns, make the second difference
nonnegative except in Case (C) at $b=q'$, where it equals $-[a=q]$. That is the position $(q,q')$ with $q'>p$, which
is excluded. So $t(A)$ has no blank outside $\mathrm{Mute}(z)$, and its blanks are those of $A$ minus $c,c^*$ when
$A(c)=0$, and those of $A$ otherwise.

Counting positions $(a,b)$ with $a\ge b$, where $c=(q,p)$ counts once (also when $c=c^*$), gives the stated
relations.
\end{proof}

\begin{corollary}\label{cor:Brec}
\[
  B_z=\xs pq\,B_y+(1+\beta\,\xs pq)\sum_{v\in K^-\setminus\{y\}}\beta^{\linv(v)-\linv(z)}B_v .
\]
\end{corollary}

\begin{proof}
Split $\mathcal S_N(z)$ by $A(c)$ and apply Theorem~\ref{thm:bij}, using $\linv(z)=\linv(y)+1$. For $A(c)=0$, and
for $A(c)=-1$ with $t(A)\in\mathcal S_N(v)$, respectively,
\[
  \beta^{\mathrm{bl}(A)-\linv(z)}=\beta^{\mathrm{bl}(tA)-\linv(y)},\qquad
  \beta^{\mathrm{bl}(A)-\linv(z)}=\beta^{\mathrm{bl}(tA)-\linv(v)}\,\beta^{\linv(v)-\linv(z)}.
\] Stability
(Lemma~\ref{lem:bpdstable}) lets all $B$'s be read at size $N$.
\end{proof}

\begin{theorem}[{\cite[Conj.~3.8]{MMY2026}}]\label{thm:conj}
For every $n$ and every $z\in\I_n$,
\[
  \hG_z=\sum_{D\in\mathrm{InvBPD}_K(z)}\beta^{|\mathrm{blank}(D)|-\linv(z)}\prod_{(i,j)\in\mathrm{blank}(D)}\xs ji
  \prod_{(i,j)\in\mathrm{upturn}(D)}(1+\beta\,\xs ji).
\]
\end{theorem}

\begin{proof}
The right side is $B_z$, which does not depend on the ambient size (Lemma~\ref{lem:bpdstable}), and neither does
$\hG_z$. Argue by induction on the maximal Rothe element. For $z=1$ both sides are $1$. For $z\ne1$, every
involution on the right of Corollary~\ref{cor:Brec}, including $y$, is $1$ or has a smaller maximal Rothe element
(Theorem~\ref{thm:decrease}), so $B_v=\hG_v$ for all of them, and Corollaries~\ref{cor:Brec}
and~\ref{cor:onesided} give $B_z=\hG_z$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.55]
  \newcommand{\grid}[1]{%
    \foreach \a/\b in {1/1,1/2,1/3,1/4,2/1,2/2,2/3,2/4,3/1,3/2,3/3,4/1,4/2}
      \fill[gray!22] (\b-0.5,-\a+0.5) rectangle (\b+0.5,-\a-0.5);
    \foreach \a/\b in {4/3,3/4}
      \draw[thick] (\b-0.45,-\a+0.45) rectangle (\b+0.45,-\a-0.45);
    \draw[gray!50] (0.5,-0.5) grid (5.5,-5.5);
    \foreach \t in {1,...,5} {\node[font=\scriptsize,gray] at (\t,0.0) {\t}; \node[font=\scriptsize,gray] at (0.0,-\t) {\t};}
    \foreach \a/\b/\v in {#1} \node[font=\small] at (\b,-\a) {$\v$};}
  \begin{scope}
    \grid{1/4/1,2/3/1,3/2/1,3/4/-1,3/5/1,4/1/1,4/3/-1,4/4/1,5/3/1}
    \node at (3,-6.3) {$A$, key $21543$};
  \end{scope}
  \begin{scope}[xshift=8cm]
    \grid{3/4/1,4/3/1,4/4/-1,5/3/-1,3/5/-1,5/5/1}
    \node at (3,-6.3) {$R=P_{2143}-P_{21543}$};
  \end{scope}
  \begin{scope}[xshift=16cm]
    \grid{1/4/1,2/3/1,3/2/1,4/1/1,5/5/1}
    \node at (3,-6.3) {$t(A)=P_{4321}$};
  \end{scope}
\end{tikzpicture}
\caption{The bijection of Theorem~\ref{thm:bij} for $z=21543$, with maximal Rothe element $c=(4,3)$ and
$y=\eta(z)=2143$ (Case (B)). Zero entries are left blank. The shaded positions form $\mathrm{Mute}(z)$ and the two
outlined positions are $c$ and $c^*$; $M_0$ is the shaded part without them. The matrix $A$ is the unreduced element
of $\mathrm{InvBPD}_K(21543)$ in \cite[Ex.~3.9]{MMY2026}, with an upturn at $c$; adding $R$ gives the permutation
matrix of $4321\in K^-(2143;3,4)$. The upturns at $c$ and $c^*$ become $1$'s, and $A$ and $t(A)$ have the same
blanks, as Theorem~\ref{thm:bij} says for the upturn branch.}\label{fig:bij}
\end{figure}

\begin{example}\label{ex:bij}
For $z=21543$ the set $\mathcal S_5(z)$ has five elements, matching the five pipe dreams of \cite[Ex.~3.9]{MMY2026}.
Two have $A(c)=0$ and map to the two elements of $\mathcal S_5(2143)$. The other three have an upturn at $c$ and
map to one element each of $\mathcal S_5(3412)$, $\mathcal S_5(4231)$ and $\mathcal S_5(4321)$ (Figure~\ref{fig:bij}).
Corollary~\ref{cor:Brec} reads
\[
  B_{21543}=\xs34\,B_{2143}+(1+\beta\,\xs34)\bigl(B_{3412}+B_{4231}+\beta\,B_{4321}\bigr),
\]
the bumpless image of Corollary~\ref{cor:onesided} for this $z$.
\end{example}

\section{Computations and further remarks}\label{sec:computations}

\subsection{How the result was found and checked}
None of the computations below is used in the proof. They found the statement, located the errors in earlier
candidate statements, and corroborate each step.
\begin{itemize}[leftmargin=2em]
\item \emph{The statement.} Candidate index sets were tested as exact polynomial identities. Two natural candidates
  fail: sums over subsets of $\Phi^-$ weighted by their joins agree up to $n=6$ and fail at $n=7$, where a pair of
  generators of $z=4321765$ has two minimal upper bounds; closures under minimal upper bounds fail at $n=8$, as in the
  remark after Theorem~\ref{thm:main}. The rank-condition sets $K^\pm$ of Definition~\ref{def:K} were then found to
  agree with explicitly computed tops of intervals for every case $y\in\I_8$ inside $\I_9$, and later for every
  $y\in\I_9$ inside $\I_{10}$ (15,228 marked pairs per side).
\item \emph{Theorem~\ref{thm:main}} was verified as an exact identity in $\mathbb Z[\beta][x]$ for every $y\in\I_n$,
  $n\le 8$, with every marked orbit, inside $\I_{n+1}$ (3,984 cases at $n=8$), by a program that computes $\hG$ from
  staircase subwords and Demazure products, independently of any transition. A second program, sharing no code with
  the first and computing $\hG$ by the downward recursion of Lemma~\ref{lem:Daction}, verified it exactly for
  $n\le 6$ inside $\I_{n+1}$.
\item \emph{The transport lemma and its ingredients} were verified as statements about finite sets: the transport
  statements in all 116,256 applicable cases in $\I_9$; Theorem~\ref{thm:TF} in 94,320 cases; Theorems~\ref{thm:region}
  and~\ref{thm:b1} in 8,624 cases each; Theorem~\ref{thm:face} in 2,386 cases; the path rule of
  Theorem~\ref{thm:path} for 60,535 marked non-base involutions in $\I_{10}$; and the core table of
  Theorem~\ref{thm:face} was recomputed. The independent program also checked Lemma~\ref{lem:T} as used in
  Section~\ref{sec:assembly}, Lemma~\ref{lem:gde} and Theorems~\ref{thm:region}, \ref{thm:alpha}, \ref{thm:b1}
  and~\ref{thm:b2} for every $v\in\I_N$, $N\le8$. Three planted errors (a wrong output in row 4 of the $\tau$ table,
  a wrong power of $\beta$ on the plus side, and $R_G$ in place of $R_H$ in Theorem~\ref{thm:region}) were each
  rejected by it.
\item \emph{Sections~\ref{sec:decrease} and~\ref{sec:bpd}.} Theorem~\ref{thm:decrease} was checked for every
  $z\in\I_8$ (2,025 pairs $(z,v)$). The bijection of Theorem~\ref{thm:bij}, with its weights and bijectivity, was checked by one
  program on every $A\in\mathcal S_N(z)$ with $1\ne z\in\I_{N-1}$, $N\le8$, and by a second on all 24,375
  symmetric $8\times8$ ASMs other than the identity.
  Proposition~\ref{prop:base} was checked for $z\in\I_8$ against every $v\in\I_9$ (1,999,060 pairs), and
  Theorem~\ref{thm:twostar}, with the inverse of Steps~4 and~5, on every permutation of $S_7$ and every admissible
  $(p,q)$ (52,920 cases). Theorem~\ref{thm:conj} was checked as an exact identity in $\mathbb Z[\beta][x]$ for all
  232 involutions in $\I_7$, with $\hG$ computed by divided differences, by two programs that share no code, one
  of them written in a fresh session with only the proof and \cite{MMY2026}; Marberg, Morales and Yu report checking it for $n\le8$ \cite[Ex.~3.9]{MMY2026}.
\end{itemize}

\subsection{Formal verification}
Theorem~\ref{thm:main}, together with Corollary~\ref{cor:stable}, is formalised in Lean~4 (version 4.36.0, with
Mathlib) in the folder \texttt{lean/} of the archive described under Data availability. The formal statement takes
as hypotheses published results that this paper cites, and nothing else: the two properties of $\hG$ proved by
Marberg and Wen \cite[Thms.~3.3 and~3.6]{MW2027}; the value $\hG_{s_m}=x_1\oplus\cdots\oplus x_m$
(\cite[(2.16)]{MMY2026} with \cite{FominKirillov1994}); the free-rise criterion \cite[Cor.~3.17]{HMP2018}; and two
facts about $\linv$, that it is monotone in the Bruhat order (Lemma~\ref{lem:ranks}(R1) with
\cite{RichardsonSpringer1990,Incitti2004}) and that $\theta$ raises it by one at an ascent
(Section~\ref{sec:operators}). The rest is proved in Lean, including the ascent case of Lemma~\ref{lem:Daction} and
Theorem~\ref{thm:base}, using only Lean's standard axioms. Nine planted errors in the formal statements, each false
for the actual $\hG$, are all rejected. A separate check shows that the hypotheses are not vacuous: for $N\le6$ the
polynomials they determine satisfy all of them, and they are the $\hG_z$, since they satisfy
$\sum_z\beta^{\linv(z)}\hG_z=\prod_{i<N}(1+\beta x_i)^{N-i}$ \cite[Prop.~2.8]{MMY2026}. Sections~\ref{sec:decrease}
and~\ref{sec:bpd} are not formalised.

\subsection{Related work}
Marberg proves transition formulas for the double Grothendieck polynomials of the classical types B, C and D
\cite{Marberg2025}; these are different polynomials from $\hG_z$, and that paper has no involution case. Marberg and
Pawlowski construct Gr\"obner transition systems for ordinary and skew-symmetric matrix Schubert varieties and leave
the symmetric case open \cite{MP2026}. Marberg and Pawlowski prove a K-theoretic transition formula for symplectic Grothendieck polynomials
\cite[Thm.~3.8]{MPsymp}. It has the same two-sided shape, with the factor $(1+\beta x_j)(1+\beta x_k)$, which equals
$1+\beta\,\xs jk$, and its proof is also a downward induction with isobaric divided differences. There the two sides
are products of operators $1+\beta u_{ab}$ indexed by covers, expanded over chains. In the orthogonal case the index
sets are not obtained from the covers by joins or by closure under minimal upper bounds (Section~1 and
Remark~\ref{rem:closure}); they are the rank-defined sets $K^\pm$, and most of the proof concerns how those sets move
under conjugation. Hamaker and Weigandt prove a bumpless pipe dream formula for symplectic
Grothendieck polynomials through symplectic transition equations \cite{HW2026}. The involution Grothendieck
polynomials $\hG_z$ do not represent K-theory classes of $O_n$-orbit closures \cite[Rem.~1.2]{HW2026}, so
Theorem~\ref{thm:main} is a statement about the polynomials, with no geometric interpretation claimed.

\subsection{A question}
The bijection of Theorem~\ref{thm:bij} only adds the matrix $P_{\eta(z)}-P_z$, and its index set is described by
Proposition~\ref{prop:base} as the pivot cycles $yc^{(q)}_Ic^{(p)}_J$. For all 763 involutions $1\ne z\in\I_8$
the set $K^-(\eta(z);p,q)$ has a unique maximal element, so it is a Bruhat interval by order convexity (R7). We do
not know whether this holds in general, or whether the maximal element has a closed form.

\section*{Declaration on the use of AI tools}
This paper was produced with AI assistance under the author's direction: Anthropic's Claude (Opus 5.5) as the lead
model, and OpenAI's Codex as an independent second model. Claude found the statement of Theorem~\ref{thm:main} from
computation, including the rank-condition index sets, and proved Lemma~\ref{lem:ranks}(R9),
Lemma~\ref{lem:onegen}, Lemma~\ref{lem:profile}, Theorem~\ref{thm:region}, Theorem~\ref{thm:alpha}, Lemma~\ref{lem:ZH}
and Theorem~\ref{thm:b1}, and a first version of Proposition~\ref{prop:fargen}, which Codex repaired. Codex found the
reduction of Section~\ref{sec:operators} (Lemma~\ref{lem:sums} and
Proposition~\ref{prop:step}; Lemma~\ref{lem:Daction} is \cite[Thm.~3.3]{MW2027}), Lemma~\ref{lem:reduction} and
Theorem~\ref{thm:base}, Lemma~\ref{lem:rect}, the proof given here of Theorem~\ref{thm:freerise} (a known
criterion, \cite[Cor.~3.17]{HMP2018}) and Lemmas~\ref{lem:rowloc}--\ref{lem:compress}, Lemma~\ref{lem:ranks}(R6), the path lemma
of Section~\ref{sec:path}, Lemma~\ref{lem:witness}, Theorem~\ref{thm:selector}, Lemma~\ref{lem:boundary},
Theorem~\ref{thm:ascpair}, Theorem~\ref{thm:face}, Lemma~\ref{lem:gde}, Proposition~\ref{prop:Glaw},
Theorem~\ref{thm:TF} and Theorem~\ref{thm:b2}; Lemma~\ref{lem:ranks}(R5) and Theorem~\ref{thm:adjD} were found jointly.
Every step found by one model was checked line by line by the other: Claude checked each of Codex's arguments when
it was produced, and Codex refereed the complete proof in a fresh session with only the proof and \cite{MMY2026}
available. The two models wrote independent verification programs sharing no code (Section~\ref{sec:computations}).
In Sections~\ref{sec:decrease} and~\ref{sec:bpd}, added in version~2, Codex proved Theorem~\ref{thm:decrease},
Proposition~\ref{prop:asmside}, Lemma~\ref{lem:FinK}, the corner statement of Proposition~\ref{prop:base}, the
Case~(A) inclusion $K^-\subseteq F$ (by a compression argument, replaced here by Lemma~\ref{lem:onestar}) and
Theorem~\ref{thm:twostar}. Claude found the bijection of Theorem~\ref{thm:bij}, which Codex also found
independently in the language of tiles, and proved Lemmas~\ref{lem:bpdstable}, \ref{lem:corner},
\ref{lem:splice} and~\ref{lem:reduce} and Theorem~\ref{thm:bij} with its weight count. Lemma~\ref{lem:deflation} is \cite[Lem.~4.1]{HW2026}
in our notation. Lemmas~\ref{lem:defcycle}, \ref{lem:mono} and~\ref{lem:onestar} are Claude's restatements of steps in Codex's proofs.
Claude checked each of Codex's proofs line by line before rewriting it in the notation of this paper, and Codex
checked the assembled proof in a fresh session; that check found five local errors in Claude's draft, all repaired
before this version. For version~3, Codex wrote a Lean formalisation of Theorem~\ref{thm:main} in which the ascent
case of Lemma~\ref{lem:Daction} and the single-arc identities behind Theorem~\ref{thm:base} were hypotheses. Claude
ported it to Lean~4.36, proved the first and derived the second from the cited value of $\hG_{s_m}$, so that only
cited results remain as hypotheses, and wrote the mutation and vacuity checks.
The author is responsible for the content.

\section*{Data availability}
The verification programs and their outputs are archived on Zenodo; all versions are at
\url{https://doi.org/10.5281/zenodo.24939477}. Each archived version is identical to the folder
\url{https://github.com/jvvk/mathematics/tree/main/involution-grothendieck-transition} at the git tag of that
version; this is version~3:
\begin{center}\texttt{involution-grothendieck-transition-v3}\end{center}

\end{document}